\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Continuation Resets in Recursive Stochastic Games},pdfauthor={Tohid Atashbar}]{hyperref}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\DeclareTextCommandDefault{\textsection}{\ensuremath{\mathsection}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_\do\-}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Ee}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cA}{\mathcal A}
\newcommand{\X}{\mathcal X}
\newcommand{\cs}[1]{#1^{\mathrm c}}
\newcommand{\lw}[1]{#1^{\mathrm L}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\reg}{reg}
\DeclareMathOperator{\dfc}{def}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Cov}{Cov}

\title{Continuation Resets in Recursive Stochastic Games\\[0.6ex] \large A Characterization of Limiting Nash Outcomes under Regeneration\thanks{This paper is part of a continuing series of studies in game theory and economic theory by the author. Other papers in the series include \emph{Approximate Nash Equilibrium Without Observable Mixing} (\href{https://doi.org/10.5281/zenodo.25175665}{doi:10.5281/zenodo.25175665}); \emph{The Typical Random Game Has Fewer Nash Equilibria Than the Average} (\href{https://doi.org/10.5281/zenodo.25111642}{doi:10.5281/zenodo.25111642}); \emph{Identifying a Deviator in a Coalition} (\href{https://doi.org/10.5281/zenodo.25134285}{doi:10.5281/zenodo.25134285}); \emph{Quantitative Verification of Independently Randomised Teams} (\href{https://doi.org/10.5281/zenodo.25139723}{doi:10.5281/zenodo.25139723}); \emph{Finite Private Implementation Is Undecidable} (\href{https://doi.org/10.5281/zenodo.25110340}{doi:10.5281/zenodo.25110340}); \emph{Private Information and the Limits of Coordination} (\href{https://doi.org/10.5281/zenodo.25109693}{doi:10.5281/zenodo.25109693}); \emph{How Many Private Messages Does Coordination Require?} (\href{https://doi.org/10.5281/zenodo.25105024}{doi:10.5281/zenodo.25105024}); \emph{A Finite Certificate for Exact-Equilibrium Nonexistence in Cyclic Quitting Games} (\href{https://doi.org/10.5281/zenodo.25037246}{doi:10.5281/zenodo.25037246}), the first of a group of papers on quitting games; \emph{A Doubling Construction that Makes the Lemke--Howson Algorithm Exponential from Every Starting Label on Zero-Sum Games} (\href{https://doi.org/10.5281/zenodo.24636373}{doi:10.5281/zenodo.24636373}); \emph{Pittel's Second-Moment Conjecture for Nearly Balanced Stable Matching Markets Is False} (\href{https://doi.org/10.5281/zenodo.24634627}{doi:10.5281/zenodo.24634627}); \emph{Curvature Bounds for Unique Equilibrium with Separable Utilities} (\href{https://doi.org/10.5281/zenodo.25142996}{doi:10.5281/zenodo.25142996}); \emph{Uniqueness of Equilibrium with Many Goods and One Highly Curved Good} (\href{https://doi.org/10.5281/zenodo.25167256}{doi:10.5281/zenodo.25167256}); and \emph{Linearizing Heterogeneous-Agent Models in Aggregate Shocks} (\href{https://doi.org/10.5281/zenodo.25167769}{doi:10.5281/zenodo.25167769}). The series continues. The current list, with a summary of each paper and links to its programs and archived versions, is at \url{https://github.com/tatashbar/tatashbar/blob/main/REPOSITORIES.md}; for the latest additions see its sections ``Computing equilibria'', ``Information design and coordination'', ``Quitting games'', ``Matching markets'', ``Stochastic games and verification'', ``General equilibrium'', ``Voting and committee elections'' and ``Heterogeneous agents''.}}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily
represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version v1.0, 13 December 2026}

\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \daggerger\else\@ctrerr\fi}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
\noindent We study the laws of terminal outcomes that can be approached by ordinary Nash play with vanishing regret in finite recursive stochastic games in which actions and states are public, and we characterize them under a common return condition. Rewards may be signed, players randomize independently and privately with no public randomizing device, and play that never ends is a separate outcome. Under the return condition (from every live state other than the initial one, every joint policy reaches the initial state or a terminal outcome with a uniform geometric tail), a law of terminal marks is such a limit if and only if some finite nonnegative measure on a compact graph of normalized excursion summaries satisfies one occupation identity for all polynomial tests; every solution of the identity has mass less than \(2+nR^2\), where \(n\) is the number of players and \(R\) bounds the rewards. The approximating profiles track the probability of each terminal mark, not only the payoff, and need no public randomization. Characterizations of this kind for uniform Nash payoffs, and most devices of the proof, are earlier work in a public repository and in a companion text; what is done here is the version for the law of terminal marks, never-ending play included, through one normalized identity whose solutions have bounded mass, with complete proofs. Without the return condition we prove that every limiting law passes a family of occupation tests, one for each finite coarsening of the payoff box, each with a bound on the mass that depends only on the game and the coarsening; that passing all of them suffices is stated as a claim with an outline of proof. Under the return condition, a strict polynomial separator excludes every law that is not a limit, and finite moment tests give a positive-error procedure when the graph has an effective semialgebraic description. The result does not assert that the set of limiting laws is nonempty, and it does not decide exact feasibility at zero error.
\end{abstract}



\section{Introduction}\label{sec:intro}

In a recursive stochastic game, live stages pay nothing and each play is scored by the terminal outcome it reaches, or by zero if it never ends. Consider play that leaves a live state, makes strategic choices elsewhere and comes back. At the return the physical state is the same, but the players' continuation may depend on what happened in between. Two publicly different returns to the same state can carry different promised payoffs, and a deviator inside the excursion faces those promises, not an average. If an analysis replaces the excursion by its expected payoff, it loses this distinction, and with it the rewards and punishments tied to the actual public path. A second difficulty is scale: as the regret tolerance tends to zero, play can go through the same state many times while the risk of ending stays small, so counting every visit equally need not give a bounded object in the limit; an example in which the unnormalized visit mass of every finite balance must grow is in \nolinkurl{archive/why-the-mass-of-finite-bellman-balances-must-grow.md} (11 December 2026) of the public repository \cite{cowgill}.

We ask which laws of terminal outcomes are limits of laws of ordinary Nash play with vanishing regret. Ordinary means that each player draws privately and independently from a mixed action that depends on the public history; there is no public randomizing device, and mixed actions are not observed. Regret is measured in expected terminal payoff at the initial state, and the outcome includes the event that play never ends. We describe the law of a finite partition of the terminal outcomes into \emph{marks}, on which the rewards are constant, together with a mark \(\dagger\) for never-ending play.

\paragraph{The common-return class.}
Our main result (Theorem~\ref{thm:main}) concerns games in which one live state \(t\), the initial state, is reached again from every other live state, or play ends, under every joint policy, with a uniform geometric tail (the \emph{return condition}). The condition is about all joint controls, not about equilibrium play. It does not require \(t\) itself to be transient, a special quiet action, nonnegative rewards, or a positive probability of ending at each return. Play then splits into \emph{blocks}: one stage at \(t\), followed by the excursion until the next arrival at \(t\) or the end of play. A \emph{chart} is a finite description of independent play in one block together with a promised vector, called a \emph{credit}, at each publicly distinguished return. A credit has a payoff part and a law part: a vector of promised payoffs and a promised law of the eventual mark. A chart is summarized by four objects, normalized by its \emph{energy} \(b\), the probability of ending in the block plus the expected squared change of the credit: a drift, a measure of jumps by length and direction, a vector of terminal intensities and the source credit. The \emph{graph} \(\Gamma\) is the compact set of limits of such summaries along charts whose output and incentive defects are small relative to \(b\), with one extra point for never-ending play when a zero-payoff commitment with stationary rows is available. Theorem~\ref{thm:main} states that a law \(\pi\) is a limit of laws of ordinary \(\epsilon\)-Nash profiles, \(\epsilon\to0\), if and only if a finite nonnegative measure \(\nu\) on \(\Gamma\) satisfies \(\int\cA_\chi P\,d\nu(\chi)=-P(q)\) for every polynomial \(P\), where \(q\) is the augmented target (payoff and law of \(\pi\)) and \(\cA_\chi\) is a generator with drift, jumps, a second-order limit term and killing at the terminal intensity. Every solution has mass at most \(1+\tr\Cov_\pi\) of the augmented outcome, hence less than \(2+nR^2\) (Lemma~\ref{lem:mass}). The linear tests of the identity return the law \(\pi\) exactly; the mark \(\dagger\) is the mass of the extra point.

\paragraph{The proof.}
For necessity (Section~\ref{sec:necessity}) we follow two accounts along an \(\epsilon\)-Nash profile: the conditional honest payoff and the conditional value of a best reply against the fixed opponents, together with the conditional law of the mark. The best-reply value is a supermartingale whose expected total decrease is at most the regret at the root, so the payoff part of the credit drifts by a debt that is small on average, while the law part is a martingale. An energy identity bounds the expected sum of the energies of all blocks, and the normalized summaries of the blocks define a measure of bounded mass that satisfies the identity up to vanishing errors. Only the regret at the initial state is used: the result is about Nash play, not about subgame-perfect play. For sufficiency (Section~\ref{sec:sufficiency}) we smooth the identity with a Gaussian kernel. This turns a solution into a finite collection of genuine charts whose adjoint generator nearly annihilates the smoothed target; a discrete-time chain built from them is killed quickly, by the identity alone, and its occupation is bounded by the smoothed measure up to a small error. A deterministic plan sampled from this chain schedules which chart is played between consecutive returns to \(t\), and play uses only independent private draws and the actual public transitions. The difference between the current credit and the source of the chart played, an offset, is carried to the next credit at every normal return, so its incentive cost is paid once, when the schedule ends. The law part of the credit is a forecast of the mark under each selected plan, which pins the law of that plan and not only an average over plans. A rare cutoff names a player by a public likelihood rule and punishes that player at the security level of the current state.

\paragraph{Finite tests and the general case.}
Under the return condition, Section~\ref{sec:tests} gives a strict polynomial separator for every target that is not limiting (Proposition~\ref{prop:negative}) and a positive-error procedure under an effective semialgebraic description of the graph (Proposition~\ref{prop:effective}). Section~\ref{sec:relays} drops the return condition: Theorem~\ref{thm:relays} proves that every limiting law passes a family of occupation tests, one for each finite coarsening of the payoff box, built from one-stage charts at all live states and an embedding that identifies states between which play can be transferred at an unchanged payoff level, each test with a bound on the mass that depends only on the game and the coarsening; that passing all of them suffices is stated as a claim with an outline of its proof, not proved. Section~\ref{sec:examples} gives examples, among them a set of raw block charts that is not semialgebraic and games in which the tests exclude a law. Appendix~\ref{sec:security} studies the security values used for punishments.

\paragraph{Earlier work, and what is done here.}
Characterizations of the same kind for \emph{payoffs} are earlier work. The public repository \cite{cowgill} proves, for all finite stochastic games with public states and actions, that a specified vector is a uniform Nash payoff from a given state if and only if finite occupation balances of state--price points exist at every resolution (\nolinkurl{archive/finite-price-balances-for-uniform-nash-existence.md}, 11 December 2026; \nolinkurl{archive/full-game-ceiling-certificates.md}, 10 December 2026; \nolinkurl{archive/uniform-equilibrium-via-weighted-matching-of-continuation-prices.md}, 11 December 2026), and states the dual form by piecewise polynomial certificates (\nolinkurl{archive/piecewise-full-game-certificates.md}, 10 December 2026). By \cite[Corollary~11]{companion}, which gives another proof of a result of \nolinkurl{archive/recursive-uniformization.md} (10 December 2026) of \cite{cowgill}, uniform Nash payoffs in finite recursive games are exactly the limits of terminal-payoff Nash payoffs; so these notes characterize the limiting payoffs of our criterion. Most devices of our proofs are also earlier work, and we credit each where it is used: labels for the terminal law at every node and the quadratic variation of the law martingale (\nolinkurl{archive/a-finite-test-for-terminal-laws-with-supported-action-incentives.md}, 11 December 2026); the fact that unnormalized visit mass must grow as the tolerance vanishes (\nolinkurl{archive/why-the-mass-of-finite-bellman-balances-must-grow.md}, 11 December 2026); a common return state reached under all joint strategies, its geometric tail, and deviations inside an excursion priced at the security level of the actual successor (\nolinkurl{archive/one-risky-opportunity-with-strategic-return.md} and four related notes); the extraction of a safe class of states from equilibrium play that never ends (\nolinkurl{archive/a-finite-test-for-equilibrium-with-eternal-survival.md}, 11 December 2026); classes of states between which play can move at an unchanged payoff level, a bound on the expected number of changes of class and a \(C^2\) partition of unity whose derivatives agree within a class, which we use in Section~\ref{sec:relays} (\nolinkurl{archive/piecewise-full-game-certificates.md}); and, in the companion text \cite{companion}, the accounts with security bounds off the support of play, the zero-payoff profile from play that never ends (its Lemma~8, Theorem~9(b) and the proof of Corollary~11), the security values and punishments (its Lemmas~6 and~7), and the attribution rule and the cutoff with blame and punishment (its Theorem~1, Proposition~3 and Theorem~9(a)). What is done here is the version for the \emph{law} of terminal marks, never-ending play included, in which one normalized occupation identity on a compact graph of genuine excursion charts characterizes the limiting laws under the return condition and has solutions of bounded mass; complete proofs of both directions; and (Section~\ref{sec:relays}) without the return condition, the necessity of a family of tests indexed by coarsenings, with a bound on the mass that depends only on the game and the coarsening.

\paragraph{Scope.}
We do not prove that the set of limiting laws is nonempty in unrestricted recursive games, and we do not give a decision procedure for exact feasibility at zero error. The separator of Proposition~\ref{prop:negative} is a finite form of exclusion, not an algorithm; Proposition~\ref{prop:effective} returns, for each tolerance, either a proof that a target is not limiting or a profile with that tolerance, and the second answer can occur for targets that are not limiting. Without the return condition only necessity is proved (Section~\ref{sec:relays}).

\paragraph{Related work.}
Vieille \cite{vieille2000reduction,vieille2000recursive} proves that every two-player stochastic game has an undiscounted equilibrium payoff, by a reduction to positive recursive games with the absorbing property. Solan \cite{solan2000two} proves, using Vieille's reduction, that every two-player stochastic game with at most two non-absorbing states has an equilibrium payoff. Vieille \cite{vieille2000solvable} shows that every \(n\)-player stochastic game has a solvable state or set from which an equilibrium payoff exists. Existence results for quitting and absorbing games include Solan and Vieille \cite{solanvieille2001} and Simon \cite{simon2012}. Solan and Vieille \cite{solanvieille2025nonrect} prove that every multiplayer positive recursive absorbing game with one nonabsorbing state whose nonabsorbing components are all nonrectangular has an undiscounted equilibrium payoff. Neyman \cite{neyman2026lim} proves existence of lim-average equilibria when action sets are convex semialgebraic and payoffs and transitions multi-affine (his Theorem~3.1); for finite stochastic games this requires that the chosen mixed actions be observed (his Corollary~5.1), an assumption the paper calls important. Here only realized actions are observed. These are existence results; we characterize limits and do not prove existence.

Ashkenazi-Golan, Krasikov, Rainer and Solan \cite[Theorem~4.15]{akrs2024paths} (Theorem~4.13 in the arXiv version) show that a quitting game with, for every small \(\epsilon>0\), neither an \(\epsilon\)-equilibrium that terminates at once nor one in which all players always continue has \(\epsilon\)-equilibria for every \(\epsilon>0\) if and only if it has a sequentially \(0\)-perfect absorption path; every such path is a limit of \(\epsilon\)-equilibria \cite[Proposition~4.8]{akrs2024paths}. This is an existence equivalence; it does not identify the limits of all \(\epsilon\)-equilibria. Their paths retain the terminal action profile and distinguish moves of positive probability from infinitesimal motion. In \cite{akrs2026aps} the same authors show that the payoffs of sequentially perfect absorption paths of a certain class are subgame-perfect equilibrium payoffs (their Theorem~2.11) and, under a condition on circuits, characterize this set by an operator of the type of Abreu, Pearce and Stacchetti (their Theorem~4.10). In quitting games, which have one live state, the outcome in which all continue is the only live successor; here a block can contain several simultaneous strategic choices, and two publicly distinguished returns to the same state can carry different promises. For irreducible discounted stochastic games, the limit set of perfect public equilibrium payoffs as the discount factor tends to one has a linear-programming characterization; see, for example, \cite{hstv2011,fudenbergyamamoto2011}. That regime and that object differ from ours. Ashkenazi-Golan, Flesch, Predtetchinski and Solan \cite{afps2025} characterize the set of equilibrium payoffs of multiplayer Blackwell games, which have no states.

Our identity is an occupation-measure identity for a killed process with drift, jumps and a second-order term. The linear-programming approach to controlled Markov processes through occupation measures is standard; see, for example, Stockbridge \cite{stockbridge1990b}, Bhatt and Borkar \cite{bhattborkar1996}, Kurtz and Stockbridge \cite{ks1998,ks2001}, for exit and stopping problems Helmes, R\"ohl and Stockbridge \cite{helmes2001} and Cho and Stockbridge \cite{cho2002}, and for moment relaxations of occupation measures Lasserre, Henrion, Prieur and Tr\'elat \cite{lasserre2008}. We use no existence theorem for controlled martingale problems: in the sufficiency proof a Gaussian smoothing turns the identity into a chain built from finitely many charts, whose occupation is controlled directly. Embedding a process at its return epochs is standard when its law is fixed (see, for example, Asmussen \cite[Chapter~VI]{asmussen2003} and, for decision processes, Puterman \cite[Chapter~11]{puterman1994}); the use of return epochs for strategic excursions in games is in the repository notes cited above, and we do not claim it. What a block must retain for an equilibrium analysis is each player's adaptation inside the excursion, the realized public return and each player's options at histories reached only by a deviation; the charts below keep all three. End-component reductions for concurrent games with upward-closed objectives \cite{chatterjee2006upward} preserve a different, qualitative objective. The uniform geometric tail under the return condition is the familiar argument for proper policies in stochastic shortest path problems \cite{bertsekastsitsiklis1991}. Security values against independent opponents and uniform punishments go back to Mertens and Neyman \cite{mertensneyman1981} and Neyman \cite{neyman2003}; we use them in the terminal-payoff form of \cite[Lemmas~6 and~7]{companion}. Rare-event blame for a single deviator is due to Alon, Gunby, He, Shmaya and Solan \cite{alon2024}; we use the explicit rule of \cite[Theorem~1 and Proposition~3]{companion}. The dispensability of public randomization has a long history in repeated games \cite{fudenbergmaskin1991,sorin1986}; our profiles do without it by fixing one deterministic plan.

The repository notes and the companion text named above are dated 10 to 12 December 2026 and are not peer reviewed; we cite each note by its file name and date, and the repository once \cite{cowgill}. Statements of the companion text are cited by their numbers in its version v1.0.

\section{The model}\label{sec:model}

\paragraph{The game.}
There are \(n\ge1\) players. A finite recursive game consists of a finite set \(S\) of live states with an initial state \(t\in S\), a finite set \(\Theta\) of literal terminals, finite nonempty action sets \(A_i(s)\) for \(s\in S\), a finite set \(Y\) of public signatures with a map \(\psi:Y\to S\cup\Theta\), transition laws \(q(\cdot\mid s,a)\in\Delta(Y)\) for \(a\in A(s)=\prod_iA_i(s)\), and rewards \(r:\Theta\to[-R,R]^n\) with \(R\ge1\). At a live state \(s\) the players choose actions simultaneously, a signature \(y\) is drawn from \(q(\cdot\mid s,a)\), and play moves to \(\psi(y)\); play stops at a literal terminal. Live stages pay nothing. Everybody observes the realized actions and signatures; mixing probabilities are private. We fix a finite set \(\cZ_{\rm f}\) of \emph{marks} and a map \(\mu\) of \(\Theta\) onto \(\cZ_{\rm f}\) such that \(r\) is constant on each set \(\mu^{-1}(z)\), and write \(r(z)\) for this value. (The finest choice is \(\cZ_{\rm f}=\Theta\).) Put \(\cZ=\cZ_{\rm f}\cup\{\dagger\}\), where the mark \(\dagger\) stands for play that never ends, and \(r(\dagger)=0\). The \emph{mark} of a play is \(\mu(\vartheta)\) if play stops at \(\vartheta\in\Theta\), and \(\dagger\) otherwise; its \emph{terminal payoff} is the reward of its mark.

A \emph{public history} is a sequence \(h=(s_1,a_1,y_1,\ldots,a_k,y_k)\) with \(s_1\) the initial state of play, \(a_l\in A(s_l)\) and \(s_{l+1}=\psi(y_l)\in S\) for \(l<k\); its length is \(k\). It is \emph{live}, with current state \(s(h)=\psi(y_k)\) (or \(s_1\) if \(k=0\)), if this position is a live state, and \emph{terminal} otherwise.

\paragraph{Ordinary strategies and the criterion.}
A behavioral strategy \(\sigma_i\) of player \(i\) assigns to every live public history \(h\) a mixed action \(\sigma_i(h)\in\Delta(A_i(s(h)))\). In a profile of \emph{ordinary independent strategies}, or an \emph{ordinary profile}, every player \(i\) draws its action at \(h\) from \(\sigma_i(h)\), privately and independently of the other players and of the past. There is no public randomizing device. Write \(\Pp_\sigma\) for the law of play, \(\gamma_i(\sigma)\) for the expected terminal payoff of player \(i\) from \(t\), and \(L_\sigma\in\Delta(\cZ)\) for the law of the mark. A strategy is defined at every public history, also at histories of probability zero, so for every live history \(h\) the \emph{continuation} \(\sigma[h]\), defined by \(\sigma[h]_i(w)=\sigma_i(hw)\), where \(hw\) is \(h\) followed by \(w\) without its first state, on histories \(w\) that start at \(s(h)\), is an ordinary profile from \(s(h)\).

A deviating player may use any strategy, with any private randomization and private memory. Formally, a \emph{general strategy} of \(i\) is a random element \(\omega_i\), independent of the other players' draws, together with a map that gives \(i\)'s action at a live history \(h\) as a function of \(\omega_i\) and \(h\). Since all actions are public, the past actions of \(i\) are part of \(h\).

\begin{lemma}[Behavioral reduction]\label{lem:behavioral}
Let \(\sigma_{-i}\) be behavioral strategies of the players other than \(i\), and let \(i\) use a general strategy. There is a behavioral strategy \(\beta_i\) of \(i\) such that \((\beta_i,\sigma_{-i})\) and \((\omega_i,\sigma_{-i})\) induce the same law of public play. In particular \(\sup\) over general strategies of \(i\)'s expected terminal payoff equals the \(\sup\) over behavioral strategies.
\end{lemma}

\begin{proof}
Write \(\Pp'\) for the law of play under the general strategy. For a live history \(h\) with \(\Pp'(h)>0\) put \(\beta_i(h)(b)=\Pp'(a_i=b\mid h)\), the conditional probability that \(i\) plays \(b\) at \(h\); elsewhere let \(\beta_i(h)\) be arbitrary. We show \(\Pp'(h)=\Pp_{\beta_i,\sigma_{-i}}(h)\) for every history, by induction on the length. Let \(h\) be live with \(\Pp'(h)>0\), and \(a=(b,a_{-i})\), \(y\) be the next actions and signature. Given \(h\) (and \(\omega_i\)), the action of \(i\) is a function of \(\omega_i\) and \(h\), while the other players draw afresh from \(\prod_{j\ne i}\sigma_j(h)\), independently of \(\omega_i\) and of the past, and \(y\) is drawn from \(q(\cdot\mid s(h),a)\). Hence \(\Pp'(h,a,y)=\Pp'(h)\beta_i(h)(b)\prod_{j\ne i}\sigma_j(h)(a_j)\,q(y\mid s(h),a)\), which is the recursion of \(\Pp_{\beta_i,\sigma_{-i}}\). If \(\Pp'(h)=0\), both sides vanish at all extensions. The terminal payoff is a function of public play, so the two expected payoffs agree.
\end{proof}

The same holds when the other players use mixed strategies with private memory: every player has perfect recall because actions are public, so such strategies are equivalent to behavioral ones (Kuhn's theorem; for infinite trees see, for example, Aumann \cite{aumann1964}). We therefore take ordinary strategies to be behavioral, and we let deviations range over behavioral strategies. The \emph{regret} of \(i\) is \(\reg_i(\sigma)=\sup_{\sigma'_i}\gamma_i(\sigma'_i,\sigma_{-i})-\gamma_i(\sigma)\ge0\), and \(\sigma\) is \emph{\(\epsilon\)-Nash from \(t\)} if \(\max_i\reg_i(\sigma)\le\epsilon\). Only the regret at the initial state enters; we never assume subgame perfection.

\begin{definition}[Limiting laws]\label{def:limiting}
A law \(\pi\in\Delta(\cZ)\) is a \emph{limiting law} from \(t\) if there are ordinary profiles \(\sigma^k\) from \(t\) with \(\max_i\reg_i(\sigma^k)\to0\) and \(L_{\sigma^k}\to\pi\).
\end{definition}

\paragraph{Augmented outcomes and credits.}
Let \(\X=\R^n\times\R^{\cZ}\) with the Euclidean norm \(|\cdot|\); write \(x=(\cs x,\lw x)\) for its payoff and law parts. The \emph{augmented outcome} of a mark \(z\) is \(R_z=(r(z),\mathbf e_z)\), with \(\mathbf e_z\) the unit vector of \(z\); thus \(R_\dagger=(0,\mathbf e_\dagger)\). For \(\pi\in\Delta(\cZ)\) put
\[
 q=q(\pi)=\sum_{z\in\cZ}\pi_zR_z=\Bigl(\sum_z\pi_zr(z),\,\pi\Bigr).
\]
The coordinates \(\lw x\) never enter a player's preferences; they record the law. Let \(K_0=[-R,R]^n\times\Delta(\cZ)\) and \(\rho_0=\max_{x\in K_0}|x|\le(nR^2+1)^{1/2}\); then \(R_z\in K_0\) for every \(z\), and \(|x-x'|\le2\rho_0\) on \(K_0\).

\paragraph{Security values.}
For a live state \(s\) let \(m_i(s)=\inf_{\sigma_{-i}}\sup_{\sigma'_i}\gamma^s_i(\sigma'_i,\sigma_{-i})\), where \(\gamma^s\) is the expected terminal payoff from \(s\) and the infimum is over ordinary profiles of the other players from \(s\). Write \(m(s)=(m_i(s))_i\in[-R,R]^n\). The \emph{credit set} is
\[
 K=\{x\in\X:\ \cs x\in[-R,R]^n,\ \cs x\ge m(t),\ \lw x\in\Delta(\cZ)\}\subseteq K_0,
\]
with vector inequalities coordinatewise. \(K\) and \(K_0\) are convex and compact.

\begin{lemma}[Security values]\label{lem:security}
Let \(s\) be a live state and \(i\) a player.
\begin{enumerate}
\item[(a)] For every \(\xi>0\) there is an ordinary profile of the players other than \(i\) from \(s\) under which every strategy of \(i\) has expected terminal payoff at most \(m_i(s)+\xi\), also conditionally on any information that \(i\) has at the start. Playing it from a live history \(h\) with \(s(h)=s\), with stages counted from \(h\), is called \emph{punishing \(i\) from \(h\) with tolerance \(\xi\)}.
\item[(b)] For every ordinary profile \(\sigma\) and every live history \(h\), \(B_i(h):=\sup_{\sigma'_i}\gamma^{s(h)}_i(\sigma'_i,\sigma_{-i}[h])\ge m_i(s(h))\).
\item[(c)] \(m_i(s)\) equals the uniform minmax of \(i\) against independent opponents of Mertens and Neyman \cite{mertensneyman1981} and Neyman \cite{neyman2003}, that is, the limit as \(\delta\to0\) of the discounted minmax values of the game in which every literal terminal is an absorbing state with its reward.
\item[(d)] (Appendix~\ref{sec:security}.) For every \(\xi>0\) the profile in (a) can be chosen stationary: the other players use product rows that depend only on the current state, and the same rows work from every initial state (a \emph{product row} at a state \(s\) for a set \(J\) of players is an element of \(\prod_{j\in J}\Delta(A_j(s))\); here \(J\) is the set of players other than \(i\)). The vector \(m_i\) satisfies \(m_i(s)=\min_{x_{-i}}\max_{b\in A_i(s)}\Ee_{b,x_{-i}}[\ind_{\{\psi(y)\in\Theta\}}r_i(\mu(\psi(y)))+\ind_{\{\psi(y)\in S\}}m_i(\psi(y))]\), the minimum over product rows \(x_{-i}\), and for rational data its coordinates are real algebraic numbers that can be computed from the data.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the definition of the infimum there is \(\sigma_{-i}\) with \(\sup_{\sigma'_i}\gamma^s_i(\sigma'_i,\sigma_{-i})\le m_i(s)+\xi\). Conditionally on any information of \(i\) at the start, \(i\)'s continuation is a general strategy against the same fresh independent draws of the others, so by Lemma~\ref{lem:behavioral} its expected payoff is again at most \(m_i(s)+\xi\). (b) \(\sigma_{-i}[h]\) is an ordinary profile of the others from \(s(h)\), so the supremum is at least the infimum over such profiles.
(c) Make every signature a state of a finite stochastic game with public states and actions: a signature \(y\) with \(\psi(y)\in\Theta\) becomes an absorbing state with reward \(r(\psi(y))\), and a signature with \(\psi(y)\in S\) a live state with the action sets and transitions of \(\psi(y)\); keep the states of \(S\) as live states. The public histories are unchanged, the game is recursive, and the realized average reward converges on every play to the terminal payoff. By \cite[Lemma~6]{companion} the other players have, for every \(\zeta>0\), an ordinary profile under which every strategy of \(i\) has expected upper average, hence expected terminal payoff, at most the uniform minmax plus \(\zeta\); so \(m_i(s)\) is at most the uniform minmax. By \cite[Lemma~7]{companion}, against every fixed ordinary profile of the others \(i\) has a strategy with expected terminal payoff at least the uniform minmax minus \(\zeta\); so \(m_i(s)\) is at least the uniform minmax.
Part (d) is proved in Appendix~\ref{sec:security}.
\end{proof}

Part (d) is used only for the finite description of the profiles in Theorem~\ref{thm:main} and for the effective statements of Section~\ref{sec:tests}; every other argument uses (a) and (b) alone.

\paragraph{The return condition.}
Let \(D=S\setminus\{t\}\) and \(d=|D|\). A set \(E\subseteq D\) is \emph{invariant} if every state \(s\in E\) has a pure action profile \(a\in A(s)\) under which every signature of positive probability leads to a state of \(E\), that is, \(q(y\mid s,a)>0\) implies \(\psi(y)\in E\).

\begin{definition}[Return condition]\label{def:return}
The game satisfies the \emph{return condition} at \(t\) if no nonempty subset of \(D\) is invariant.
\end{definition}

A \emph{joint policy} is any rule, possibly history dependent and correlated, that selects a joint action at each live history. Write \(\Pp^\varsigma_s\) for the law of play under a joint policy \(\varsigma\) from \(s\).

\begin{lemma}[Uniform geometric tail]\label{lem:return}
The following are equivalent. (i) The return condition holds. (ii) There is \(\theta<1\) such that, for every \(s\in D\) and every joint policy, the probability that the first \(d\) positions after \(s\) all lie in \(D\) is at most \(\theta\). (iii) From every \(s\in D\), every joint policy reaches \(t\) or a literal terminal almost surely. Under (ii), for every joint policy, every history \(h\) ending in \(D\) and every \(j\ge1\), the conditional probability that the next \(jd\) positions all lie in \(D\) is at most \(\theta^j\). If \(D=\varnothing\), the conditions hold trivially.
\end{lemma}

\begin{proof}
For \(s\in D\) and \(m\ge0\) let \(W_m(s)\) be the largest probability, over joint policies, that the first \(m\) positions after \(s\) all lie in \(D\). A joint policy over \(m\) stages is a finite decision problem for one decision maker who chooses joint actions; its optimum is attained by a deterministic policy, and
\[
 W_0=1,\qquad W_{m+1}(s)=\max_{a\in A(s)}\sum_{y:\,\psi(y)\in D}q(y\mid s,a)\,W_m(\psi(y)).
\]
Correlated or history-dependent choices do not do better, because the maximum of an average is attained at a pure choice. Let \(F_m=\{s\in D:W_m(s)=1\}\). Since \(W_{m+1}\le W_m\), \(F_{m+1}\subseteq F_m\), and the recursion gives \(F_{m+1}=\{s\in D:\exists a,\ q(y\mid s,a)>0\Rightarrow\psi(y)\in F_m\}\). The sets decrease in the finite set \(D\), so \(F_m=F_d\) for \(m\ge d\), and \(F_d\) is invariant: each \(s\in F_d=F_{d+1}\) has a pure profile whose successors lie in \(F_d\). Conversely, an invariant set \(E\) satisfies \(E\subseteq F_m\) for every \(m\), by induction, so \(E\subseteq F_d\). Hence (i) holds if and only if \(F_d=\varnothing\), that is, if and only if \(\theta:=\max_{s\in D}W_d(s)<1\), which is (ii). If (ii) holds and \(h\) ends in \(D\), the continuation of any joint policy after \(h\) is a joint policy from \(s(h)\), so the probability of \(d\) more positions in \(D\) is at most \(\theta\) given \(h\); iterating \(j\) times gives \(\theta^j\), and (iii) follows. If (i) fails, the pure profiles of an invariant set \(E\), used at every visit, keep play in \(E\subseteq D\) forever, so (iii) fails.
\end{proof}

The argument is the familiar one for proper policies \cite{bertsekastsitsiklis1991}; for a distinguished return state in stochastic games it is in \nolinkurl{archive/one-risky-opportunity-with-strategic-return.md} (11 December 2026) of \cite{cowgill}, and a common return state reached under all joint strategies is the hypothesis of \nolinkurl{archive/public-monitoring-through-strategic-excursions.md}, \nolinkurl{archive/variable-duration-strategic-excursions-at-one-absorption-state.md}, \nolinkurl{archive/composite-exit-trials-with-strategic-return.md} (all 11 December 2026) and \nolinkurl{archive/strategic-proper-excursions-singleton.md} (10 December 2026). \textbf{From now on we assume the return condition}, and \(\theta\) is as in Lemma~\ref{lem:return} (with \(\theta=0\) if \(D=\varnothing\)).

\paragraph{Blocks and charts.}
A \emph{block history} is a public history \(w=(t,a_1,y_1,\ldots,a_k,y_k)\) that starts at \(t\) and whose positions \(\psi(y_l)\), \(l<k\), lie in \(D\). It is \emph{open} if \(k=0\) or \(\psi(y_k)\in D\); a \emph{return history} if \(k\ge1\) and \(\psi(y_k)=t\); and a \emph{terminal block history} if \(\psi(y_k)\in\Theta\). A \emph{block} is the play from a stage at \(t\) to the first closed (return or terminal) block history. By Lemma~\ref{lem:return}, under every joint policy a block ends almost surely, and it lasts more than \(1+jd\) stages with probability at most \(\theta^j\).

\begin{definition}[Chart]\label{def:chart}
A \emph{chart} \(g\) consists of a \emph{source} \(u=u_g\in K\); a \emph{depth} \(T_g\ge1\); a product mixed action \(x_g(w)\in\prod_i\Delta(A_i(s(w)))\) for every open block history \(w\) of length less than \(T_g\); a product row \(x^\infty_g(s)\) for every \(s\in D\), used at every open block history \(w\) of length at least \(T_g\) (we write \(x_g(w)=x^\infty_g(s(w))\) there); and a finite set \(V_g\subseteq K\) with a \emph{label} map \(\mathrm{lab}_g\) from return histories to \(V_g\).
\end{definition}

Under \emph{honest play} in \(g\) every player draws from \(x_g(w)\) at every open \(w\). Write \(\Pp_g\) for the honest law of the closed block history, \(\tau_g(z)\) for the honest probability that the block ends at a literal terminal of mark \(z\) (so \(\tau_g(\dagger)=0\)), \(e_g=\sum_z\tau_g(z)\), and \(C_g=\sum_w\Pp_g(w)\delta_{\mathrm{lab}_g(w)}\), the sum over return histories, for the honest law of the label on the event of a return. Then \(e_g+C_g(K)=1\). The \emph{honest output} is
\[
 Z_g=\sum_z\tau_g(z)R_z+\int v\,C_g(dv)\in K_0 .
\]
For a player \(i\) and a behavioral strategy \(\sigma'_i\) of \(i\) on open block histories, let the others draw from \(x_{g,-i}\), and define the \emph{stopped score} \(Y_i\) as follows. If at some open \(w\) player \(i\) plays an action outside \(\supp x_{g,i}(w)\) before the block closes, consider the first such \(w\): the signature is drawn from \(q(\cdot\mid s(w),a)\) with the realized actions \(a\), and \(Y_i=r_i(\mu(\psi(y)))\) if \(\psi(y)\in\Theta\), and \(Y_i=m_i(\psi(y))\) if \(\psi(y)\) is a live state (\(t\) included). Otherwise \(Y_i=r_i(z)\) if the block ends at a terminal of mark \(z\), and \(Y_i=\cs{\mathrm{lab}_g(w)}_i\) if it ends at a return history \(w\). The \emph{whole-block deviation value} is
\[
 U_{g,i}=\sup_{\sigma'_i}\Ee_{\sigma'_i,x_{g,-i}}[Y_i]\in[-R,R].
\]
The block ends almost surely under every \(\sigma'_i\), by Lemma~\ref{lem:return}, so \(U_{g,i}\) is well defined. Before \(i\)'s first action outside its support, the others' actions lie in their supports almost surely, so every return history at which \(Y_i\) uses a label has positive honest probability; labels at return histories of honest probability zero never matter. \(U_{g,i}\) is the value of a best reply over the whole block, against which every adaptation of \(i\) inside the block is allowed; it is not a stage-by-stage condition. Its first unsupported action is priced at the security value of the actual successor, never at an assigned promise. These prices are used only in the analysis; in the profiles we build, an unsupported action is followed by an actual punishment. Pricing a deviation inside an excursion at the security value of the realized successor, with a comparison over the whole excursion, is in \nolinkurl{archive/public-monitoring-through-strategic-excursions.md} and \nolinkurl{archive/composite-exit-trials-with-strategic-return.md} (11 December 2026) of \cite{cowgill}, and the caps of \nolinkurl{archive/full-game-ceiling-certificates.md} use the same prices.

\paragraph{Energy and normalized summaries.}
The \emph{energy} of a chart is
\[
 b_g=e_g+\int|v-u|^2\,C_g(dv).
\]
Let \(\mathbb S\) be the unit sphere of \(\X\) and \(\Lambda=[0,2\rho_0]\times\mathbb S\), a compact set of pairs (length, direction). If \(b_g>0\), the \emph{normalized summary} of \(g\) is \(\chi(g)=(u,d_g,M_g,k_g)\), with
\[
 k_g(z)=\frac{\tau_g(z)}{b_g},\qquad d_g=\frac1{b_g}\int(v-u)\,C_g(dv),\qquad
 M_g=\frac1{b_g}\int_{v\ne u}|v-u|^2\,\delta_{(|v-u|,\,(v-u)/|v-u|)}\,C_g(dv),
\]
and \(\lambda_g=\sum_zk_g(z)=e_g/b_g\). Thus \(M_g\) is a measure on \(\Lambda\) of mass \(1-\lambda_g\), and \(0\le k_g(z)\le\lambda_g\le1\). Its \emph{relative defect} is
\[
 \dfc(g)=\frac1{b_g}\max\Bigl\{|Z_g-u|,\ \max_i(U_{g,i}-\cs u_i)_+\Bigr\}.
\]
Since \(\int(v-u)C_g(dv)=Z_g-\sum_z\tau_g(z)R_z-(1-e_g)u\), dividing by \(b_g\) gives the \emph{drift identity}
\begin{equation}\label{eq:drift}
 d_g=\frac{Z_g-u}{b_g}+\sum_zk_g(z)(u-R_z),\qquad\text{so}\qquad |d_g|\le\dfc(g)+2\rho_0\lambda_g .
\end{equation}

\paragraph{The summary space and the graph.}
For \(c>0\) let \(\mathcal G_c=K\times\{d\in\X:|d|\le c\}\times\mathcal M_{\le1}(\Lambda)\times[0,1]^{\cZ}\), where \(\mathcal M_{\le1}(\Lambda)\) is the set of nonnegative Borel measures on \(\Lambda\) of mass at most one with the weak topology, metrized by the bounded-Lipschitz distance. \(\mathcal G_c\) is a compact metric space (Prokhorov's theorem on the compact set \(\Lambda\)), and we give it the product metric. A point \(\chi=(u,d,M,k)\) has \(\lambda(\chi)=\sum_zk_z\). For \(\delta>0\) let \(\mathcal C_\delta=\{\chi(g):\ g\text{ a chart},\ b_g>0,\ \dfc(g)\le\delta\}\).

\begin{definition}[Normal graph]\label{def:graph}
\(\Gamma_+=\bigcap_{0<\delta\le1}\overline{\mathcal C_\delta}\), the closures taken in \(\mathcal G_{1+2\rho_0}\).
\end{definition}

By \eqref{eq:drift}, \(\mathcal C_\delta\subseteq\mathcal G_{1+2\rho_0}\) for \(\delta\le1\), so the definition makes sense, and \(\Gamma_+\) is the set of limits of \(\chi(g_m)\) along charts with \(b_{g_m}>0\) and \(\dfc(g_m)\to0\): such a limit lies in every \(\overline{\mathcal C_\delta}\), and conversely a point of \(\Gamma_+\) is within \(1/m\) of some \(\chi(g_m)\in\mathcal C_{1/m}\).

\begin{lemma}[The normal graph]\label{lem:graph}
\(\Gamma_+\) is compact, and every \(\chi=(u,d,M,k)\in\Gamma_+\) satisfies: (a) \(d=\lambda u-\sum_zk_zR_z\), with \(\lambda=\lambda(\chi)\); (b) \(M(\Lambda)=1-\lambda\) and \(\lambda\in[0,1]\); (c) \(u+l\omega\in K\) for \(M\)-almost every \((l,\omega)\); (d) \(k_\dagger=0\).
\end{lemma}

\begin{proof}
\(\Gamma_+\) is an intersection of closed subsets of the compact space \(\mathcal G_{1+2\rho_0}\). Each condition holds on every chart summary and defines a closed set, up to an error that vanishes with the defect. (a) By \eqref{eq:drift}, \(|d_g-\lambda_gu+\sum_zk_g(z)R_z|=|Z_g-u|/b_g\le\dfc(g)\), and the left side is continuous in \(\chi\). (b) \(M_g(\Lambda)=1-\lambda_g\), and the mass of a measure on the compact \(\Lambda\) is continuous in the weak topology. (c) For a chart, every atom of \(M_g\) has \(u+l\omega=v\in K\); the function \((u,M)\mapsto\int\mathrm{dist}(u+l\omega,K)\,M(dl,d\omega)\) is continuous (the integrand is jointly continuous and bounded) and vanishes on chart summaries, hence on their closure. (d) \(k_g(\dagger)=0\) for every chart.
\end{proof}

In particular, on \(\Gamma_+\) the drift is determined by the other coordinates, and \(|d|\le2\rho_0\).

\paragraph{The operator.}
For \(f\in C^2(\X)\) and \((u,l,\omega)\in\X\times\Lambda\) let
\[
 \Phi_f(u,l,\omega)=\int_0^1(1-r)\,\omega^{\mathsf T}D^2f(u+rl\omega)\,\omega\,dr,
\]
which equals \((f(u+l\omega)-f(u)-l\nabla f(u)\cdot\omega)/l^2\) for \(l>0\) and \(\omega^{\mathsf T}D^2f(u)\omega/2\) for \(l=0\), and is jointly continuous. For \(\chi=(u,d,M,k)\) put
\begin{equation}\label{eq:oper}
 \cA_\chi f=\nabla f(u)\cdot d+\int_\Lambda\Phi_f(u,l,\omega)\,M(dl,d\omega)-\lambda(\chi)f(u).
\end{equation}

\begin{lemma}[The operator]\label{lem:oper}
Let \(f\in C^2(\X)\).
\begin{enumerate}
\item[(a)] \(\chi\mapsto\cA_\chi f\) is continuous on \(\mathcal G_c\) for every \(c\).
\item[(b)] For every chart with \(b_g>0\), \(b_g\cA_{\chi(g)}f=\int f\,dC_g-f(u)\), and \(b_g\cA_{\chi(g)}f+\sum_z\tau_g(z)f(R_z)=\Ee_g[f(\text{score})]-f(u)\), where the score is \(R_z\) at a terminal of mark \(z\) and the label at a return.
\item[(c)] For \(\chi\in\Gamma_+\), \(|\cA_\chi f|\le c_K\|f\|_{C^2(K_0)}\), where \(c_K=2\rho_0+2\) and \(\|f\|_{C^2(K_0)}\) is the largest of the suprema over \(K_0\) of \(|f|\), \(|\nabla f|\) and the operator norm of \(D^2f\). If \(f\) is affine, \(\cA_\chi f=-\sum_zk_zf(R_z)\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first and last terms are continuous. For the middle term, \(\Phi_f\) is uniformly continuous on the compact set \(K_0\times\Lambda\) (we use \(K\subseteq K_0\)); if \((u_m,M_m)\to(u,M)\), then \(\sup_\Lambda|\Phi_f(u_m,\cdot)-\Phi_f(u,\cdot)|\to0\) and \(\int\Phi_f(u,\cdot)\,dM_m\to\int\Phi_f(u,\cdot)\,dM\), with masses at most one. (b) For \(v\ne u\) write \(v=u+l\omega\); then \(l^2\Phi_f(u,l,\omega)=f(v)-f(u)-\nabla f(u)\cdot(v-u)\). Hence
\begin{align*}
 b_g\cA_{\chi(g)}f&=\nabla f(u)\cdot\!\int(v-u)\,dC_g+\int_{v\ne u}\bigl(f(v)-f(u)-\nabla f(u)\cdot(v-u)\bigr)dC_g-e_gf(u)\\
 &=\int(f(v)-f(u))\,dC_g-e_gf(u),
\end{align*}
which is \(\int f\,dC_g-f(u)\) because \(C_g(K)+e_g=1\). Adding \(\sum_z\tau_g(z)f(R_z)\) gives the second formula. (c) By Lemma~\ref{lem:graph}, \(|d|\le\lambda\max_z|u-R_z|\le2\rho_0\), \(M(\Lambda)\le1\), and \(u+rl\omega\in K\subseteq K_0\) for \(r\in[0,1]\) and \(M\)-almost every \((l,\omega)\), by convexity of \(K\); so \(|\Phi_f|\le\frac12\|f\|_{C^2(K_0)}\) \(M\)-almost everywhere and the bound follows. If \(f\) is affine, \(\Phi_f=0\), and with (a) of Lemma~\ref{lem:graph}, \(\nabla f\cdot(\lambda u-\sum_zk_zR_z)-\lambda f(u)=-\sum_zk_zf(R_z)\).
\end{proof}

\paragraph{Never-ending play.}
A set \(S_0\subseteq S\) with \(t\in S_0\) is \emph{zero-safe} if there are product rows \(x_s\in\prod_i\Delta(A_i(s))\), \(s\in S_0\), such that: (Z1) for every \(s\in S_0\), every \(a\in\prod_i\supp x_{s,i}\) and every \(y\) with \(q(y\mid s,a)>0\), \(\psi(y)\in S_0\); and (Z2) for every \(s\in S_0\), every \(i\) and every \(b\in A_i(s)\),
\[
 \Ee_{b,x_{s,-i}}\bigl[\ind_{\{\psi(y)\in\Theta\}}r_i(\mu(\psi(y)))+\ind_{\{\psi(y)\in S\}}m_i(\psi(y))\bigr]\le0 .
\]
The \emph{zero commitment} with tolerance \(\xi\) from a history at a state of \(S_0\) is: every player draws from \(x_{s}\) at the current state \(s\), until the first stage at which some action lies outside the support of its row; then the least index \(j\) among the players with such an action is punished from the next history, if it is live, with tolerance \(\xi\) (Lemma~\ref{lem:security}(a)), for ever.

\begin{lemma}[Zero commitment]\label{lem:zero}
Let \(S_0\) be zero-safe. Under the zero commitment from a state of \(S_0\), honest play never ends and pays zero, and every strategy of every player \(i\) has expected terminal payoff at most \(\xi\). Consequently \(m_i(s)\le0\) for all \(i\) and \(s\in S_0\); in particular \(R_\dagger\in K\).
\end{lemma}

\begin{proof}
Under honest play every joint action lies in the product of supports, so by (Z1) play stays in \(S_0\) and never ends. Let \(i\) deviate; the others' actions lie in their supports almost surely. Before \(i\)'s first action outside its support, play stays in \(S_0\) and is live, by (Z1). If there is no such action, the payoff is zero. If the first one is \(b\) at a history \(h\) at state \(s\), then, given \(h\) and \(b\), the others draw from \(x_{s,-i}\); a literal terminal pays \(r_i\), and a live successor \(s'\) starts the punishment of \(i\), under which \(i\)'s conditional expected payoff is at most \(m_i(s')+\xi\) (Lemma~\ref{lem:security}(a)). By (Z2) the conditional expected payoff is at most \(\xi\). Hence the payoff is at most \(\xi\). The commitment, seen from \(i\), is an ordinary profile of the others, so \(m_i(s)\le\xi\) for every \(\xi>0\).
\end{proof}

This is the terminal-payoff form of \cite[Lemma~8]{companion}, which shows that a profile that never absorbs and satisfies a one-step condition priced at the security values of the successors gives zero as a uniform equilibrium payoff.

\begin{definition}[The graph]\label{def:fullgraph}
If a zero-safe set exists, let \(\chi_\dagger=(R_\dagger,0,0,\mathbf e_\dagger)\) (source \(R_\dagger\), no drift, no jumps, \(k=\mathbf e_\dagger\)) and \(\Gamma=\Gamma_+\cup\{\chi_\dagger\}\); otherwise \(\Gamma=\Gamma_+\).
\end{definition}

By Lemma~\ref{lem:zero}, \(R_\dagger\in K\) when the extra point is present, so \(\chi_\dagger\in\mathcal G_{1+2\rho_0}\); it satisfies (a)--(c) of Lemma~\ref{lem:graph} with \(\lambda=1\), it is not in \(\Gamma_+\) because \(k_\dagger=1\), \(\Gamma\) is compact, and \(\cA_{\chi_\dagger}f=-f(R_\dagger)\). Lemma~\ref{lem:oper}(c) holds on all of \(\Gamma\). The point \(\chi_\dagger\) represents the commitment to genuine zero-payoff play that never ends; it is not a new outcome of the game.

\section{The characterization}\label{sec:main}

A \emph{finite public controller} is a finite set \(Q\) of controller states with an initial state, a transition map that sends a controller state and the public outcome of a stage (state, actions, signature) to a controller state, and an output that assigns to each controller state and live state a product of mixed actions. The players draw privately and independently from the output at the current controller state and live state. The controller state is a function of the public history, so this is an ordinary profile.

\begin{theorem}[Common-return characterization]\label{thm:main}
Assume the return condition at \(t\). For \(\pi\in\Delta(\cZ)\), with \(q=q(\pi)\), the following are equivalent.
\begin{enumerate}
\item[(1)] \(\pi\) is a limiting law from \(t\) (Definition~\ref{def:limiting}).
\item[(2)] There is a finite nonnegative Borel measure \(\nu\) on \(\Gamma\) such that
\begin{equation}\label{eq:identity}
 \int_\Gamma\cA_\chi P\,d\nu(\chi)=-P(q)\qquad\text{for every polynomial }P\text{ on }\X .
\end{equation}
\end{enumerate}
Every measure \(\nu\) as in (2) satisfies \(1\le\nu(\Gamma)<2+nR^2\) (Lemma~\ref{lem:mass}). If (2) holds, then for every \(\epsilon>0\) there is an ordinary profile \(\sigma\) from \(t\), with no public randomizing device, such that \(\max_i\reg_i(\sigma)\le\epsilon\), \(|\gamma(\sigma)-\cs q|\le\epsilon\), and \(L_\sigma\) is within \(\epsilon\) of \(\pi\) in total variation, the mark \(\dagger\) included; this profile has a finite public controller (given Lemma~\ref{lem:security}(d)). If (1) holds, the payoffs \(\gamma(\sigma^k)\) of every sequence of profiles that witnesses (1) converge to \(\cs q\).
\end{theorem}

The proof that (1) implies (2) is in Section~\ref{sec:necessity}, and the proof that (2) implies (1), with the stated profile, is in Section~\ref{sec:sufficiency}. We first draw consequences of the identity.

\paragraph{What the identity says.}
For the constant test \(P=1\), \eqref{eq:identity} says \(\int\lambda\,d\nu=1\). For the coordinate \(P(x)=\lw x_z\) of the law part, Lemma~\ref{lem:oper}(c) gives \(\cA_\chi P=-k_z(\chi)\) on \(\Gamma\), so
\begin{equation}\label{eq:law}
 \int_\Gamma k_z\,d\nu=\pi_z\quad\text{for every }z\in\cZ,\qquad\text{in particular}\quad\pi_\dagger=\nu(\{\chi_\dagger\}),
\end{equation}
because \(k_\dagger=0\) on \(\Gamma_+\). So \(\pi_\dagger>0\) requires the extra point, that is, a zero-safe set. The payoff coordinates give \(\int\sum_zk_zr(z)\,d\nu=\cs q\), which also follows from \eqref{eq:law}. The law coordinates are needed: two marks with the same reward cannot be told apart by payoffs, and the law of the marks is a property of a single profile, which the payoff coordinates alone do not pin down.

\begin{lemma}[Polynomial approximation]\label{lem:density}
For every \(f\in C^2(\X)\) there are polynomials \(P_m\) with \(\|P_m-f\|_{C^2(K_0)}\to0\). Consequently, if \(\nu\) is a finite measure on \(\Gamma\) satisfying \eqref{eq:identity}, then \(\int_\Gamma\cA_\chi f\,d\nu=-f(q)\) for every \(f\in C^2(\X)\).
\end{lemma}

\begin{proof}
Let \(N=\dim\X\), let \(\upsilon\in C^\infty(\X)\) equal one on the \(1\)-neighborhood of \(K_0\) and vanish outside its \(2\)-neighborhood, and put \(g=\upsilon f\), a \(C^2\) function with compact support \(B\). For \(\beta>0\) let \(\phi_\beta(x)=(2\pi\beta^2)^{-N/2}e^{-|x|^2/(2\beta^2)}\). Then \(g*\phi_\beta\to g\) in \(C^2\), uniformly on \(\X\), as \(\beta\to0\), because derivatives commute with convolution and \(D^2g\) is uniformly continuous. Fix \(\beta\). For \(x\in K_0\) and \(y\in B\) put \(w=|x-y|^2/(2\beta^2)\in[0,W]\) and \(T_m(w)=\sum_{l\le m}(-w)^l/l!\). Then \(T_m'=-T_{m-1}\), \(T_m''=T_{m-2}\), and \(|e^{-w}-T_m(w)|\le W^{m+1}/(m+1)!\) on \([0,W]\); since \(w\) and its first two \(x\)-derivatives are bounded on \(K_0\times B\), the chain rule shows that \((2\pi\beta^2)^{-N/2}T_m(|x-y|^2/(2\beta^2))\) converges to \(\phi_\beta(x-y)\) with its first two \(x\)-derivatives, uniformly on \(K_0\times B\). Hence \(P_m(x)=\int_Bg(y)(2\pi\beta^2)^{-N/2}T_m(|x-y|^2/(2\beta^2))\,dy\), a polynomial in \(x\), converges to \(g*\phi_\beta\) in \(C^2(K_0)\). On \(K_0\), \(g=f\) with its derivatives. A diagonal choice gives the first claim. For the second, \(|\cA_\chi(f-P_m)|\le c_K\|f-P_m\|_{C^2(K_0)}\) on \(\Gamma\) by Lemma~\ref{lem:oper}(c), and \(|f(q)-P_m(q)|\to0\) because \(q\in K_0\); pass to the limit in \eqref{eq:identity}.
\end{proof}

\begin{lemma}[Mass]\label{lem:mass}
Every finite measure \(\nu\ge0\) on \(\Gamma\) satisfying \eqref{eq:identity} has
\[
 \nu(\Gamma)=1+\sum_z\pi_z|R_z-q|^2-\int_\Gamma\sum_zk_z|u-R_z|^2\,d\nu(\chi)\ \le\ 1+\tr\Cov_\pi(R_Z)<2+nR^2,
\]
where \(\tr\Cov_\pi(R_Z)=\sum_i\mathrm{Var}_\pi(r_i)+1-\sum_z\pi_z^2\) is the total variance of \(R_Z\) for a mark \(Z\) of law \(\pi\). Also \(\nu(\Gamma)\ge1\).
\end{lemma}

\begin{proof}
Let \(P(x)=|x|^2\), so \(\nabla P(u)=2u\) and \(\Phi_P=|\omega|^2=1\). For \(\chi\in\Gamma_+\), Lemma~\ref{lem:graph} gives
\[
 \cA_\chi P=2u\cdot\Bigl(\lambda u-\sum_zk_zR_z\Bigr)+(1-\lambda)-\lambda|u|^2=1-\lambda+\sum_zk_z|u-R_z|^2-\sum_zk_z|R_z|^2 ,
\]
using \(\lambda=\sum_zk_z\). At \(\chi_\dagger\), \(\cA P=-|R_\dagger|^2\), which is the same formula with \(\lambda=k_\dagger=1\) and \(u=R_\dagger\). Integrate against \(\nu\), use \eqref{eq:identity} for \(P\) and \eqref{eq:law}: \(\int(1-\lambda)\,d\nu+\int\sum_zk_z|u-R_z|^2\,d\nu-\sum_z\pi_z|R_z|^2=-|q|^2\). Since \(\sum_z\pi_z|R_z|^2-|q|^2=\sum_z\pi_z|R_z-q|^2\) and \(\int\lambda\,d\nu=1\), the formula for \(\nu(\Gamma)=\int\lambda\,d\nu+\int(1-\lambda)\,d\nu\) follows. The integral term is nonnegative. Finally \(\sum_z\pi_z|R_z-q|^2\) is the sum of the variances of the coordinates of \(R_Z\): each payoff coordinate has variance at most \(R^2\), and the law coordinates contribute \(\sum_z\pi_z(1-\pi_z)=1-\sum_z\pi_z^2<1\). The lower bound holds because \(\lambda\le1\) and \(\int\lambda\,d\nu=1\).
\end{proof}

So a bound on the mass in (2) would add nothing: every solution has mass less than \(2+nR^2\).

\begin{lemma}[Targets in the credit set]\label{lem:target}
If (2) holds, then \(q\in K\), that is, \(\cs q\ge m(t)\).
\end{lemma}

\begin{proof}
Fix \(i\) and let \(f(x)=((m_i(t)-\cs x_i)_+)^3\), a \(C^2\) function whose first and second derivatives vanish where \(\cs x_i\ge m_i(t)\). For \(\chi\in\Gamma_+\), \(u\in K\), so \(f(u)=0\) and \(\nabla f(u)=0\), and \(u+rl\omega\in K\) for \(r\in[0,1]\) and \(M\)-almost every \((l,\omega)\) (Lemma~\ref{lem:graph}(c) and convexity), so \(\Phi_f=0\) \(M\)-almost everywhere; hence \(\cA_\chi f=0\). If \(\chi_\dagger\in\Gamma\), then \(m(t)\le0\) by Lemma~\ref{lem:zero}, so \(f(R_\dagger)=0\) and \(\cA_{\chi_\dagger}f=0\). By Lemma~\ref{lem:density}, \(f(q)=0\), that is, \(\cs q_i\ge m_i(t)\).
\end{proof}

Under (1), \(\cs q\ge m(t)\) also follows directly: if \(\max_i\reg_i(\sigma^k)\le\epsilon_k\) and \(B_i\) is computed for \(\sigma^k\) at the initial history \((t)\), then \(\gamma_i(\sigma^k)\ge B_i((t))-\epsilon_k\ge m_i(t)-\epsilon_k\) by Lemma~\ref{lem:security}(b), and \(\gamma(\sigma^k)\to\cs q\) (the last claim of Theorem~\ref{thm:main}).

\paragraph{Nash play, not subgame-perfect play.}
Item (1) asks only for small regret at the initial state. At other histories the conditional regret of an \(\epsilon\)-Nash profile can be large; in the proof of necessity these conditional regrets cost nothing in the charts and enter only through a debt whose expectation is bounded by \(n\epsilon\). Every statement of this paper concerns this Nash criterion.

\begin{remark}[Uniform equilibria]\label{rem:uniform}
Make every signature a state, as in the proof of Lemma~\ref{lem:security}(c); the mark is then a function of the absorbing state. This is a finite recursive game in the sense of \cite[Section~3]{companion}, with the same public histories, and an ordinary \(\epsilon\)-Nash profile from \(t\) is a terminal \(\epsilon\)-Nash profile there. By \cite[Corollary~11]{companion} and its proof (the inclusion of the limits of terminal payoffs in the uniform equilibrium payoffs, with the statement on the law of the pair of absorption time and absorbing state), if \(\pi\) is a limiting law, then for every \(\theta>0\) there is an ordinary profile that satisfies, with tolerance \(\theta\), the conditions of \cite[Section~3]{companion} for \(\cs q\) to be a uniform equilibrium payoff from \(t\), and whose mark law is within \(\theta\) of \(\pi\) in total variation. Conversely, the last step of the same proof shows that such a profile is terminal \(\theta\)-Nash, with the same mark law. So the limiting laws are also exactly the limits, as \(\theta\to0\), of the mark laws of ordinary profiles that satisfy with tolerance \(\theta\) the conditions of \cite[Section~3]{companion} for some uniform equilibrium payoff from \(t\). The companion credits the equality of the two payoff sets to \nolinkurl{archive/recursive-uniformization.md} of \cite{cowgill}.
\end{remark}

\section{Necessity}\label{sec:necessity}

This section proves that (1) implies (2) in Theorem~\ref{thm:main}. Throughout, \(\sigma\) is an ordinary profile from \(t\) with \(\max_i\reg_i(\sigma)\le\epsilon\), where \(0<\epsilon\le1/4\), and \(\Pp\) is its law. Let \(h_k\) be the public history after \(k\) stages, frozen at the end of play if play ends earlier.

\paragraph{Accounts.}
For every public history \(h\), of positive probability or not, let \(V_i(h)\) be \(i\)'s expected terminal payoff under \(\sigma[h]\), let \(B_i(h)=\sup_{\sigma'_i}\gamma^{s(h)}_i(\sigma'_i,\sigma_{-i}[h])\) be the value of a best reply against the continuation of the others, and let \(c(h)\in\Delta(\cZ)\) be the law of the mark under \(\sigma[h]\). At a terminal history of mark \(z\), \(V_i=B_i=r_i(z)\) and \(c=\mathbf e_z\). Put \(X(h)=(B(h),c(h))\in K_0\).

\begin{lemma}[Accounts]\label{lem:accounts}
(a) \(V_i\le B_i\) everywhere, and \(B_i(h_0)\le V_i(h_0)+\epsilon\). (b) For every live \(h\) and every \(b\in A_i(s(h))\), \(B_i(h)\ge\Ee[B_i(h')\mid h,\ i\text{ plays }b]\), where \(h'=(h,a,y)\) and the others draw from \(\sigma_{-i}(h)\). (c) Under \(\Pp\), \((B_i(h_k))_k\) is a bounded supermartingale, \((V_i(h_k))_k\) and \((c(h_k))_k\) are bounded martingales, and \(G_k=\sum_i(B_i-V_i)(h_k)\) is a nonnegative supermartingale with \(G_0\le n\epsilon\). (d) \(B_i(h)\ge m_i(s(h))\) at every live \(h\).
\end{lemma}

\begin{proof}
(a) The honest continuation is one strategy of \(i\); and \(B_i(h_0)-V_i(h_0)=\reg_i(\sigma)\). (b) Fix \(\delta>0\). For each of the finitely many \(h'=(h,a,y)\) choose a strategy of \(i\) from \(h'\) within \(\delta\) of \(B_i(h')\) (at a terminal \(h'\) there is nothing to choose). Playing \(b\) at \(h\) and then the chosen strategy is a strategy of \(i\) from \(h\), so \(B_i(h)\ge\Ee[B_i(h')\mid h,b]-\delta\). (c) Averaging (b) over \(b\sim\sigma_i(h)\) gives the supermartingale property; \(V_i\) and \(c\) are conditional expectations of the terminal payoff and of the indicator vector of the mark. (d) is Lemma~\ref{lem:security}(b).
\end{proof}

These are the accounts (B1)--(B4) of \cite[Section~3]{companion}, there for discounted payoffs, in the terminal-payoff form used with inequality~(9) in the proof of \cite[Corollary~11]{companion}; continuation accounts bounded below by the security value also at histories of probability zero are in \nolinkurl{archive/subsequence-equilibrium-transfer.md} and in the extraction step of \nolinkurl{archive/full-game-ceiling-certificates.md} (both 10 December 2026) of \cite{cowgill}.

\paragraph{Blocks and debts.}
Let \(\kappa_0=0\). If \(h_{\kappa_j}\) is live (then \(s(h_{\kappa_j})=t\)), let \(\kappa_{j+1}\) be the end of the block that starts there: the first \(k>\kappa_j\) at which play is at \(t\) or has ended. If \(h_{\kappa_j}\) is terminal, put \(\kappa_{j+1}=\kappa_j\). The honest profile is a joint policy, so by Lemma~\ref{lem:return} every \(\kappa_j\) is finite almost surely. We call \(h_{\kappa_j}\) a \emph{block start} if it is live. Put \(X_j=X(h_{\kappa_j})\) and let \(\mathcal F_j\) be generated by \(h_{\kappa_j}\). Bounded supermartingales and martingales can be sampled at almost surely finite stopping times, so
\[
 \zeta_{ij}=\cs{(X_j)}_i-\Ee[\cs{(X_{j+1})}_i\mid\mathcal F_j]\ge0,\qquad \Ee[\lw{(X_{j+1})}\mid\mathcal F_j]=\lw{(X_j)} .
\]
For every \(J\), \(\sum_{j<J}\Ee\zeta_{ij}=B_i(h_0)-\Ee B_i(h_{\kappa_J})\le B_i(h_0)-\Ee V_i(h_{\kappa_J})=B_i(h_0)-V_i(h_0)\le\epsilon\), so by monotone convergence
\begin{equation}\label{eq:debt}
 \Ee\sum_j\zeta_{ij}\le\epsilon\qquad\text{for every }i .
\end{equation}

\paragraph{Energy.}
At a block start \(h=h_{\kappa_j}\), let \(e(h)\) be the conditional probability that the block ends at a literal terminal, \(\tau_h(z)\) that it ends at a terminal of mark \(z\), and \(C_h\) the conditional law of \(X_{j+1}\) on the event that the block returns to \(t\). Put \(b(h)=e(h)+\int|v-X(h)|^2\,C_h(dv)\).

\begin{lemma}[Energy]\label{lem:energy}
\(\Ee\sum_jb(h_{\kappa_j})\le2+nR^2+2nR\epsilon\), the sum over block starts.
\end{lemma}

\begin{proof}
For each coordinate \(p\) of \(\X\), \((X_{j+1,p}-X_{j,p})^2=X_{j+1,p}^2-X_{j,p}^2-2X_{j,p}(X_{j+1,p}-X_{j,p})\), so
\[
 \Ee\bigl[(X_{j+1,p}-X_{j,p})^2\mid\mathcal F_j\bigr]=\Ee\bigl[X_{j+1,p}^2-X_{j,p}^2\mid\mathcal F_j\bigr]+2X_{j,p}\bigl(X_{j,p}-\Ee[X_{j+1,p}\mid\mathcal F_j]\bigr).
\]
The last term is \(2X_{j,i}\zeta_{ij}\le2R\zeta_{ij}\) for a payoff coordinate \(i\) (rewards may be negative, but \(|X_{j,i}|\le R\) and \(\zeta_{ij}\ge0\)) and zero for a law coordinate. Summing over coordinates and \(j<J\) and using \eqref{eq:debt},
\[
 \Ee\sum_{j<J}|X_{j+1}-X_j|^2\le\Ee|\cs{(X_J)}|^2+\bigl(\Ee|\lw{(X_J)}|^2-|\lw{(X_0)}|^2\bigr)+2nR\epsilon\le nR^2+1+2nR\epsilon,
\]
because the squared norm of a probability vector is at most one. At a block start, \(\int|v-X(h)|^2C_h(dv)=\Ee[|X_{j+1}-X_j|^2\ind_{\{\text{return}\}}\mid\mathcal F_j]\), and \(\Ee\sum_je(h_{\kappa_j})\) is the probability that play ends at a literal terminal, at most one. Let \(J\to\infty\).
\end{proof}

The law coordinates are kept on purpose: their quadratic variation is part of the energy, and they cannot be recovered from payoffs. Labels for the terminal law at every node, with the identity obtained by telescoping the second moments of the law martingale, are in \nolinkurl{archive/a-finite-test-for-terminal-laws-with-supported-action-incentives.md} (11 December 2026) of \cite{cowgill}; an energy estimate of this kind is used in \nolinkurl{archive/why-the-mass-of-finite-bellman-balances-must-grow.md}, and the bound by the conditional terminal variance on the expected sum of squared increments of a bounded payoff martingale is used in \nolinkurl{archive/where-small-own-action-payoff-changes-can-accumulate.md} (both 11 December 2026).

\paragraph{Raw charts.}
A \emph{generalized chart} is defined as a chart (Definition~\ref{def:chart}) except that it has a product mixed action at every open block history, with no depth and no stationary rows, and its labels form an arbitrary map from return histories to \(K\). Its quantities \(\tau,e,C,Z,U,b,\chi,\dfc\) are defined by the same formulas, and \eqref{eq:drift} and Lemma~\ref{lem:oper}(b) hold with the same proofs. At a block start \(h\) the \emph{raw chart} \(g(h)\) has source \(u=X(h)\), mixed actions \(\sigma(hw)\) at the open block histories \(w\), and labels \(\mathrm{lab}(w)=X(hw)\) at the return histories \(w\). Since \(s(hw)=t\) at a return, \(X(hw)\in K\) by Lemma~\ref{lem:accounts}(d); likewise \(u\in K\).

\begin{lemma}[Raw charts]\label{lem:raw}
Let \(h=h_{\kappa_j}\) be a block start and \(g=g(h)\). Then (a) \(b_g=b(h)\) and \(Z_g=\Ee[X_{j+1}\mid\mathcal F_j]\), so \(u-Z_g=(\zeta_{\cdot j},0)\); (b) \(U_{g,i}\le\cs u_i=B_i(h)\) for every \(i\); (c) if \(b(h)>0\), then \(b(h)\dfc(g)\le\sum_i\zeta_{ij}\); (d) if \(b(h)=0\), then \(e(h)=0\) and \(X_{j+1}=X_j\) almost surely given \(\mathcal F_j\).
\end{lemma}

\begin{proof}
(a) At a terminal block history of mark \(z\), \(X=R_z\); at a return history the label is \(X\). So the score of the block is \(X_{j+1}\), and its honest law given \(h\) is the law under \(g\).
(b) Fix a behavioral strategy \(\sigma'_i\) of \(i\) in the block and \(\delta>0\). In the game from \(h\), let \(i\) follow \(\sigma'_i\) until the block closes or until \(i\)'s first action outside the support of \(\sigma_i\); after that history \(h''\), let \(i\) play a strategy within \(\delta\) of \(B_i(h'')\) against \(\sigma_{-i}[h'']\) (countably many choices). This is a strategy of \(i\) from \(h\), so its payoff is at most \(B_i(h)\). Compare with the stopped score: at a terminal \(i\) receives \(Y_i\); at a return history \(hw\) the continuation earns at least \(B_i(hw)-\delta=Y_i-\delta\); after the first unsupported action, if the signature leads to a terminal the payoff is \(Y_i\), and if it leads to a live state \(s'\) the continuation earns at least \(B_i(h'')-\delta\ge m_i(s')-\delta=Y_i-\delta\), by Lemma~\ref{lem:accounts}(d). Hence \(\Ee[Y_i]-\delta\le B_i(h)\); let \(\delta\to0\) and take the supremum over \(\sigma'_i\).
(c) By (a) and (b), the incentive part of the defect is zero and \(|Z_g-u|=|\zeta_{\cdot j}|\le\sum_i\zeta_{ij}\).
(d) If \(b(h)=0\), then \(e(h)=0\) and \(\int|v-X(h)|^2C_h(dv)=0\), so \(C_h\) is the unit mass at \(X(h)\).
\end{proof}

So an \(\epsilon\)-Nash profile produces charts without incentive defect: the source credit is the best-reply value \(B\), not the honest value \(V\), and a large conditional regret \(B-V\) at a history appears only through the debt \(\zeta\). The payoff part of a source credit is a best-reply value, so in general \(\cs u\ne\sum_z\lw u_zr(z)\); charts allow this, and the sufficiency proof does not use such a relation.

\begin{lemma}[Truncation]\label{lem:truncation}
Let \(g\) be a generalized chart with \(b_g>0\). For every \(\delta>0\) there is a chart \(g'\) with the same source, \(b_{g'}>0\), distance at most \(\delta\) between \(\chi(g')\) and \(\chi(g)\), and \(\dfc(g')\le\dfc(g)+\delta\).
\end{lemma}

\begin{proof}
For \(T\ge1\) let \(g^T\) use the mixed actions of \(g\) at open block histories of length less than \(T\), fixed product rows on \(D\) after that, the labels of \(g\) at return histories of length at most \(T\), and the label \(u\) at longer return histories. There are finitely many block histories of length at most \(T\), so \(g^T\) is a chart. Under every behavioral strategy of \(i\) in the block, and under honest play, the laws of the closed block history under \(g\) and \(g^T\) agree on histories that close within \(T\) stages, together with the stopped scores there, and the event that the block lasts more than \(T\) stages has probability at most \(\eta_T=\theta^{\lfloor(T-1)/d\rfloor}\) under both (Lemma~\ref{lem:return}; \(\eta_T=0\) if \(D=\varnothing\)). Hence, for every bounded function \(F\) of the closed block history, \(|\Ee_gF-\Ee_{g^T}F|\le2\|F\|_\infty\eta_T\). Applied to the indicators of the marks, to \(v\), \(v-u\), \(|v-u|^2\) and \(|v-u|^2\psi(|v-u|,(v-u)/|v-u|)\) at returns (for bounded continuous \(\psi\) on \(\Lambda\)), and to the stopped scores (with a supremum over the same set of strategies), this shows that \(\tau,e,Z,\int(v-u)C\), \(b\), \(\int\psi\,b\,dM\) and \(U_{\cdot,i}\) of \(g^T\) converge to those of \(g\) as \(T\to\infty\). Since \(b_g>0\), the normalized quantities converge, \(M_{g^T}\to M_g\) weakly, and \(\dfc(g^T)\to\dfc(g)\). Take \(g'=g^T\) with \(T\) large.
\end{proof}

\paragraph{Never-ending play.}

\begin{lemma}[Play that never ends]\label{lem:never}
Let \(\sigma^k\) be ordinary profiles from \(t\) with \(\max_i\reg_i(\sigma^k)\le\epsilon_k\to0\) and \(\Pp_{\sigma^k}(\text{play never ends})\to p_\dagger>0\). Then a zero-safe set exists.
\end{lemma}

\begin{proof}
Write \(G^k\) and \(a^k(h)=\Pp_{\sigma^k}(\text{play ends}\mid h)\) for the objects of \(\sigma^k\). By the maximal inequality for the nonnegative supermartingale \(G^k\), \(\Pp(\sup_lG^k_l\ge\sqrt{\epsilon_k})\le n\sqrt{\epsilon_k}\). On the event that play never ends, \(a^k(h_l)\to0\) almost surely (L\'evy's zero--one law), and \(t\) is visited infinitely often, because every block ends (Lemma~\ref{lem:return}). For \(k\) so large that \(n\sqrt{\epsilon_k}<p_\dagger/2\), this event has positive probability jointly with \(\sup_lG^k_l<\sqrt{\epsilon_k}\), so there is a live history \(h^k\) at \(t\) with \(\Pp_{\sigma^k}(h^k)>0\), \(G^k(h^k)\le\sqrt{\epsilon_k}\) and \(a^k(h^k)\le1/k\).

Let \(x^k=\sigma^k[h^k]\), a profile from \(t\). There are countably many histories and the mixed actions lie in compact sets, so along a subsequence \(x^k(w)\to x^*(w)\) for every history \(w\) from \(t\); then \(\Pp_{x^k}(w)\to\Pp_{x^*}(w)\) for every finite \(w\). Let \(\Pp_{x^*}(w)>0\). Then: (i) \(a^k(h^kw)\le a^k(h^k)/\Pp_{x^k}(w)\to0\); in particular, if \(w\) were terminal, \(\Pp_{x^k}(w)\le a^k(h^k)\to0\) would contradict \(\Pp_{x^*}(w)>0\), so \(w\) is live, and \(x^*\) never ends. (ii) Since \(G^k\) is a nonnegative supermartingale, \(\Pp_{x^k}(w)G^k(h^kw)\le G^k(h^k)\), so \(G^k(h^kw)\to0\). (iii) \(|V^k_i(h^kw)|\le Ra^k(h^kw)\to0\), because play that never ends pays zero; with (ii), \(B^k_i(h^kw)\to0\). (iv) For every \(i\) and every \(b\in A_i(s(w))\), Lemma~\ref{lem:accounts}(b) and (d) give
\[
 B^k_i(h^kw)\ge\Ee_{b,x^k_{-i}(w)}\bigl[\ind_{\{\psi(y)\in\Theta\}}r_i(\mu(\psi(y)))+\ind_{\{\psi(y)\in S\}}m_i(\psi(y))\bigr],
\]
and the right side is continuous in \(x^k_{-i}(w)\); in the limit the corresponding expectation under \(x^*_{-i}(w)\) is at most zero. This includes actions \(b\) outside the support of \(x^*_i(w)\), and actions whose probability vanishes in the limit.

Let \(S_0=\{s(w):\Pp_{x^*}(w)>0\}\ni t\), choose for each \(s\in S_0\) one such \(w_s\) with \(s(w_s)=s\), and put \(x_s=x^*(w_s)\). If \(a\in\prod_i\supp x_{s,i}\) and \(q(y\mid s,a)>0\), then \(\Pp_{x^*}(w_s,a,y)>0\), so by (i) \((w_s,a,y)\) is live and \(\psi(y)\in S_0\): this is (Z1). (iv) at \(w_s\) is (Z2).
\end{proof}

This is the argument of \cite[Theorem~9(b)]{companion} and of the step on states with a non-absorbing limit in the proof of \cite[Corollary~11]{companion}; the extraction of a safe class from equilibrium play that never ends with positive probability, by conditional Borel--Cantelli arguments, is in \nolinkurl{archive/a-finite-test-for-equilibrium-with-eternal-survival.md} (11 December 2026) of \cite{cowgill}. If the probability of never-ending play tends to a positive limit but no zero-safe set exists, the lemma is contradicted; so without a zero-safe set every limiting law has \(\pi_\dagger=0\), in agreement with \eqref{eq:law}.

\paragraph{Telescoping, and the proof that (1) implies (2).}
Fix \(f\in C^2(\X)\) and write \(\|f\|=\|f\|_{C^2(K_0)}\). At a block start \(h=h_{\kappa_j}\), Lemma~\ref{lem:raw}(a),(d) and Lemma~\ref{lem:oper}(b) give
\begin{equation}\label{eq:onestep}
 \Ee[f(X_{j+1})-f(X_j)\mid\mathcal F_j]=\ind_{\{b(h)>0\}}\,b(h)\,\cA_{\chi(g(h))}f+\sum_z\tau_h(z)f(R_z).
\end{equation}
Write \(b=b(h)\), \(g=g(h)\). From \(b\cA_{\chi(g)}f=\nabla f(u)\cdot\int(v-u)\,dC_g+\int l^2\Phi_f\,dC_g-e_gf(u)\), with \(|\Phi_f|\le\|f\|/2\) on segments in \(K\), and \(|\int(v-u)\,dC_g|=|Z_g-u-\sum_z\tau_g(z)(R_z-u)|\le|Z_g-u|+2\rho_0e_g\),
\begin{equation}\label{eq:opbound}
 |b\,\cA_{\chi(g)}f|\le c_K\|f\|\,(b+|Z_g-u|)\le c_K\|f\|\,b\,(1+\dfc(g)).
\end{equation}
By Lemma~\ref{lem:energy}, \eqref{eq:debt} and Lemma~\ref{lem:raw}(c), the right side of \eqref{eq:onestep} is summable in expectation over block starts. Sum \eqref{eq:onestep} over \(j<J\), take expectations and let \(J\to\infty\). The terminal terms give \(\sum_{z\ne\dagger}\Pp(z)f(R_z)\), where \(\Pp(z)\) is the probability of mark \(z\), since play ends in at most one block. On the left, \(X_J=R_z\) eventually on plays that end at mark \(z\). On plays that never end, \(c(h_l)\to\mathbf e_\dagger\) and \(V_i(h_l)\to0\) almost surely (L\'evy's zero--one law), and \(B_i(h_l)\) converges almost surely to some \(B^\infty_i\ge0\); by Fatou's lemma for the nonnegative supermartingale \(G\), \(\Ee[\sum_iB^\infty_i;\ \text{never ends}]\le G_0\le n\epsilon\). By bounded convergence, and since \(f\) is \(\|f\|\)-Lipschitz on \(K_0\),
\[
 \Bigl|\Ee\sum_{j:\,b>0}b(h_{\kappa_j})\,\cA_{\chi(g(h_{\kappa_j}))}f+f(X_0)-\Pp(\dagger)f(R_\dagger)\Bigr|\le n\epsilon\|f\| .
\]
Split the block starts with \(b>0\) into \emph{good} ones, with \(\dfc(g(h))\le\sqrt\epsilon\), and the others. By Lemma~\ref{lem:raw}(c) and \eqref{eq:debt}, the others carry \(\Ee\sum b\le\Ee\sum b\,\dfc/\sqrt\epsilon\le n\sqrt\epsilon\), and by \eqref{eq:opbound} they contribute at most \(c_K\|f\|(n\sqrt\epsilon+n\epsilon)\). At each good block start choose, by Lemma~\ref{lem:truncation}, a chart \(g^*(h)\) with distance at most \(\epsilon\) from \(\chi(g(h))\) and \(\dfc(g^*(h))\le\sqrt\epsilon+\epsilon\le1\). Both summaries lie in the compact space \(\mathcal G_{1+2\rho_0}\), by \eqref{eq:drift}, on which \(\chi\mapsto\cA_\chi f\) is uniformly continuous (Lemma~\ref{lem:oper}(a)); let \(\omega_f\) be its modulus of continuity. Define
\[
 \nu_\epsilon=\Ee\sum_{j:\ h_{\kappa_j}\text{ good}}b(h_{\kappa_j})\,\delta_{\chi(g^*(h_{\kappa_j}))},
\]
a measure on \(\overline{\mathcal C_{\sqrt\epsilon+\epsilon}}\) of mass at most \(2+nR^2+2nR\epsilon\) (Lemma~\ref{lem:energy}). Then
\begin{equation}\label{eq:approxid}
 \Bigl|\int\cA_\chi f\,d\nu_\epsilon(\chi)+f(X_0)-\Pp(\dagger)f(R_\dagger)\Bigr|\le\|f\|\bigl(n\epsilon+c_Kn(\sqrt\epsilon+\epsilon)\bigr)+(2+nR^2+2nR)\,\omega_f(\epsilon).
\end{equation}

Now let \(\sigma^k\) witness (1), with \(\max_i\reg_i(\sigma^k)\le\epsilon_k\), \(0<\epsilon_k\le1/4\) and \(\epsilon_k\to0\), laws \(L_{\sigma^k}\to\pi\), and let \(\nu_k=\nu_{\epsilon_k}\) and \(X^k_0\) be the objects above. The masses are bounded and \(\mathcal G_{1+2\rho_0}\) is compact and metrizable, so along a subsequence \(\nu_k\to\nu\) weakly. For each \(\delta>0\), \(\nu_k\) is carried by the closed set \(\overline{\mathcal C_\delta}\) once \(\sqrt{\epsilon_k}+\epsilon_k\le\delta\), so \(\nu\) is carried by it; hence \(\nu\) is carried by \(\Gamma_+\). Since \(\chi\mapsto\cA_\chi f\) is continuous and bounded on \(\mathcal G_{1+2\rho_0}\), \(\int\cA f\,d\nu_k\to\int\cA f\,d\nu\). Moreover \(X^k_0=(B(h_0),L_{\sigma^k})\) with \(|B_i(h_0)-\gamma_i(\sigma^k)|\le\epsilon_k\) and \(\gamma(\sigma^k)=\sum_zL_{\sigma^k}(z)r(z)\); so \(X^k_0\to q\) and \(\gamma(\sigma^k)\to\cs q\), which is the last claim of Theorem~\ref{thm:main}. Also \(\Pp_{\sigma^k}(\dagger)\to\pi_\dagger\). By \eqref{eq:approxid},
\[
 \int_{\Gamma_+}\cA_\chi f\,d\nu-\pi_\dagger f(R_\dagger)=-f(q)\qquad\text{for every }f\in C^2(\X).
\]
If \(\pi_\dagger=0\), \(\nu\) satisfies \eqref{eq:identity}. If \(\pi_\dagger>0\), Lemma~\ref{lem:never} gives a zero-safe set, so \(\chi_\dagger\in\Gamma\) and \(\cA_{\chi_\dagger}f=-f(R_\dagger)\); then \(\nu+\pi_\dagger\delta_{\chi_\dagger}\) satisfies \eqref{eq:identity}. This proves that (1) implies (2). \(\square\)

The measure records, through \eqref{eq:law}, the law of the marks of the limit, never-ending play included; it does not record calendar times or full histories.

\section{Sufficiency}\label{sec:sufficiency}

This section proves that (2) implies (1) in Theorem~\ref{thm:main}, with the stated profiles. Fix a finite measure \(\nu\ge0\) on \(\Gamma\) satisfying \eqref{eq:identity}, and put \(M_\nu=\nu(\Gamma)<2+nR^2\) (Lemma~\ref{lem:mass}). By Lemma~\ref{lem:target}, \(q\in K\); by Lemma~\ref{lem:density}, \eqref{eq:identity} holds for every \(f\in C^2(\X)\). The construction uses analysis randomization only to select one deterministic plan before play; play itself uses independent private draws and the actual public transitions. We use no existence theorem for controlled processes: the measure is not turned into a process with occupation \(\nu\), but into a finite chain whose occupation is controlled by the identity.

\paragraph{Smoothing.}
Let \(N=\dim\X\) and, for \(\beta>0\), \(\phi_\beta(x)=(2\pi\beta^2)^{-N/2}e^{-|x|^2/(2\beta^2)}\). For \(\chi\in\mathcal G_c\) and \(x\in\X\) let \(a_\chi(x)=\cA_\chi f_x\), where \(f_x(z)=\phi_\beta(x-z)\).

\begin{lemma}[Smoothed identity]\label{lem:smooth}
(a) For every \(c\), \(\chi\mapsto a_\chi\) is a continuous map from \(\mathcal G_c\) into \(L^1(\X)\), and \((\chi,x)\mapsto a_\chi(x)\) is continuous. (b) For a chart with \(b_g>0\), \(a_{\chi(g)}(x)=b_g^{-1}\bigl(\int\phi_\beta(x-v)\,C_g(dv)-\phi_\beta(x-u)\bigr)\). (c) \(a_{\chi_\dagger}(x)=-\phi_\beta(x-R_\dagger)\). (d) \(\int_\Gamma a_\chi(x)\,d\nu(\chi)=-\phi_\beta(x-q)\) for every \(x\).
\end{lemma}

\begin{proof}
(a) Since \(\nabla f_x(u)=-\nabla\phi_\beta(x-u)\) and \(D^2f_x=D^2\phi_\beta(x-\cdot)\),
\begin{gather*}
 a_\chi(x)=-d\cdot\nabla\phi_\beta(x-u)+\int_\Lambda F_{u,l,\omega}(x)\,M(dl,d\omega)-\lambda\phi_\beta(x-u),\\
 F_{u,l,\omega}(x)=\int_0^1(1-r)\,\omega^{\mathsf T}D^2\phi_\beta(x-u-rl\omega)\,\omega\,dr .
\end{gather*}
The functions \(\phi_\beta\), \(\nabla\phi_\beta\) and \(D^2\phi_\beta\) are bounded, continuous and integrable, and translation is continuous in \(L^1\); so the first and last terms are continuous in \((u,d,\lambda)\) with values in \(L^1\), and \((u,l,\omega)\mapsto F_{u,l,\omega}\) is continuous into \(L^1\), hence uniformly continuous on the compact \(K\times\Lambda\). Let \(\chi_m\to\chi\). Then \(\|\int F_{u_m,\cdot}\,dM_m-\int F_{u,\cdot}\,dM_m\|_1\to0\) by uniform continuity (masses at most one; the \(L^1\) norm of a mixture is bounded by Tonelli's theorem by the mixture of the norms). For a finite partition of unity \((\psi_l)\) on \(\Lambda\) by functions supported in sets on which \(F_{u,\cdot}\) varies by at most \(\eta\) in \(L^1\), with points \(\lambda_l\) in these sets, \(\|\int F_{u,\cdot}\,dM'-\sum_l(\int\psi_l\,dM')F_{u,\lambda_l}\|_1\le\eta\) for \(M'=M_m\) and \(M'=M\), and \(\int\psi_l\,dM_m\to\int\psi_l\,dM\). This gives continuity into \(L^1\). Joint continuity in \((\chi,x)\) follows in the same way with the supremum norm, since the three functions are also uniformly continuous. (b) and (c) are Lemma~\ref{lem:oper}(b) and the definition of \(\chi_\dagger\). (d) is \eqref{eq:identity} for \(f_x\).
\end{proof}

\begin{lemma}[A finite collection of charts]\label{lem:collection}
For every \(r_0>0\) and \(\eta\in(0,1]\) there are charts \(g_1,\ldots,g_J\) with \(b_{g_j}>0\) and \(\dfc(g_j)\le\eta\), weights \(w_j>0\), and \(w_\dagger=\nu(\{\chi_\dagger\})\) (zero if \(\chi_\dagger\notin\Gamma\)), such that \(\sum_jw_j+w_\dagger=M_\nu\) and the \emph{residual}
\[
 \mathrm{res}=\sum_jw_j\,a_{\chi(g_j)}+w_\dagger\,a_{\chi_\dagger}+\phi_\beta(\cdot-q)
\]
satisfies \(\|\mathrm{res}\|_1\le r_0\).
\end{lemma}

\begin{proof}
Let \(\omega_a\) be the modulus of uniform continuity of \(\chi\mapsto a_\chi\) on the compact \(\mathcal G_{1+2\rho_0}\) (Lemma~\ref{lem:smooth}(a)). Partition \(\Gamma_+\) into finitely many nonempty Borel cells \(Q_l\) of diameter at most \(\delta_1\), drop those of \(\nu\)-measure zero, pick \(\chi_l\in Q_l\) and put \(w_l=\nu(Q_l)\). By Lemma~\ref{lem:smooth}(d) and Tonelli's theorem,
\[
 \Bigl\|\sum_lw_la_{\chi_l}+w_\dagger a_{\chi_\dagger}+\phi_\beta(\cdot-q)\Bigr\|_1\le\sum_l\int_{Q_l}\|a_\chi-a_{\chi_l}\|_1\,d\nu(\chi)\le M_\nu\,\omega_a(\delta_1).
\]
Since \(\chi_l\in\Gamma_+\subseteq\overline{\mathcal C_\eta}\), there is a chart \(g_l\) with \(b_{g_l}>0\), \(\dfc(g_l)\le\eta\) and \(\chi(g_l)\) within \(\delta_1\) of \(\chi_l\); both lie in \(\mathcal G_{1+2\rho_0}\), so \(\|a_{\chi(g_l)}-a_{\chi_l}\|_1\le\omega_a(\delta_1)\). Hence \(\|\mathrm{res}\|_1\le2M_\nu\omega_a(\delta_1)\le r_0\) for \(\delta_1\) small.
\end{proof}

Finitely many choices are made once; no measurable selection is needed. The order matters: \(\beta\) is fixed first, and the defect \(\eta\) and the residual \(r_0\) of the collection are chosen afterwards, because the modulus \(\omega_a\) depends on \(\beta\). Gaussian smoothing of a polynomial balance is the device of \nolinkurl{archive/polynomial-drift-certificates-for-path-rejection.md} (11 December 2026) of \cite{cowgill}, there for quitting games.

\paragraph{A killed chain.}
Fix such a collection; index the atom, if \(w_\dagger>0\), by \(j=\dagger\), with source \(u_\dagger=R_\dagger\) and \(b_\dagger=1\). Write \(u_j,b_j,e_j,\tau_j,C_j\) for the data of \(g_j\), let \(\varrho(x)=\sum_jw_j\phi_\beta(x-u_j)\) (the sum including \(\dagger\)), so \(\int\varrho=M_\nu\), and let \(\varpi_j(x)=w_j\phi_\beta(x-u_j)/\varrho(x)\). Fix a tick length \(\Delta t\in(0,\min(1,\min_jb_j)]\). The \emph{chain} on \(\X\), with a cemetery, moves at each tick from \(x\) as follows: an index \(j\) is \emph{offered} with probability \(\varpi_j(x)\) and \emph{activated} with probability \(\Delta t/b_j\); if it is not activated, the chain stays at \(x\). If \(j=\dagger\) is activated, the chain is killed with mark \(\dagger\). If a chart \(j\) is activated, its honest block outcome is drawn: with probability \(\tau_j(z)\) the chain is killed with mark \(z\), and with probability \(C_j(\{v\})\) it jumps to \(x+(v-u_j)\). Its transition operator on bounded functions (vanishing at the cemetery) is \(Q=I+\Delta t\,\mathfrak G\), with
\[
 \mathfrak GF(x)=\sum_j\frac{\varpi_j(x)}{b_j}\Bigl(\int F(x+v-u_j)\,C_j(dv)-F(x)\Bigr),
\]
where \(C_\dagger=0\). We let measures act on the left: \((\mu Q)(F)=\mu(QF)\).

\begin{lemma}[Killing and occupation]\label{lem:chain}
Let \(\xi=\phi_\beta(\cdot-q)\) and let the chain start from \(\xi\). (a) \(\varrho Q=\varrho+\Delta t\,(\mathrm{res}-\xi)\) as measures. (b) For every integer \(L\ge1\), with \(T=L\Delta t\), and every measurable \(F\) with \(0\le F\le1\),
\[
 \Delta t\,\Ee\sum_{l<L}F(X_l)\ind_{\{\text{alive at }l\}}\le\int F\varrho+T\|\mathrm{res}\|_1,\qquad
 \Pp(\text{alive after }L\text{ ticks})\le\frac{M_\nu}T+\|\mathrm{res}\|_1 .
\]
\end{lemma}

\begin{proof}
(a) For bounded \(F\), substituting \(y=x+v-u_j\), so that \(\phi_\beta(x-u_j)=\phi_\beta(y-v)\),
\begin{align*}
 \int\varrho\,\mathfrak GF&=\sum_j\frac{w_j}{b_j}\Bigl(\int F(y)\!\int\phi_\beta(y-v)\,C_j(dv)\,dy-\int F(y)\phi_\beta(y-u_j)\,dy\Bigr)\\
 &=\int F\Bigl(\sum_jw_ja_{\chi(g_j)}+w_\dagger a_{\chi_\dagger}\Bigr),
\end{align*}
by Lemma~\ref{lem:smooth}(b),(c), and the last density is \(\mathrm{res}-\xi\). (b) By (a), \(\varrho Q^L-\varrho=\sum_{l<L}(\varrho Q-\varrho)Q^l=\Delta t\sum_{l<L}(\mathrm{res}-\xi)Q^l\). Since \(\varrho Q^L\ge0\) and \(Q\) is positive,
\[
 \Delta t\sum_{l<L}\xi Q^l\le\varrho+\Delta t\sum_{l<L}|\mathrm{res}|\,Q^l,
\]
and \(|\mathrm{res}|Q^l\) has mass at most \(\|\mathrm{res}\|_1\) because \(Q\) is sub-Markov. Integrating \(F\) gives the first claim. With \(F=1\), and since survival is nonincreasing, \(T\,\Pp(\text{alive after }L)\le\Delta t\sum_{l<L}\Pp(\text{alive at }l)\le M_\nu+T\|\mathrm{res}\|_1\).
\end{proof}

The chain is killed quickly, by the identity alone; no lower bound on the killing rates \(e_j/b_j\) of individual charts is used.

\paragraph{The schedule and the plan.}
Fix parameters \(\tau,a\in(0,1/4]\) (near radius and skip budget), \(C>0\) (exposure cap), an integer \(L\) (number of ticks), an integer \(j_0\ge1\) (deadline), and \(\xi_0>0\) (punishment tolerance). Put \(L_{\rm d}=L(1+j_0d)\). The \emph{schedule} keeps a credit \(x\in\X\), a tick count \(l\), a skip sum \(\Sigma\in\X\) and an exposure \(E\ge0\). It starts with \(x=q+y_0\), \(l=0\), \(\Sigma=0\), \(E=0\), at the start of play, and between blocks play is at \(t\). At each tick:
\begin{enumerate}
\item[(S1)] If \(l=L\), a \emph{cut} occurs.
\item[(S2)] An index \(j\) is offered with probability \(\varpi_j(x)\) and activated with probability \(\Delta t/b_j\); if it is not activated, \(l\) increases by one.
\item[(S3)] If \(j\) is activated, \(E\) increases by \(b_j\); if then \(E>C\), a cut occurs.
\item[(S4)] \emph{Near:} if \(|x-u_j|\le\tau\): for \(j=\dagger\) the zero commitment with tolerance \(\xi_0\) starts (Lemma~\ref{lem:zero}); for a chart, the players play the block of \(g_j\) with \emph{offset} \(o=x-u_j\): at each open block history \(w\) every player draws from \(x_{g_j}(w)\). If the block ends at a literal terminal, play is over. If it returns at \(w\), then \(x\) becomes \(\mathrm{lab}_{g_j}(w)+o\) and \(l\) increases by one.
\item[(S5)] \emph{Far:} if \(|x-u_j|>\tau\), no stage is played. An outcome of the block of \(g_j\) is drawn from its honest law. If it is terminal, or \(j=\dagger\), a cut occurs (a \emph{missed kill}). If it is a return with label \(v\), let \(\Delta=v-u_j\): if \(|\Sigma+\Delta|>a\), a cut occurs; otherwise \(\Sigma\) and \(x\) increase by \(\Delta\) and \(l\) increases by one (a \emph{skip}).
\end{enumerate}
A \emph{schedule history} records, for each tick so far, the offered index, whether it was activated, and the outcome (the label of a near return, or the drawn outcome of a far activation). A \emph{plan} \(\mathfrak p\) is a value \(y_0\) together with one value of these draws for every schedule history with fewer than \(L\) ticks; there are finitely many such histories. Given a plan, the schedule is a deterministic function of the public history. The \emph{random plan} draws \(y_0\) from \(\phi_\beta\) and, given \(y_0\), the draws at each schedule history independently from the conditional laws in (S2) and (S5) at the credit that this history determines.

\paragraph{The profile.}
Given a plan \(\mathfrak p\), the profile \(\sigma^{\mathfrak p}\) is defined at every public history:
\begin{enumerate}
\item[(P1)] While the schedule runs, play follows (S1)--(S5).
\item[(P2)] At the first stage at which some action lies outside the support of the prescribed mixed action, during the schedule or the zero commitment, the least index \(j^*\) among the players with such an action is recorded, and from the next history, if it is live, the others punish \(j^*\) with tolerance \(\xi_0\), for ever, whatever happens; \(j^*\) plays a fixed action.
\item[(P3)] At a cut (at \(t\), between blocks, with no recorded player), a player is named by the deterministic rule of \cite[Section~2]{companion} for the event \(E_{\rm cut}\) that a cut occurs, with \(\sigma^{\mathfrak p}\) as reference law, and the others punish the named player from the current history with tolerance \(\xi_0\), for ever; the named player plays a fixed action.
\item[(P4)] If \(L_{\rm d}\) stages have been played while the schedule still runs, every player plays a fixed action \(a^0_i(s)\) at every state, for ever (the \emph{deadline}).
\end{enumerate}

\begin{lemma}[Attribution at the cut; \cite{companion}]\label{lem:attribution}
Let \(p_{\rm cut}=\Pp_{\sigma^{\mathfrak p}}(E_{\rm cut})\). Under every unilateral deviation of a player \(i\), the probability that a cut occurs and a player other than \(i\) is named is at most \(\sqrt{(n-1)p_{\rm cut}}\); it is zero if \(p_{\rm cut}=0\) or \(n=1\).
\end{lemma}

\begin{proof}
This is \cite[Proposition~3]{companion} with one deviator (and \cite[Theorem~1(a)]{companion} for a given honest player), together with \cite[Theorem~1(c)]{companion} for \(p_{\rm cut}=0\). The model of \cite[Section~2]{companion} covers our tree: the public history records all actions and the signature, the reference law is a profile of independent behavioral strategies with finite action sets, and signatures are public outcome draws from finite sets. \(E_{\rm cut}\) is a union of finite public histories, hence certified at the public stopping time at which the cut occurs. After the end of play there are no stages; we may take singleton action sets there and after a commitment, a punishment or the deadline. This changes neither the law of play before the cut, under the reference law or under any deviation, nor the rule, which uses only the reference law before the cut; so the rule is not circular although later play depends on the name. A unilateral deviation of \(i\) is a coalition law for the coalition \(\{i\}\). A cut history contains no action outside its support, by (P2), and every signature on it has positive probability, so it has positive reference probability; if \(p_{\rm cut}=0\), no cut occurs under any deviation, and the rule names the least maximizer of the accounts of \cite{companion} at every cut that does occur. If \(n=1\) the only player is the deviator.
\end{proof}

The cut, the blame on the rare cut event and the punishment at the security level of the current state are the construction of \cite[Theorem~9(a)]{companion}, whose finite-horizon counterpart is \nolinkurl{archive/fast-exit.md} of \cite{cowgill}; the cutoff of a finite public tree at the security level with public attribution is in \nolinkurl{archive/minmax-timeout.md} (both 10 December 2026). Rare-event blame for one deviator is due to \cite{alon2024}. Sampling a finite plan in the analysis and keeping one realization, with feasibility checked for each instruction and not only on average, is the device of \nolinkurl{archive/finite-price-balances-for-uniform-nash-existence.md} and \nolinkurl{archive/splicing-finite-price-balances-on-a-single-mesh.md} (both 11 December 2026); for quitting games the passage from a balance to ordinary play is in \nolinkurl{archive/hybrid-quitting-flux.md} (10 December 2026) of the same repository.

\paragraph{Three facts about every plan.}
(F1) The exposure of the charts actually played is at most \(C\) on every path, and \(|\Sigma|\le a\) at all times; this holds under every strategy of every player, because the schedule is a deterministic function of the public history.
(F2) Under every strategy of every player the deadline is reached with probability at most \(L\theta^{j_0}\): at most \(L\) blocks are played, one per tick, and each lasts more than \(1+j_0d\) stages with probability at most \(\theta^{j_0}\) given the past, by Lemma~\ref{lem:return}.
(F3) At every cut the credit satisfies \(\cs x\ge m(t)-(\tau+2a)\mathbf 1\). Indeed, if a block has returned, \(x=v+o+(\Sigma-\Sigma')\), where \(v\in K\) is the last label, \(|o|\le\tau\), and \(\Sigma'\) is the skip sum at that return; if not, \(x=q+y_0+\Sigma\) with \(q\in K\) (Lemma~\ref{lem:target}) and, for the plans we select, \(|y_0|\le\tau\).

\begin{lemma}[Honest accounting]\label{lem:honest}
Let \(\mathfrak p\) be a plan with \(|y_0|\le\tau\), whose charts have defect at most \(\eta\), and let \(p_{\rm cut}\) be as in Lemma~\ref{lem:attribution}. Under \(\sigma^{\mathfrak p}\), with \(R_{\rm mark}\) the augmented outcome of the mark of play,
\[
 \bigl|\Ee[R_{\rm mark}]-q\bigr|\le\eta C+3\tau+a+(2\rho_0+1)\bigl(p_{\rm cut}+L\theta^{j_0}\bigr).
\]
Since \(\Ee[R_{\rm mark}]=(\gamma(\sigma^{\mathfrak p}),L_{\sigma^{\mathfrak p}})\), this bounds both the payoff error and the error of the law of the marks, \(\dagger\) included.
\end{lemma}

\begin{proof}
Define a process \(H\) along play and the schedule: between blocks \(H=x\); inside the block of a near chart \(j\) with offset \(o\), at an open block history \(w\), \(H\) is the honest conditional expectation under \(g_j\) of the \emph{shifted score}, which is \(R_z\) at a terminal of mark \(z\) and \(\mathrm{lab}_{g_j}(w')+o\) at a return \(w'\). Inside a block \(H\) is a martingale under honest play. At the start of a block, \(H\) moves from \(x\) to \(Z_{g_j}+(1-e_j)o=x+(Z_{g_j}-u_j)-e_jo\), a change of norm at most \(\eta b_j+\tau e_j\). At a return, \(H=\mathrm{lab}+o\) is the new credit; at a literal terminal, \(H=R_z\) is the final outcome. A skip changes \(H\) by \(\Delta\). At the start of a zero commitment, play never ends under honest play (Lemma~\ref{lem:zero}), so the final outcome is \(R_\dagger\), and \(|R_\dagger-x|\le\tau\). At a cut or at the deadline, \(|H|\le\rho_0+\tau+2a\le\rho_0+1\) and the final outcome lies in \(K_0\), so they differ by at most \(2\rho_0+1\). The number of ticks and stages before the schedule ends is bounded, so \(\Ee[R_{\rm mark}]-x_0\) is the expected sum of these changes. By (F1), the block starts contribute at most \(\eta\sum b_j\le\eta C\) pathwise plus \(\tau\,\Ee\sum e_j\), and \(\Ee\sum e_j\), the sum over played blocks of the honest conditional probability that the block, continued without the deadline, ends at a literal terminal, is at most one, because these events are disjoint: a block that ends at a literal terminal is the last block. Skips contribute at most \(a\) pathwise. The commitment contributes at most \(\tau\), and cuts and the deadline at most \((2\rho_0+1)(p_{\rm cut}+L\theta^{j_0})\), by (F2). Finally \(|x_0-q|=|y_0|\le\tau\).
\end{proof}

\begin{lemma}[Deviation accounting]\label{lem:deviation}
Under the hypotheses of Lemma~\ref{lem:honest}, for every player \(i\) and every strategy \(\sigma'_i\),
\[
 \gamma_i(\sigma'_i,\sigma^{\mathfrak p}_{-i})\le\cs q_i+\eta C+2\tau+3a+\xi_0+(2R+1)\Bigl(\sqrt{(n-1)p_{\rm cut}}+L\theta^{j_0}\Bigr).
\]
\end{lemma}

\begin{proof}
Write \(\Pp'\) for the law of play and \(\mathcal F'_s\) for the \(\sigma\)-field generated by the public history after \(s\) stages, the private randomization of \(i\) and the action of \(i\) at stage \(s+1\); the schedule's ticks between stages are functions of the public history. Given \(\mathcal F'_s\), the other players' draws at stage \(s+1\) are independent with their prescribed laws. Under \(\Pp'\) their actions lie in their supports almost surely, so a recorded player is \(i\). Let \(\kappa\) be the first time at which play ends at a literal terminal, \(i\) plays an action outside its support, the zero commitment starts, a cut occurs, or the deadline is reached; \(\kappa\le L_{\rm d}\).

For a chart \(g\) and an open block history \(w\), let \(W_g(w)\) be the supremum of \(\Ee[Y_i]\) over strategies of \(i\) in the block of \(g\) from \(w\), with the stopped score \(Y_i\) of Section~\ref{sec:model}; at a closed block history \(W_g\) is the score itself, and \(W_g(\varnothing)=U_{g,i}\). As in Lemma~\ref{lem:accounts}(b), \(W_g(w)\ge\Ee[W_g(w')\mid w,b]\) for every \(b\in\supp x_{g,i}(w)\), and \(W_g(w)\ge\mathrm{ev}_g(w,b)\) for every other \(b\), where \(\mathrm{ev}_g(w,b)\) is the expectation of \(\ind_{\{\psi(y)\in\Theta\}}r_i(\mu(\psi(y)))+\ind_{\{\psi(y)\in S\}}m_i(\psi(y))\) when \(i\) plays \(b\) and the others draw from \(x_{g,-i}(w)\). Define \(Y\) up to \(\kappa\): between blocks \(Y=\cs x_i\); inside the block of a near chart \(j\) with offset \(o\), \(Y=W_{g_j}(w)+o_i\); at the stage at which \(i\) first plays an unsupported \(b\) at \(w\), \(Y_\kappa=\mathrm{ev}_{g_j}(w,b)+o_i\).

(a) Inside a block, \(\Ee'[Y_{s+1}\mid\mathcal F'_s]\le Y_s\) before \(\kappa\), by the two inequalities for \(W\). (b) At the start of a near block, \(Y\) moves from \(\cs x_i\) to \(U_{g_j,i}+o_i\le\cs u_{j,i}+\eta b_j+o_i=\cs x_i+\eta b_j\). (c) At a return with label \(v\), \(W=\cs v_i\), so \(Y=\cs v_i+o_i\), the next credit. (d) A skip changes \(Y\) by \(\cs\Delta_i\). By (F1) and optional stopping at the bounded time \(\kappa\),
\[
 \Ee'[Y_\kappa]\le\cs x_{0,i}+\eta C+a\le\cs q_i+\tau+\eta C+a .
\]
We compare the payoff with \(Y_\kappa\). At a literal terminal of mark \(z\) inside a block, the payoff is \(r_i(z)=Y_\kappa-o_i\le Y_\kappa+\tau\). If \(i\) first plays an unsupported \(b\) at \(w\), the signature leads to a terminal, paying \(r_i\), or to a live \(s'\), from which \(i\) is punished and gets at most \(m_i(s')+\xi_0\) in conditional expectation (Lemma~\ref{lem:security}(a)); so the conditional expected payoff is at most \(\mathrm{ev}_{g_j}(w,b)+\xi_0\le Y_\kappa+\tau+\xi_0\). At the start of the zero commitment, \(|x-R_\dagger|\le\tau\) gives \(Y_\kappa\ge-\tau\), and the payoff is at most \(\xi_0\) by Lemma~\ref{lem:zero}. At a cut, by (F3), \(Y_\kappa\ge m_i(t)-\tau-2a\); if \(i\) is named, the payoff is at most \(m_i(t)+\xi_0\le Y_\kappa+\tau+2a+\xi_0\); if another player is named, the payoff is at most \(R\le Y_\kappa+2R+\tau+2a\), and by Lemma~\ref{lem:attribution} this case has probability at most \(\sqrt{(n-1)p_{\rm cut}}\). At the deadline, \(Y_\kappa\ge-R-\tau-2a\) and the payoff is at most \(R\), and by (F2) this case has probability at most \(L\theta^{j_0}\). With \(\tau+2a\le1\), adding up gives the claim.
\end{proof}

The offset \(o\) is added to every normal return and to no terminal and no first unsupported action, so it cancels on every return and its cost is paid once, when the schedule ends. With signed rewards the cut is needed: at a credit with \(\cs x_i<0\), letting play continue for ever would pay \(i\) zero, more than promised.

\paragraph{Selecting a plan.}
Let \(g_\beta(\tau)=\int_{|y|>\tau}\phi_\beta(y)\,dy\), \(T=L\Delta t\), and \(K_a=1+2(1+2\rho_0)/a+16/a^2\).

\begin{lemma}[A good plan]\label{lem:plan}
There is a plan with \(|y_0|\le\tau\) and
\[
 p_{\rm cut}\le\bar p:=\frac{M_\nu}T+\|\mathrm{res}\|_1+\frac TC+K_a\bigl(M_\nu g_\beta(\tau)+T\|\mathrm{res}\|_1\bigr)+g_\beta(\tau),
\]
provided \(\bar p<1\).
\end{lemma}

\begin{proof}
Under the random plan and honest play, the schedule's credit follows the chain of Lemma~\ref{lem:chain} from \(\xi\) until the first cut: offers and activations have the chain's laws, a near chart's block outcome has its honest law and is independent of the later draws, a near activation of \(\dagger\) is the chain's killing with mark \(\dagger\), and a far activation draws the chain's outcome. A cut therefore requires one of the following events of the chain. (i) Alive after \(L\) ticks: probability at most \(M_\nu/T+\|\mathrm{res}\|_1\). (ii) Activated exposure above \(C\): the expected activated exposure is \(\Delta t\,\Ee\sum_{l<L}\ind_{\{\text{alive at }l\}}\le T\), since \(j\) is activated with probability \(\varpi_j\Delta t/b_j\) and adds \(b_j\); by Markov's inequality the probability is at most \(T/C\). (iii) A killing at a far activation: its probability is at most the \emph{far exposure} \(\Phi_{\rm far}=\Ee\sum b_j\) over far activations, because \(e_j\le b_j\) (and \(b_\dagger=1\)); by Lemma~\ref{lem:chain}(b) with \(F(x)=\sum_j\varpi_j(x)\ind_{\{|x-u_j|>\tau\}}\),
\begin{align*}
 \Phi_{\rm far}=\Delta t\,\Ee\sum_{l<L}F(X_l)\ind_{\{\text{alive at }l\}}&\le\sum_jw_j\int\phi_\beta(x-u_j)\ind_{\{|x-u_j|>\tau\}}dx+T\|\mathrm{res}\|_1\\
 &=M_\nu g_\beta(\tau)+T\|\mathrm{res}\|_1 .
\end{align*}
(iv) The sum of the displacements \(\Delta\) of far activations (put \(\Delta=0\) at a killing) exceeds \(a\) in norm at some tick. Given the past, a far activation of chart \(j\) has a displacement with mean \(m_j=\int(v-u_j)C_j(dv)\), \(|m_j|\le|Z_{g_j}-u_j|+2\rho_0e_j\le(1+2\rho_0)b_j\), and second moment \(\int|v-u_j|^2C_j(dv)\le b_j\). Split the running sum into the sum of the means and a martingale. The sum of the means exceeds \(a/2\) with probability at most \(2(1+2\rho_0)\Phi_{\rm far}/a\), by Markov's inequality, and by Doob's \(L^2\) inequality and Chebyshev's inequality the martingale exceeds \(a/2\) in norm with probability at most \(16\Phi_{\rm far}/a^2\). (v) \(|y_0|>\tau\): probability \(g_\beta(\tau)\). Hence \(\Ee[p_{\rm cut}(\mathfrak p)+\ind_{\{|y_0|>\tau\}}]\le\bar p\), and some plan has \(p_{\rm cut}(\mathfrak p)+\ind_{\{|y_0|>\tau\}}\le\bar p<1\).
\end{proof}

A bound on the sum of the absolute displacements would not be small; the budget bounds only the net displacement, whose mean and variance are both controlled by the far exposure. The bound on \(p_{\rm cut}\) holds for the selected plan; the law of its marks is controlled by Lemma~\ref{lem:honest} for that plan, not by an average over plans.

\paragraph{The proof that (2) implies (1).}
Let \(\epsilon\in(0,1]\), and replace \(\epsilon\) by \(\epsilon/\max(1,\sqrt{|\cZ|})\), so that a Euclidean error \(\epsilon\) in the law gives a total variation error at most \(\epsilon\). Put \(R_2=2R+2\rho_0+2\) and choose, in this order:
\begin{enumerate}
\item \(\tau=a=\xi_0=\epsilon/20\), and \(p_*=\epsilon^2/(144\,n\,R_2^2)\);
\item \(T_0=5M_\nu/p_*\) and \(C=5(T_0+1)/p_*\); then \(\eta=\epsilon/(16C)\);
\item \(\beta>0\) with \((K_aM_\nu+1)g_\beta(\tau)\le p_*/5\);
\item a collection as in Lemma~\ref{lem:collection} with defects at most \(\eta\) and \(\|\mathrm{res}\|_1\le p_*/(5K_a(T_0+1))\);
\item \(\Delta t=\min(1,\min_jb_j)\) and \(L=\lceil T_0/\Delta t\rceil\), so that \(T=L\Delta t\in[T_0,T_0+1]\);
\item \(j_0\) with \(L\theta^{j_0}\le p_*\);
\item a plan as in Lemma~\ref{lem:plan}; each of the five terms of \(\bar p\) is at most \(p_*/5\), so \(p_{\rm cut}\le p_*\).
\end{enumerate}
Each choice depends only on earlier ones. Since \(p_*\le\sqrt{np_*}=\epsilon/(12R_2)\), Lemmas~\ref{lem:honest} and~\ref{lem:deviation} give \(|\Ee[R_{\rm mark}]-q|\le\epsilon/16+4\epsilon/20+2(2\rho_0+1)p_*\le\epsilon/2\) and
\[
 \reg_i(\sigma^{\mathfrak p})\le2\eta C+5\tau+4a+\xi_0+(2R+1)\bigl(\sqrt{np_*}+p_*\bigr)+2(2\rho_0+1)p_*\le\frac\epsilon8+\frac\epsilon2+3R_2\sqrt{np_*}\le\epsilon .
\]
So \(\sigma^{\mathfrak p}\) has regret at most \(\epsilon\), payoff within \(\epsilon\) of \(\cs q\) and mark law within \(\epsilon\) of \(\pi\). Letting \(\epsilon\to0\) shows that \(\pi\) is a limiting law.

\emph{No public randomization.} The plan is fixed before play; the name at a cut is a deterministic function of the public history; all draws in play are private and independent.

\emph{A finite public controller.} Before the deadline the profile depends on public histories of length at most \(L_{\rm d}\), of which there are finitely many. Afterwards play is in one of finitely many stationary regimes: the zero commitment (rows depending on the state, with a switch to the punishment of the recorded player), the punishment of a player \(j\), or the deadline actions. By Lemma~\ref{lem:security}(d), punishments with tolerance \(\xi_0\) can be taken stationary, the same from every state. The controller states are the histories of length at most \(L_{\rm d}\) together with these regimes. \(\square\)

\section{Finite tests}\label{sec:tests}

Let \(\bar M=2+nR^2\). By Lemma~\ref{lem:mass} every solution of \eqref{eq:identity} has mass less than \(\bar M\), and by Lemma~\ref{lem:oper}(a) and compactness the maximum of \(\cA_\chi P\) over \(\Gamma\) exists for every polynomial \(P\).

\begin{proposition}[A finite negative witness]\label{prop:negative}
Assume the return condition at \(t\). A law \(\pi\) is not a limiting law from \(t\) if and only if there is a polynomial \(P\), which can be taken with rational coefficients, such that
\begin{equation}\label{eq:separator}
 -P(q)>\bar M\max\Bigl\{0,\ \max_{\chi\in\Gamma}\cA_\chi P\Bigr\}.
\end{equation}
If no law in a compact set \(\Pi\subseteq\Delta(\cZ)\) is limiting, finitely many polynomials satisfying \eqref{eq:separator} cover \(\Pi\).
\end{proposition}

\begin{proof}
If \eqref{eq:separator} holds and \(\nu\ge0\) has mass at most \(\bar M\), then \(\int\cA_\chi P\,d\nu\le\bar M\max\{0,\max_\Gamma\cA P\}<-P(q)\), so no such \(\nu\) satisfies \eqref{eq:identity}; by Lemma~\ref{lem:mass} no finite \(\nu\) does, and by Theorem~\ref{thm:main} \(\pi\) is not limiting. Conversely, let \(\pi\) not be limiting. The set \(\mathcal N\) of nonnegative measures on \(\Gamma\) of mass at most \(\bar M\) is convex and weakly compact, and for each polynomial \(P\) the set \(\{\nu\in\mathcal N:\int\cA P\,d\nu=-P(q)\}\) is closed. By Theorem~\ref{thm:main} these closed sets have empty intersection; since \eqref{eq:identity} holds for every polynomial if and only if it holds for every monomial, the sets for the monomials already have empty intersection, so finitely many of them, for monomials \(P_1,\ldots,P_m\), already do. The image of \(\mathcal N\) under \(\nu\mapsto(\int\cA P_l\,d\nu)_{l\le m}\) is compact and convex and does not contain \((-P_l(q))_l\); a strictly separating vector \(c\in\R^m\) gives \(P=\sum_lc_lP_l\) with \(-P(q)>\max_{\nu\in\mathcal N}\int\cA P\,d\nu\). The maximum of this linear function over \(\mathcal N\) is attained at an extreme point, \(0\) or \(\bar M\delta_\chi\), so it equals \(\bar M\max\{0,\max_\Gamma\cA P\}\). The inequality is strict, so \(c\) can be replaced by a rational vector. Finally, \(q(\pi)\) is continuous in \(\pi\), so a fixed \(P\) satisfies \eqref{eq:separator} on a relatively open set of laws, and compactness gives the cover.
\end{proof}

Checking \eqref{eq:separator} requires the maximum over the whole graph \(\Gamma\), not over a trial list of charts. The proposition is a finite polynomial form of exclusion, not an algorithm. Finite certificates of nonexistence of uniform Nash payoffs, by piecewise polynomial functions, and the semidecidability of nonexistence by a search over certificates, are in \nolinkurl{archive/piecewise-full-game-certificates.md} (10 December 2026) of \cite{cowgill}; separating polynomials for balances of quitting games are in \nolinkurl{archive/polynomial-drift-certificates-for-path-rejection.md} and \nolinkurl{archive/hybrid-quitting-flux.md} of the same repository.

\paragraph{Moment tests.}
For an integer \(D\ge2\) let \((x^\alpha)_{|\alpha|\le D}\) be the monomials on \(\X\) of degree at most \(D\), \(m_D\) their number, and \(\mu_D(\chi)=(\cA_\chi x^\alpha)_{|\alpha|\le D}\in\R^{m_D}\) the \emph{moment vector} of \(\chi\). Let \(\Gamma_D=\mu_D(\Gamma)\), a compact set.

\begin{definition}[Effective description]\label{def:effective}
Let the game data be rational. The graph has an \emph{effective description} if (E1) for every \(D\) a semialgebraic set with real algebraic defining constants equal to \(\Gamma_D\) can be computed from \(D\); and (E2) there is a procedure that, given \(D\), a point \(y\in\Gamma_D\) with algebraic coordinates and rationals \(\delta,\eta>0\), returns either \(\chi_\dagger\) with \(\mu_D(\chi_\dagger)=y\), or a chart \(g\) with algebraic mixed actions and labels, labels constant on return histories longer than its depth, \(b_g>0\), \(\dfc(g)\le\eta\) and \(|\mu_D(\chi(g))-y|_\infty\le\delta\).
\end{definition}

\begin{proposition}[A positive approximation procedure]\label{prop:effective}
Assume rational game data, the return condition at \(t\), and an effective description. There is an algorithm that, given a law \(\pi\) with algebraic coordinates and a rational \(\epsilon>0\), halts with one of two outputs, each of them correct: (A) \(\pi\) is not a limiting law; (B) a finite public controller with algebraic data whose profile has regret at most \(\epsilon\) and mark law within \(\epsilon\) of \(\pi\) in total variation. The output (B) can occur for laws that are not limiting, so the algorithm does not decide whether \(\pi\) is limiting.
\end{proposition}

The proof uses the following bound, which replaces Lemma~\ref{lem:collection} when only finitely many moments are matched. For \(\rho'>\rho_0\), \(m\ge2\) and \(\beta\in(0,1]\) put \(W=(\rho'+\rho_0)^2/(2\beta^2)\), \(\varepsilon_m(W)=\max_{m-1\le j\le m+1}W^j/j!\), \(G_1=(\rho'+\rho_0)/\beta^2\), \(c_w=(\rho'^2+2\sqrt N\rho'+N)/(2\beta^2)\),
\[
 E_T=(2\pi\beta^2)^{-N/2}\varepsilon_m(W)\bigl(1+G_1+G_1^2+\beta^{-2}\bigr),\qquad E_c=(2\pi\beta^2)^{-N/2}e^{c_w},
\]
and let \(E_{\rm tail}(\rho')\) be \(\int_{|x|>\rho'}\bigl((2\rho_0+3)\bar M\,\Psi(x)+\phi_\beta(x-q)\bigr)dx\), where \(\Psi(x)=(2\pi\beta^2)^{-N/2}\bigl(1+\beta^{-2}+(|x|+\rho_0)\beta^{-2}+(|x|+\rho_0)^2\beta^{-4}\bigr)e^{-(|x|-\rho_0)^2/(2\beta^2)}\). These are explicit, \(E_T\to0\) as \(m\to\infty\) and \(E_{\rm tail}(\rho')\to0\) as \(\rho'\to\infty\).

\begin{lemma}[Residual from finitely many moments]\label{lem:moments}
Let \(D=2m\), let \(\chi_l\in\Gamma\) and \(w_l\ge0\) satisfy \(\sum_lw_l\cA_{\chi_l}P=-P(q)\) for every polynomial \(P\) of degree at most \(D\), and let each \(g_l\) be \(\chi_\dagger\) (when \(\chi_l=\chi_\dagger\)) or a chart with \(b_{g_l}>0\), \(\dfc(g_l)\le1\) and \(|\mu_D(\chi(g_l))-\mu_D(\chi_l)|_\infty\le\delta\). Then \(\sum_lw_l<\bar M\), and \(\mathrm{res}=\sum_lw_la_{\chi(g_l)}+\phi_\beta(\cdot-q)\) satisfies
\[
 \|\mathrm{res}\|_1\le\mathrm{vol}(B_{\rho'})\bigl((2\rho_0+4)\bar ME_T+\bar ME_c\delta+E_T\bigr)+E_{\rm tail}(\rho'),
\]
where \(B_{\rho'}\) is the closed ball of radius \(\rho'\) about the origin in \(\X\).
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:mass} uses only the tests \(1\), the coordinates and \(|x|^2\), all of degree at most two, so \(\sum_lw_l<\bar M\). For a chart \(g\) with \(\dfc(g)\le1\), and for \(\chi\in\Gamma\), \(|d|\le1+2\rho_0\), the jump measure has mass at most one and is carried by directions with \(u+rl\omega\in K\); so \(|\cA F|\le(2\rho_0+3)\|F\|_{C^2(K_0)}\) for every \(F\in C^2(\X)\). Fix \(x\) with \(|x|\le\rho'\) and let \(T_x(z)=(2\pi\beta^2)^{-N/2}T_m(|x-z|^2/(2\beta^2))\), with \(T_m\) as in the proof of Lemma~\ref{lem:density}; it is a polynomial of degree \(D\) in \(z\). With \(w=|x-z|^2/(2\beta^2)\le W\) on \(K_0\), \(|\nabla_zw|\le G_1\), \(D^2_zw=\beta^{-2}I\), \((e^{-w}-T_m)'=-(e^{-w}-T_{m-1})\) and \(|e^{-w}-T_j(w)|\le W^{j+1}/(j+1)!\), the chain rule gives \(\|f_x-T_x\|_{C^2(K_0)}\le E_T\). The sum of the absolute values of the coefficients of \(w\) as a polynomial in \(z\) is at most \(c_w\), this sum is submultiplicative, and so the coefficients of \(T_x\) have absolute sum at most \(E_c\). Now
since \(\phi_\beta(x-q)=f_x(q)\) and \(\sum_lw_l\cA_{\chi_l}T_x=-T_x(q)\),
\[
 \mathrm{res}(x)=\sum_lw_l\cA_{\chi(g_l)}(f_x-T_x)+\sum_lw_l\bigl(\cA_{\chi(g_l)}T_x-\cA_{\chi_l}T_x\bigr)+(f_x-T_x)(q).
\]
The first sum is at most \(\bar M(2\rho_0+3)E_T\) in absolute value; each term of the second is a combination of the moment differences with coefficients of absolute sum at most \(E_c\), so the second sum is at most \(\bar ME_c\delta\); and \(|(f_x-T_x)(q)|\le E_T\). Integrate over \(B_{\rho'}\). For \(|x|>\rho'\), \(|\cA_{\chi(g_l)}f_x|\le(2\rho_0+3)\|f_x\|_{C^2(K_0)}\le(2\rho_0+3)\Psi(x)\), because \(|x|-\rho_0\le|x-z|\le|x|+\rho_0\) for \(z\in K_0\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:effective}]
By Lemma~\ref{lem:security}(d) (Proposition~\ref{prop:asec}(iii)) the vectors \(m_i(t)\) are algebraic and computable. \emph{Step 1.} If \(\cs q\not\ge m(t)\), output (A): by the remark after Lemma~\ref{lem:target}, a limiting law has \(\cs q\ge m(t)\). \emph{Step 2.} Run the choices 1--3 of the proof that (2) implies (1) with \(\epsilon/(2\max(1,\sqrt{|\cZ|}))\) and \(M_\nu\) replaced by \(\bar M\); they are explicit, using the bound \(g_\beta(\tau)\le2Ne^{-\tau^2/(2N\beta^2)}\). Let \(r_*=p_*/(5K_a(T_0+1))\), choose \(\rho'\) with \(E_{\rm tail}(\rho')\le r_*/3\), then \(m\) with \(\mathrm{vol}(B_{\rho'})(2\rho_0+5)\bar ME_T\le r_*/3\), put \(D=2m\), and choose \(\delta\) with \(\mathrm{vol}(B_{\rho'})\bar ME_c\delta\le r_*/3\). \emph{Step 3.} Decide by quantifier elimination \cite{basu2006} whether there are \(y_1,\ldots,y_{m_D+1}\in\Gamma_D\) and \(w_l\ge0\) with \(\sum_lw_ly_l=(-q^\alpha)_{|\alpha|\le D}\), where \(q^\alpha\) is the monomial \(x^\alpha\) at \(q\). If not, output (A). This is correct: if \(\pi\) were limiting, a measure \(\nu\) as in Theorem~\ref{thm:main} would give \(\int\mu_D\,d\nu=(-q^\alpha)_\alpha\) in the cone generated by \(\Gamma_D\), and by Carath\'eodory's theorem for cones such a vector is a nonnegative combination of at most \(m_D\) points of \(\Gamma_D\). \emph{Step 4.} Otherwise quantifier elimination returns algebraic \(y_l,w_l\), and (E2) returns representatives \(g_l\) with defects at most \(\eta\) and moment error at most \(\delta\). By Lemma~\ref{lem:moments}, \(\|\mathrm{res}\|_1\le r_*\), and the construction of Section~\ref{sec:sufficiency}, from the chain on, applies with \(\sum_lw_l<\bar M\) in place of \(M_\nu\) (it uses the identity only through the residual, and \(q\in K\) by Step 1). It gives a profile with regret at most \(\epsilon/2\) and mark law within \(\epsilon/2\), whose finite public controller has algebraic data except for the stationary punishers and the rows of the zero commitment. Replacing these rows by algebraic rows with the same supports changes the regret and the law arbitrarily little: for the profile of a finite controller, the honest law is given by the absorption probabilities of a finite Markov chain, and the best reply of a player by a finite decision problem (below), and with fixed supports these quantities are continuous in the mixed actions. Step 4 is only an existence argument: the algorithm does not run the procedure of (E2) and does not compute this controller; it needs only that such a controller exists. \emph{Step 5.} Enumerate the finite public controllers with algebraic data and compute, for each, the regret and the law exactly; output (B) for the first with regret at most \(\epsilon\) and law within \(\epsilon\). By Step 4 one exists, so the search halts. For a fixed controller, the best reply of player \(i\) is the value of a finite decision problem on pairs (controller state, live state), with terminal rewards and zero for never-ending play. Its value is attained by a pure stationary policy: a pure stationary policy that is optimal for the payoff \(\Ee[\upsilon^{T_{\rm end}}r_i(\text{mark})]\), with \(T_{\rm end}\) the time at which play ends (\(\upsilon^{\infty}=0\)), for a sequence \(\upsilon\to1\) exists because there are finitely many pure stationary policies and discounted problems have such optimal policies; for every fixed policy these payoffs converge to the terminal payoff by bounded convergence. So the value is the largest of finitely many absorption values, each the solution of a linear system with algebraic coefficients.
\end{proof}

Nothing in this section decides exact feasibility at zero error. For the related problem of constrained existence of exact equilibria, Brice, Henzinger and Thejaswini \cite{brice2026} show undecidability for concurrent stopping games with ten players, whereas the version with a positive error is decidable. The use of Carath\'eodory's theorem and real quantifier elimination for finite balance tests of uniform Nash payoffs is in \nolinkurl{archive/finite-price-balances-for-uniform-nash-existence.md} and \nolinkurl{archive/full-game-ceiling-certificates.md} of \cite{cowgill}; for moment relaxations see also \cite{lasserre2001}.

\paragraph{Blocks of bounded deterministic length.}
Suppose every block ends within \(\bar L\) stages under every joint policy (for example \(S=\{t\}\), \(\bar L=1\)). Then a chart is a finite tree of depth \(\bar L\), with finitely many return leaves, and its data (source, mixed actions, labels) form a point \(\vartheta\) of a semialgebraic set; \(b,Z,U\) and \(\mu_D(\chi(g))=b^{-1}(\int x^\alpha\,dC_g-u^\alpha)_\alpha\) are semialgebraic functions of \(\vartheta\) (the whole-block deviation value is a finite backward maximization with the algebraic values \(m_i\)). A vector \(y\) lies in \(\mu_D(\Gamma_+)\) if and only if for every \(\delta>0\) there is \(\vartheta\) with \(b>0\), \(|Z-u|\le\delta b\), \(U_i-\cs u_i\le\delta b\) for all \(i\), and \(|\mu_D(\chi(g_\vartheta))-y|<\delta\): a point of \(\Gamma_+\) is a limit of chart summaries with vanishing defect, and \(\mu_D\) is continuous; conversely, summaries with defect at most \(\delta\le1\) lie in the compact \(\mathcal G_{1+2\rho_0}\), and a limit point along \(\delta\to0\) lies in \(\Gamma_+\) and has moment vector \(y\). This is a first-order formula over the reals. Whether a zero-safe set exists is decided by a finite search over sets and supports together with quantifier elimination for (Z1) and (Z2), and \(\Gamma_D\) is \(\mu_D(\Gamma_+)\) together with \(\mu_D(\chi_\dagger)\) when it does. So \(\Gamma_D\) is semialgebraic, computably in \(D\) (Tarski--Seidenberg \cite{bochnak1998,basu2006}), and quantifier elimination supplies representatives, so the graph has an effective description. A geometric tail is weaker than a bounded length, and Section~\ref{sec:examples} shows that the corresponding sets of raw block charts need not be semialgebraic; Section~\ref{sec:relays} uses one-stage charts instead.

\section{Games without a common return state}\label{sec:relays}

In this section the return condition is not assumed; two live states may each admit play that stays there for ever. The game, ordinary profiles, limiting laws from the initial state \(t\), the security values, and the accounts \(V\), \(B\), \(c\) of Lemma~\ref{lem:accounts} are as before; none of them uses the return condition. Blocks are replaced by single stages, and two devices take the place of the common return state: transfers between live states at a fixed payoff level, and a smooth embedding of the credits that identifies the states between which such transfers are possible. We prove that every limiting law passes a family of occupation tests, one for each finite coarsening of the payoff box, each with a bound on the mass that depends only on the game and the coarsening (Theorem~\ref{thm:relays}). The converse, that passing all these tests suffices, is stated as a claim with an outline of its proof; it is not proved here.

\paragraph{Transfers.}
For \(v\in\R^n\) and \(\kappa>0\) let \(S_{v,\kappa}=\{s\in S:m(s)\le v+\kappa\mathbf1\}\). A product row \(x\) at \(s\in S_{v,\kappa}\) is \emph{\((v,\kappa)\)-guarded} if for every player \(i\) and every \(b\in A_i(s)\),
\begin{equation}\label{eq:guard}
 \Ee_{b,x_{-i}}\bigl[\ind_{\{\psi(y)\in\Theta\}}r_i(\mu(\psi(y)))+\ind_{\{\psi(y)\in S\}}m_i(\psi(y))\bigr]\le v_i+\kappa .
\end{equation}
Let \(X_{v,\kappa}(s)\) be the set of such rows; it is compact and may be empty. A \emph{\((v,\kappa)\)-transfer policy} from \(s\) assigns to each public history from \(s\) whose positions all lie in \(S_{v,\kappa}\) either a stop or a row in \(X_{v,\kappa}\) of the current state (a stop where this set is empty); the players draw from the selected row. For distinct \(s,s'\) let \(p^\kappa_{ss'}(v)\) be the supremum, over such policies from \(s\), of the probability that play reaches \(s'\) before it stops, ends at a literal terminal, or reaches a state outside \(S_{v,\kappa}\); put \(p^\kappa_{ss'}(v)=0\) if \(s\notin S_{v,\kappa}\). Write \(s\leadsto_vs'\) if \(m(s)\le v\), \(m(s')\le v\) and \(p^\kappa_{ss'}(v)=1\) for every \(\kappa>0\), and let
\[
 H_{ss'}=\{v\in\R^n:\ s\leadsto_vs'\ \text{and}\ s'\leadsto_vs\}.
\]
For \(v\in\R^n\) let \(s\approx_vs'\) if \(s=s'\) or \(v\in H_{ss'}\), and let \(\Pi(v)\) be the set of classes of \(\approx_v\); \(s\) and \(s'\) are \emph{separated at} \(v\) if they lie in different classes of \(\Pi(v)\), that is, if \(s\ne s'\) and \(v\notin H_{ss'}\) (by Lemma~\ref{lem:transfer}(c)).

\begin{lemma}[Transfers]\label{lem:transfer}
(a) \(p^\kappa_{ss'}(v)\) is nondecreasing in \(\kappa\) and in each coordinate of \(v\); so each \(H_{ss'}\) is upward closed. (b) Each \(H_{ss'}\) is closed. (c) For every \(v\), \(\approx_v\) is an equivalence relation, so \(\Pi(v)\) is a partition of \(S\).
\end{lemma}

\begin{proof}
(a) If \(v\le v'\) and \(\kappa\le\kappa'\), then \(S_{v,\kappa}\subseteq S_{v',\kappa'}\) and \(X_{v,\kappa}(s)\subseteq X_{v',\kappa'}(s)\). A \((v,\kappa)\)-transfer policy, extended by a stop at every other history, is a \((v',\kappa')\)-transfer policy, and every play that reaches \(s'\) in time for the first does so for the second. The conditions \(m(s),m(s')\le v\) are also monotone.
(b) Let \(v_k\in H_{ss'}\) converge to \(v\). Then \(m(s),m(s')\le v\). Given \(\kappa>0\), take \(k\) with \(\max_i|v_{k,i}-v_i|\le\kappa/2\); then \(S_{v_k,\kappa/2}\subseteq S_{v,\kappa}\) and \(X_{v_k,\kappa/2}(s'')\subseteq X_{v,\kappa}(s'')\) for every state \(s''\), so, as in (a), \(p^\kappa_{ss'}(v)\ge p^{\kappa/2}_{ss'}(v_k)=1\), and likewise in the other direction.
(c) Only transitivity needs proof, and it suffices to show that \(s\leadsto_vs'\) and \(s'\leadsto_vs''\) with \(s\ne s''\) imply \(s\leadsto_vs''\). Given \(\kappa\) and \(\epsilon>0\), follow a policy from \(s\) that reaches \(s'\) in time with probability at least \(1-\epsilon\), and from the first arrival at \(s'\) a policy from \(s'\) that reaches \(s''\) in time with probability at least \(1-\epsilon\). This is a \((v,\kappa)\)-transfer policy from \(s\), and it reaches \(s''\) in time with probability at least \((1-\epsilon)^2\).
\end{proof}

Reachability with failure states is standard in probabilistic verification (see, for example, \cite{courcoubetis1995,dealfaro1997}).

\paragraph{Exposure.}
The following bound is what replaces the return condition in the necessity proof: under any profile with small regret, moves between two states at a payoff level where they cannot be transferred to each other are rare in expectation. Here \(B(h)\in[-R,R]^n\) is the best-reply value of Lemma~\ref{lem:accounts}, \(h_k\) the public history after \(k\) stages, and \(\mathrm{dist}(v,\varnothing)=\infty\).

\begin{lemma}[Exposure]\label{lem:exposure}
Let \(s\ne s'\) and \(\delta>0\). There are finitely many points \(v_\beta\in\R^n\), radii \(r_\beta>0\) and numbers \(c_\beta\in(0,1]\), depending only on the game, the pair and \(\delta\), such that the following holds with
\[
 K_{ss'}(\delta)=\sum_\beta\frac2{c_\beta}\Bigl(2+\frac n{2r_\beta}+\frac{4n(R^2+R/2)}{r_\beta^2}\Bigr).
\]
For every ordinary profile \(\sigma\) from \(t\) with \(\max_i\reg_i(\sigma)\le1/4\), the expected number of stages \(k\) such that \(h_k\) and \(h_{k+1}\) are live, \(\{s(h_k),s(h_{k+1})\}=\{s,s'\}\) and \(\mathrm{dist}(B(h_k),H_{ss'})\ge\delta\), is at most \(K_{ss'}(\delta)\).
\end{lemma}

\begin{proof}
\emph{Step 1: local blocking.} Let \(Q_\delta=\{v\in[-R,R]^n:\mathrm{dist}(v,H_{ss'})\ge\delta\}\), a compact set, and \(v\in Q_\delta\), so \(v\notin H_{ss'}\). Case A: \(m_i(\hat s)>v_i\) for some \(i\) and some \(\hat s\in\{s,s'\}\); put \(\kappa_v=(m_i(\hat s)-v_i)/2\) and \(c_v=1\). Case B: \(m(s),m(s')\le v\); then for one ordered pair \((\hat s,\hat s')\in\{(s,s'),(s',s)\}\) there is \(\kappa_v>0\) with \(p^{\kappa_v}_{\hat s\hat s'}(v)<1\); put \(c_v=1-p^{\kappa_v}_{\hat s\hat s'}(v)\). Let \(r_v=\kappa_v/2\). Finitely many open balls \(B(v_\beta,r_\beta)\), \(r_\beta=r_{v_\beta}\), cover \(Q_\delta\); let \(c_\beta=c_{v_\beta}\).

\emph{Step 2: honest play near \(v\) is guarded.} Let \(h\) be live with \(|B(h)-v|\le\kappa\). By Lemma~\ref{lem:accounts}(d), \(m(s(h))\le B(h)\le v+\kappa\mathbf1\), so \(s(h)\in S_{v,\kappa}\). For every \(i\) and \(b\), the left side of \eqref{eq:guard} for the row \(\sigma(h)\) is at most \(\Ee[B_i(h')\mid h,\ i\text{ plays }b]\), because \(B_i=r_i\) at terminal histories and \(B_i\ge m_i\) at live ones, and this is at most \(B_i(h)\le v_i+\kappa\) by Lemma~\ref{lem:accounts}(b). So \(\sigma(h)\in X_{v,\kappa}(s(h))\).

\emph{Step 3: one ball.} Fix \(\beta\), and write \(v=v_\beta\), \(r=r_\beta\), \(\kappa=2r=\kappa_{v}\), \(c=c_\beta\). Define \emph{phases}: \(\alpha_1\) is the first \(k\) with \(h_k\) live and \(|B(h_k)-v|<r\); \(\omega_l\) is the first \(k>\alpha_l\) at which \(h_k\) is terminal or \(|B(h_k)-v|>2r\) (\(\infty\) if none); \(\alpha_{l+1}\) is the first \(k\ge\omega_l\) with \(h_k\) live and \(|B(h_k)-v|<r\). Every stage \(k\) of the lemma with \(|B(h_k)-v|<r\) lies in some \([\alpha_l,\omega_l)\).

\emph{Moves in a phase.} In case A, no \(h_k\) with \(k\in[\alpha_l,\omega_l)\) is at \(\hat s\): there \(B_i(h_k)\le v_i+\kappa<m_i(\hat s)\), while \(B_i(h_k)\ge m_i(s(h_k))\). So a counted move in the phase goes to \(\hat s\) at stage \(k+1=\omega_l\), and there is at most one. In case B, let \(\tau_1\) be the first stage of the phase at \(\hat s\), \(\varsigma_1\) the first later stage at \(\hat s'\), \(\tau_2\) the first stage after \(\varsigma_1\) in the phase at \(\hat s\), and so on; call the \(j\)th attempt a success if \(\varsigma_j\le\omega_l\). By Step 2, the continuation of \(\sigma\) from \(h_{\tau_j}\), stopped at the first history that is terminal or has \(|B-v|>\kappa\), is a \((v,\kappa)\)-transfer policy from \(\hat s\) (a state outside \(S_{v,\kappa}\) has \(m\not\le v+\kappa\mathbf1\), so it is reached only at or after such a history); an arrival at \(\hat s'\) at stage \(\omega_l\) counts for this policy, since \(\hat s'\in S_{v,\kappa}\) and the stop acts only on later stages. Hence each attempt succeeds with conditional probability at most \(1-c\) given \(h_{\tau_j}\), and the expected number of successes in the phase, given \(h_{\alpha_l}\), is at most \((1-c)/c\). Every counted move from \(\hat s\) to \(\hat s'\) with source in the phase is a success, and between two counted moves from \(\hat s'\) to \(\hat s\) in the phase there is a success. So the expected number of counted moves in a phase, given its start, is at most \(2(1-c)/c+1\le2/c\); in case A it is at most \(1\le2/c\).

\emph{Number of phases.} Write \(B_i(h_k)=B_i(h_0)+M_{i,k}-A_{i,k}\), with \(A_{i,k}=\sum_{l<k}\zeta'_{il}\) and \(\zeta'_{il}=B_i(h_l)-\Ee[B_i(h_{l+1})\mid h_l]\ge0\) (Lemma~\ref{lem:accounts}(c)); \(M_i\) is a martingale with bounded increments. As in the proof of \eqref{eq:debt}, \(\Ee A_{i,\infty}\le B_i(h_0)-V_i(h_0)\le\epsilon\), where \(\epsilon=\max_i\reg_i(\sigma)\). As in the proof of Lemma~\ref{lem:energy}, with single stages in place of blocks, \(\Ee\sum_l(B_i(h_{l+1})-B_i(h_l))^2\le R^2+2R\epsilon\); since a conditional variance is at most a conditional second moment, \(\Ee\sum_l|M_{l+1}-M_l|^2\le n(R^2+2R\epsilon)\), so \(M\) is bounded in \(L^2\) and \(\Ee|M_\omega-M_\alpha|^2=\Ee\sum_{\alpha\le l<\omega}|M_{l+1}-M_l|^2\) for stopping times \(\alpha\le\omega\). At most one phase ends at a terminal history and at most one never ends. Every other phase has \(|B(h_{\omega_l})-B(h_{\alpha_l})|>r\), hence \(\sum_i(A_{i,\omega_l}-A_{i,\alpha_l})\ge r/2\) or \(|M_{\omega_l}-M_{\alpha_l}|\ge r/2\). The phases are disjoint intervals, so the expected number of phases is at most
\[
 2+\frac2r\,\Ee\sum_iA_{i,\infty}+\frac4{r^2}\,\Ee\sum_l|M_{l+1}-M_l|^2\le2+\frac{2n\epsilon}r+\frac{4n(R^2+2R\epsilon)}{r^2}.
\]
With \(\epsilon\le1/4\) and the bound per phase, the expected number of counted moves with \(|B(h_k)-v_\beta|<r_\beta\) is at most the \(\beta\)th term of \(K_{ss'}(\delta)\). Summing over the cover gives the claim.
\end{proof}

\paragraph{Coarsenings and the embedding.}

\begin{definition}[Coarsening]\label{def:coarsening}
A \emph{coarsening} is a finite family \(\mathfrak c=(c_j,r_j)_{j=1}^J\) of points \(c_j\in\R^n\) and radii \(r_j>0\) such that the open balls \(B_j=B(c_j,r_j)\) cover \([-R,R]^n\) and, for every \(j\) and all \(s,s'\) in different classes of \(\Pi(c_j)\), the closed ball \(\bar B_j\) does not meet \(H_{ss'}\). Its \emph{mesh} is \(\max_jr_j\).
\end{definition}

\begin{lemma}[Coarsenings exist]\label{lem:coarsening}
For every \(\eta>0\) there is a coarsening of mesh at most \(\eta\) with rational centers and radii.
\end{lemma}

\begin{proof}
For \(v\in\R^n\), the pairs separated at \(v\) satisfy \(v\notin H_{ss'}\), and these sets are closed (Lemma~\ref{lem:transfer}(b)); so there is a rational \(\rho(v)\in(0,\eta]\) such that \(\bar B(v,\rho(v))\) meets none of them. Finitely many balls \(B(v_j,\rho(v_j)/4)\) cover \([-R,R]^n\). Choose rational \(c_j\ge v_j\) (coordinatewise) with \(|c_j-v_j|<\rho(v_j)/4\), and \(r_j=\rho(v_j)/2\). Then \(B(c_j,r_j)\supseteq B(v_j,\rho(v_j)/4)\) and \(\bar B(c_j,r_j)\subseteq\bar B(v_j,\rho(v_j))\). If \(s,s'\) are separated at \(c_j\), then \(c_j\notin H_{ss'}\), so \(v_j\notin H_{ss'}\) because \(H_{ss'}\) is upward closed; so \(\bar B(c_j,r_j)\) does not meet \(H_{ss'}\).
\end{proof}

Fix a coarsening \(\mathfrak c\). Let \(\phi_j(v)=((r_j^2-|v-c_j|^2)_+)^3\), a \(C^2\) function positive exactly on \(B_j\), and \(\varphi_j=\phi_j/\sum_k\phi_k\) on the open set \(\bigcup_jB_j\supseteq[-R,R]^n\). For \(s\in S\) let \([s]_j\) be its class in \(\Pi(c_j)\) and \(\mathbf e_{j,[s]_j}\) the corresponding unit vector of \(\R^{\Pi(c_j)}\). Put
\[
 F_s(v)=\bigl(\varphi_j(v)\,\mathbf e_{j,[s]_j}\bigr)_{j\le J}\in\R^{D_{\mathfrak c}},\quad D_{\mathfrak c}=\sum_j|\Pi(c_j)|,\qquad E_s(x)=\bigl(x,F_s(\cs x)\bigr)\in\X_{\mathfrak c}=\X\times\R^{D_{\mathfrak c}}
\]
for \(x\in K_0\). The added coordinates record bookkeeping only; they are not payoffs. Let \(L_{\mathfrak c}\) and \(L_{2,\mathfrak c}\) be the largest operator norms of \(DF_s\) and \(D^2F_s\) on \([-R,R]^n\) over \(s\in S\), and let
\[
 \delta_{\mathfrak c}=\min\Bigl(\{1\}\cup\bigl\{\mathrm{dist}(\bar B_j,H_{ss'}):\ j\le J,\ s,s'\text{ separated at }c_j,\ H_{ss'}\ne\varnothing\bigr\}\Bigr)>0 .
\]

\begin{lemma}[Embedding]\label{lem:embedding}
For all \(s,s'\in S\), \(x,x'\in K_0\) and \(v\in[-R,R]^n\):
(a) \(|E_s(x)-E_s(x')|\le(1+L_{\mathfrak c})|x-x'|\);
(b) if \(F_s(v)=F_{s'}(v)\), then \(DF_s(v)=DF_{s'}(v)\);
(c) if \(|F_s(v)-F_{s'}(v)|<\sqrt2/J\), then \(s\approx_{c_j}s'\) for some \(j\) with \(|v-c_j|<r_j\);
(d) if \(F_s(v)\ne F_{s'}(v)\), then \(\mathrm{dist}(v,H_{ss'})\ge\delta_{\mathfrak c}\).
\end{lemma}

\begin{proof}
(a) The box \([-R,R]^n\) is convex. (b) Block \(j\) of \(F_s-F_{s'}\) is \(\varphi_j(v)(\mathbf e_{j,[s]_j}-\mathbf e_{j,[s']_j})\). Equality forces \(\varphi_j(v)=0\) for every \(j\) with \([s]_j\ne[s']_j\); such a \(\varphi_j\ge0\) has a minimum at \(v\), an interior point of its domain, so \(\nabla\varphi_j(v)=0\), and block \(j\) of \(DF_s-DF_{s'}\) vanishes; for the other \(j\) the block vanishes identically. (c) Some \(j\) has \(\varphi_j(v)\ge1/J\), so \(v\in B_j\); if \([s]_j\ne[s']_j\), block \(j\) of \(F_s(v)-F_{s'}(v)\) has norm \(\sqrt2\varphi_j(v)\ge\sqrt2/J\). (d) Some \(j\) has \(\varphi_j(v)>0\) and \([s]_j\ne[s']_j\); then \(v\in B_j\) and \(\mathrm{dist}(v,H_{ss'})\ge\mathrm{dist}(\bar B_j,H_{ss'})\ge\delta_{\mathfrak c}\).
\end{proof}

\paragraph{One-stage charts.}
For a live state \(s\) let \(K(s)=\{x\in\X:\cs x\in[-R,R]^n,\ \cs x\ge m(s),\ \lw x\in\Delta(\cZ)\}\), so \(K(t)=K\).

\begin{definition}[One-stage chart]\label{def:onestage}
A \emph{one-stage chart} \(g\) consists of a live state \(s\), a source \(u\in K(s)\), a product row \(x\) at \(s\), and a label \(v_w\in K(s_w)\) for every \emph{live outcome} \(w=(a,y)\) of positive probability \(p_w=\prod_ix_i(a_i)\,q(y\mid s,a)\), where \(s_w=\psi(y)\in S\).
\end{definition}

Write \(\tau_g(z)\) for the probability under \(x\) that the next position is a literal terminal of mark \(z\), \(e^{\rm T}_g=\sum_z\tau_g(z)\), \(Z_g=\sum_z\tau_g(z)R_z+\sum_wp_wv_w\), and \(\Delta_w=E_{s_w}(v_w)-E_s(u)\). A live outcome is \emph{quiet} if \(F_{s_w}(\cs u)=F_s(\cs u)\) and \emph{nonquiet} otherwise; \(e^{\rm NQ}_g\) is the probability of the nonquiet ones. The \emph{energy} is
\[
 b_g=e^{\rm T}_g+e^{\rm NQ}_g+\sum_{w\text{ quiet}}p_w|\Delta_w|^2 .
\]
For a player \(i\), \(U_{g,i}\) is the largest over \(b\in A_i(s)\) of the expectation, when \(i\) plays \(b\) and the others draw from \(x_{-i}\), of \(r_i(z)\) at a literal terminal of mark \(z\), of \(\cs{(v_w)}_i\) at a live outcome \(w\) if \(b\in\supp x_i\), and of \(m_i(\psi(y))\) at a live successor if \(b\notin\supp x_i\). The relative defect is \(\dfc(g)=b_g^{-1}\max\{|Z_g-u|,\max_i(U_{g,i}-\cs u_i)_+\}\). If \(b_g>0\), the summary of \(g\) is
\[
 \chi(g)=(s,\,E_s(u),\,d_g,\,M_g,\,k_g),\qquad d_g=\frac1{b_g}\sum_wp_w\Delta_w,\qquad k_g=\frac{\tau_g}{b_g},
\]
\[
 M_g=\frac1{b_g}\sum_{w:\,\Delta_w\ne0}p_w|\Delta_w|^2\delta_{(|\Delta_w|,\,\Delta_w/|\Delta_w|)},
\]
and \(\lambda(\chi)=\sum_zk_z=e^{\rm T}_g/b_g\): the killing rate counts literal termination only; nonquiet live outcomes are jumps.

Let \(\hat K_{\mathfrak c}\) be the convex hull of \(\bigcup_sE_s(K_0)\), \(\ell_{\mathfrak c}\) its diameter, \(\hat K'_{\mathfrak c}\) the set of points within \(\ell_{\mathfrak c}\) of it, \(\Lambda_{\mathfrak c}=[0,\ell_{\mathfrak c}]\times\mathbb S_{\mathfrak c}\) with \(\mathbb S_{\mathfrak c}\) the unit sphere of \(\X_{\mathfrak c}\), \(c_1=(1+L_{\mathfrak c})(1+2\rho_0)+L_{2,\mathfrak c}/2+\ell_{\mathfrak c}\) and \(c_{\mathfrak c}=c_1+(1+\ell_{\mathfrak c}^2)/2+1\). The summary space
\[
 \mathcal G_{\mathfrak c}=S\times\hat K_{\mathfrak c}\times\{d:|d|\le c_1\}\times\mathcal M_{\le1+\ell_{\mathfrak c}^2}(\Lambda_{\mathfrak c})\times[0,1]^{\cZ}
\]
(measures of mass at most \(1+\ell_{\mathfrak c}^2\), weak topology, \(S\) discrete) is compact and metrizable. For \(f\in C^2(\X_{\mathfrak c})\) and \(\chi=(s,y,d,M,k)\) with \(s\in S\), \(y,d\in\X_{\mathfrak c}\), \(M\) a finite measure on \([0,\infty)\times\mathbb S_{\mathfrak c}\) and \(k\in[0,1]^{\cZ}\) (for example a point of \(\mathcal G_{\mathfrak c}\), or the summary of any one-stage chart with \(b_g>0\)) let \(\cA_\chi f=\nabla f(y)\cdot d+\int\Phi_f(y,l,\omega)\,M(dl,d\omega)-\lambda(\chi)f(y)\), with \(\Phi_f\) as in Section~\ref{sec:model}, and let \(\|f\|_{\mathfrak c}\) be the \(C^2\) norm of \(f\) on \(\hat K'_{\mathfrak c}\). Let \(\mathcal C^{\mathfrak c}_\delta\) be the set of summaries of one-stage charts with \(b_g>0\) and \(\dfc(g)\le\delta\), and
\[
 \Gamma^+_{\mathfrak c}=\bigcap_{0<\delta\le1}\overline{\mathcal C^{\mathfrak c}_\delta}\quad\text{(closures in }\mathcal G_{\mathfrak c}).
\]
A nonempty set \(S'\subseteq S\) is \emph{zero-safe} if there are rows \(x_s\), \(s\in S'\), with (Z1) and (Z2) of Section~\ref{sec:model} on \(S'\); here \(t\in S'\) is not required, and Lemma~\ref{lem:zero} and its proof hold unchanged. A union of zero-safe sets is zero-safe; let \(Z_0\) be the union of all of them (possibly empty). For each \(s\in Z_0\) add an isolated point \(N_s\) with \(\cA_{N_s}f=-f(E_s(R_\dagger))\), and let \(\Gamma_{\mathfrak c}=\Gamma^+_{\mathfrak c}\cup\{N_s:s\in Z_0\}\).

\begin{lemma}[One-stage charts]\label{lem:onestage}
Let \(f\in C^2(\X_{\mathfrak c})\).
(a) If \(b_g>0\), then \(b_g\cA_{\chi(g)}f=\sum_wp_wf(E_{s_w}(v_w))-f(E_s(u))\); if moreover \(\dfc(g)\le1\), then \(\chi(g)\in\mathcal G_{\mathfrak c}\).
(b) If \(b_g>0\), then \(|b_g\cA_{\chi(g)}f|\le c_{\mathfrak c}\|f\|_{\mathfrak c}(b_g+|Z_g-u|)\).
(c) \(\chi\mapsto\cA_\chi f\) is continuous on \(\mathcal G_{\mathfrak c}\), and \(|\cA_\chi f|\le c_{\mathfrak c}\|f\|_{\mathfrak c}\) at every \(\chi\in\mathcal G_{\mathfrak c}\) with \(\lambda(\chi)\le1\), in particular on \(\Gamma^+_{\mathfrak c}\) (part (d)); also \(|\cA_{N_s}f|\le\|f\|_{\mathfrak c}\).
(d) \(\Gamma^+_{\mathfrak c}\) is compact, and every \(\chi=(s,y,d,M,k)\in\Gamma^+_{\mathfrak c}\) has \(k_\dagger=0\), \(\lambda(\chi)\le1\) and \(d^{\X}=\lambda(\chi)y^{\X}-\sum_zk_zR_z\), where \(y^{\X},d^{\X}\) are the components in \(\X\). Hence, for an affine function \(\ell\) on \(\X\) and \(f(y)=\ell(y^{\X})\), \(\cA_\chi f=-\sum_zk_z\ell(R_z)\) on \(\Gamma^+_{\mathfrak c}\) and \(\cA_{N_s}f=-\ell(R_\dagger)\).
\end{lemma}

\begin{proof}
Write \(L=L_{\mathfrak c}\), \(L_2=L_{2,\mathfrak c}\), \(\ell=\ell_{\mathfrak c}\), \(y_0=E_s(u)\). The points \(y_0\) and \(E_{s_w}(v_w)\) lie in \(\hat K_{\mathfrak c}\), so \(|\Delta_w|\le\ell\). For a quiet \(w\), \(F_{s_w}(\cs u)=F_s(\cs u)\), so \(|\Delta_w|\le(1+L)|v_w-u|\) by Lemma~\ref{lem:embedding}(a), and by Lemma~\ref{lem:embedding}(b) and Taylor's formula on the convex box, \(\Delta_w=\bigl(v_w-u,\,DF_s(\cs u)(\cs v_w-\cs u)\bigr)+(0,\mathrm{rem}_w)\) with \(|\mathrm{rem}_w|\le\frac{L_2}2|v_w-u|^2\le\frac{L_2}2|\Delta_w|^2\). Also \(\sum_{w}p_w(v_w-u)=Z_g-u-\sum_z\tau_g(z)(R_z-u)\), so the sum over quiet \(w\) of \(p_w(v_w-u)\) has norm at most \(|Z_g-u|+2\rho_0(e^{\rm T}_g+e^{\rm NQ}_g)\le|Z_g-u|+2\rho_0b_g\). Hence
\[
 \Bigl|\sum_wp_w\Delta_w\Bigr|\le(1+L)\bigl(|Z_g-u|+2\rho_0b_g\bigr)+\tfrac{L_2}2b_g+\ell e^{\rm NQ}_g,
\]
and \(\sum_wp_w|\Delta_w|^2\le b_g+\ell^2e^{\rm NQ}_g\le(1+\ell^2)b_g\). (a) With \(\dfc(g)\le1\) this gives \(|d_g|\le c_1\) and \(M_g\in\mathcal M_{\le1+\ell^2}(\Lambda_{\mathfrak c})\); and \(0\le k_g\le1\) since \(\tau_g\le e^{\rm T}_g\le b_g\). The identity follows as in Lemma~\ref{lem:oper}(b): for \(\Delta_w\ne0\), \(|\Delta_w|^2\Phi_f(y_0,|\Delta_w|,\Delta_w/|\Delta_w|)=f(y_0+\Delta_w)-f(y_0)-\nabla f(y_0)\cdot\Delta_w\), and \(\sum_wp_w+e^{\rm T}_g=1\). (b) The three terms of \(b_g\cA f\) are bounded by \(\|f\|_{\mathfrak c}\) times the displayed bound, \(\frac12\|f\|_{\mathfrak c}(1+\ell^2)b_g\) and \(\|f\|_{\mathfrak c}e^{\rm T}_g\). (c) As in Lemma~\ref{lem:oper}(a): \(\Phi_f\) is uniformly continuous on \(\hat K_{\mathfrak c}\times\Lambda_{\mathfrak c}\), where it is bounded by \(\frac12\|f\|_{\mathfrak c}\), since the segments lie in \(\hat K'_{\mathfrak c}\). With \(|d|\le c_1\), \(M(\Lambda_{\mathfrak c})\le1+\ell^2\) and \(\lambda\le1\), the three terms of \(\cA_\chi f\) are at most \(c_1\|f\|_{\mathfrak c}\), \(\frac12(1+\ell^2)\|f\|_{\mathfrak c}\) and \(\|f\|_{\mathfrak c}\), whose sum is \(c_{\mathfrak c}\|f\|_{\mathfrak c}\). (d) \(\Gamma^+_{\mathfrak c}\) is closed in the compact \(\mathcal G_{\mathfrak c}\). On summaries, \(k_\dagger=0\), \(\lambda\le1\), and the component in \(\X\) of \(b_gd_g\) is \(\sum_wp_w(v_w-u)=Z_g-\sum_z\tau_g(z)R_z-(1-e^{\rm T}_g)u\), so \(|d^{\X}-\lambda y^{\X}+\sum_zk_zR_z|=|Z_g-u|/b_g\le\dfc(g)\); these are closed conditions up to an error that vanishes with the defect. For affine \(\ell\) with linear part \(\ell_0\), \(\Phi_f=0\) and \(\cA_\chi f=\ell_0(\lambda y^{\X}-\sum_zk_zR_z)-\lambda\ell(y^{\X})=-\sum_zk_z\ell(R_z)\), using \(\lambda=\sum_zk_z\).
\end{proof}

\paragraph{The theorem.}
For a coarsening \(\mathfrak c\) put
\[
 K_{\mathfrak c}=\sum_{\{s,s'\}}K_{ss'}(\delta_{\mathfrak c}),\qquad M_{\mathfrak c}=2+K_{\mathfrak c}+(1+L_{\mathfrak c})^2\bigl(nR^2+1+nR/2\bigr),
\]
the sum over unordered pairs of distinct live states; for each pair the points, radii and numbers of Lemma~\ref{lem:exposure} with \(\delta=\delta_{\mathfrak c}\) are fixed once (they exist by compactness; any such choice may be used, and we do not claim that they are computable).

\begin{theorem}[Tests at every coarsening]\label{thm:relays}
Let \(\pi\) be a limiting law from \(t\) and \(q=q(\pi)\). For every coarsening \(\mathfrak c\) there is a nonnegative Borel measure \(\nu\) on \(\Gamma_{\mathfrak c}\) with \(\nu(\Gamma_{\mathfrak c})\le M_{\mathfrak c}\) and
\begin{equation}\label{eq:relayid}
 \int_{\Gamma_{\mathfrak c}}\cA_\chi f\,d\nu(\chi)=-f(E_t(q))\qquad\text{for every }f\in C^2(\X_{\mathfrak c}),\text{ in particular every polynomial}.
\end{equation}
Every finite measure satisfying \eqref{eq:relayid} has \(\int_{\Gamma^+_{\mathfrak c}}k_z\,d\nu+\ind_{\{z=\dagger\}}\sum_{s\in Z_0}\nu(\{N_s\})=\pi_z\) for every \(z\in\cZ\).
\end{theorem}

\begin{corollary}[Exclusion at one coarsening]\label{cor:relayneg}
If for some coarsening \(\mathfrak c\) and some polynomial \(P\) on \(\X_{\mathfrak c}\)
\[
 -P(E_t(q))>M_{\mathfrak c}\max\Bigl\{0,\ \max_{\chi\in\Gamma_{\mathfrak c}}\cA_\chi P\Bigr\},
\]
then \(\pi\) is not a limiting law from \(t\).
\end{corollary}

The maximum exists by Lemma~\ref{lem:onestage}(c),(d). The corollary follows from the theorem as in the first part of the proof of Proposition~\ref{prop:negative}. The last statement of the theorem follows from \eqref{eq:relayid} and Lemma~\ref{lem:onestage}(d) applied to \(\ell(x)=\lw x_z\).

\begin{proof}[Proof of Theorem~\ref{thm:relays}]
Fix \(\mathfrak c\) and write \(L=L_{\mathfrak c}\). Let \(\sigma\) be an ordinary profile from \(t\) with \(\max_i\reg_i(\sigma)\le\epsilon\le1/4\), with the objects \(V,B,c,X=(B,c)\) and \(G_k=\sum_i(B_i-V_i)(h_k)\) of Section~\ref{sec:necessity}, and \(a(h)=\Pp(\text{play ends}\mid h)\).

\emph{Step 1: charts along play.} At a live \(h=h_k\) let \(g(h)\) be the one-stage chart with state \(s(h)\), source \(X(h)\), row \(\sigma(h)\) and labels \(v_w=X(h,a,y)\). It is a one-stage chart by Lemma~\ref{lem:accounts}(d). As in Lemma~\ref{lem:raw}, \(Z_{g(h)}=\Ee[X(h_{k+1})\mid h_k]\) (with \(X=R_z\) at a terminal history of mark \(z\)), so \(u-Z_{g(h)}=(\zeta'_k,0)\) with \(\zeta'_{k,i}=B_i(h_k)-\Ee[B_i(h_{k+1})\mid h_k]\ge0\); and \(U_{g(h),i}\le B_i(h)=\cs u_i\), because a supported \(b\) gives \(\Ee[B_i(h_{k+1})\mid h,b]\le B_i(h)\) and an unsupported \(b\) gives at most the same by Lemma~\ref{lem:accounts}(b),(d). So \(b_{g(h)}\dfc(g(h))\le\sum_i\zeta'_{k,i}\) when \(b_{g(h)}>0\), and \(\Ee\sum_k\sum_i\zeta'_{k,i}\le n\epsilon\) as in \eqref{eq:debt}. If \(b_{g(h)}=0\), then play does not end at the next stage and \(E_{s(h_{k+1})}(X(h_{k+1}))=E_{s(h)}(X(h))\) almost surely given \(h\).

\emph{Step 2: energy.} \(\Ee\sum_kb_{g(h_k)}\le1+K_{\mathfrak c}+(1+L)^2(nR^2+1+2nR\epsilon)\), the sum over live \(h_k\). Indeed \(\Ee\sum_ke^{\rm T}\le1\). A nonquiet outcome at \(h_k\) is a move between two distinct states \(s,s'\) with \(F_s(B(h_k))\ne F_{s'}(B(h_k))\), hence with \(\mathrm{dist}(B(h_k),H_{ss'})\ge\delta_{\mathfrak c}\) (Lemma~\ref{lem:embedding}(d)); so \(\Ee\sum_ke^{\rm NQ}\le K_{\mathfrak c}\) by Lemma~\ref{lem:exposure}. For quiet outcomes \(|\Delta_w|\le(1+L)|v_w-u|\), and \(\Ee\sum_k|X(h_{k+1})-X(h_k)|^2\le nR^2+1+2nR\epsilon\) by the proof of Lemma~\ref{lem:energy} with single stages in place of blocks.

\emph{Step 3: a stop for play that never ends.} For a nonempty \(S'\subseteq S\) and \(\zeta\ge0\), the families of rows on \(S'\) that satisfy (Z1) on \(S'\) and (Z2) with \(0\) replaced by \(\zeta\) form a compact set, decreasing in \(\zeta\); if \(S'\) is not zero-safe it is empty at \(\zeta=0\), hence for some \(\zeta_{S'}>0\). Let \(\zeta_0\) be the least \(\zeta_{S'}\) (\(\zeta_0=1\) if every \(S'\) is zero-safe), and let \(0<\zeta<\zeta_0\). Let \(T\) be the first \(k\) such that \(h_k\) is live, \(s(h_k)\in Z_0\), \(a(h_k)\le\zeta\) and \(G_k\le\zeta\) (\(T=\infty\) if there is none). We show \(\Pp(\text{play never ends},\ T=\infty)\le n\epsilon/\zeta\). By the maximal inequality for the nonnegative supermartingale \(G\), \(\Pp(\sup_kG_k\ge\zeta)\le n\epsilon/\zeta\). On plays that never end, \(a(h_k)\to0\) almost surely (L\'evy's zero--one law). Fix \(S'\) and consider the plays that never end, have \(\sup_kG_k<\zeta\), and visit exactly the states of \(S'\) infinitely often. On them play leaves \(S'\) from a state of \(S'\) only finitely often: with \(A_k=\{s(h_k)\in S',\ \text{the next position is not in }S'\}\), only finitely many \(A_k\) occur, so, by L\'evy's extension of the Borel--Cantelli lemma, \(\sum_k\Pp(A_k\mid h_k)<\infty\), and the conditional probability of leaving \(S'\) at the visits to \(S'\) tends to zero almost surely. Take such a play outside a null set, and for \(s\in S'\) a limit point \(x^*_s\) of the rows \(\sigma(h_k)\) along the visits to \(s\). If \(a\in\prod_i\supp x^*_{s,i}\) and \(q(y\mid s,a)>0\), then \(\psi(y)\in S'\), since otherwise the conditional probability of leaving would be bounded below along a subsequence: this is (Z1). For every \(i\) and \(b\), the left side of (Z2) at the row \(\sigma(h_k)\) is at most \(B_i(h_k)\le V_i(h_k)+G_k\le Ra(h_k)+G_k\) (Lemma~\ref{lem:accounts}(b),(d)), and in the limit it is at most \(\sup_kG_k<\zeta<\zeta_{S'}\) for the rows \(x^*\). So \(S'\) is zero-safe and \(S'\subseteq Z_0\), and on such a play \(T<\infty\). At \(T\), \(|B_i|\le|V_i|+G\le(R+1)\zeta\) and \(|c-\mathbf e_\dagger|\le\sqrt2\,a\le2\zeta\), so \(|X(h_T)-R_\dagger|\le(\sqrt n(R+1)+2)\zeta\).

\emph{Step 4: telescoping.} Let \(f\in C^2(\X_{\mathfrak c})\), \(\|f\|=\|f\|_{\mathfrak c}\), and \(Y_k=E_{s(h_k)}(X(h_k))\) for live \(h_k\). For live \(h_k\) with \(k<T\), Step 1 and Lemma~\ref{lem:onestage}(a) give \(\Ee[f(Y_{k+1})\ind_{\{h_{k+1}\text{ live}\}}\mid h_k]-f(Y_k)=\ind_{\{b>0\}}b_{g(h_k)}\cA_{\chi(g(h_k))}f\). The right side is summable in expectation by Lemma~\ref{lem:onestage}(b), Step 1 and Step 2. Summing over \(k<T\wedge K'\), letting \(K'\to\infty\) and using Step 3 and Lemma~\ref{lem:embedding}(a) (the segment between \(E_s(X(h_T))\) and \(E_s(R_\dagger)\) lies in \(\hat K_{\mathfrak c}\)),
\begin{multline*}
 \Bigl|\Ee\sum_{k<T,\ b>0}b\,\cA_{\chi(g(h_k))}f+f(Y_0)-\sum_{s\in Z_0}\Pp(T<\infty,\ s(h_T)=s)\,f(E_s(R_\dagger))\Bigr|\\
 \le\|f\|\Bigl((1+L)(\sqrt n(R+1)+2)\zeta+\frac{n\epsilon}\zeta\Bigr).
\end{multline*}

\emph{Step 5: discarding.} Call a live \(h_k\) with \(k<T\) and \(b>0\) good if \(\dfc(g(h_k))\le\sqrt\epsilon\). By Step 1 the others carry \(\Ee\sum b\le n\sqrt\epsilon\) and contribute at most \(c_{\mathfrak c}\|f\|(n\sqrt\epsilon+n\epsilon)\) by Lemma~\ref{lem:onestage}(b). Let \(\zeta=\sqrt\epsilon\), assume \(\sqrt\epsilon<\zeta_0\), and let
\[
 \nu_\epsilon=\Ee\sum_{k\text{ good}}b_{g(h_k)}\,\delta_{\chi(g(h_k))}+\sum_{s\in Z_0}\Pp(T<\infty,\ s(h_T)=s)\,\delta_{N_s}.
\]
By Step 2 and \(\epsilon\le1/4\), \(\nu_\epsilon\) has mass at most \(M_{\mathfrak c}\); it is carried by \(\overline{\mathcal C^{\mathfrak c}_{\sqrt\epsilon}}\cup\{N_s\}\), and
\[
 \Bigl|\int\cA_\chi f\,d\nu_\epsilon+f(Y_0)\Bigr|\le\|f\|\sqrt\epsilon\bigl(2c_{\mathfrak c}n+(1+L)(\sqrt n(R+1)+2)+n\bigr).
\]

\emph{Step 6: limit.} Let \(\sigma^k\) witness that \(\pi\) is limiting, with regrets \(\epsilon_k\to0\). As in Section~\ref{sec:necessity}, \(X^k(h_0)\to q\), so \(Y^k_0=E_t(X^k(h_0))\to E_t(q)\) by Lemma~\ref{lem:embedding}(a). The measures \(\nu_{\epsilon_k}\) live on the compact metric space \(\mathcal G_{\mathfrak c}\cup\{N_s\}\) and have mass at most \(M_{\mathfrak c}\); along a subsequence they converge weakly to some \(\nu\) of mass at most \(M_{\mathfrak c}\), carried by every \(\overline{\mathcal C^{\mathfrak c}_\delta}\cup\{N_s\}\), hence by \(\Gamma_{\mathfrak c}\). Since \(\chi\mapsto\cA_\chi f\) is continuous and bounded (Lemma~\ref{lem:onestage}(c)), \eqref{eq:relayid} follows.
\end{proof}

Only the regret at the initial state is used, as in Section~\ref{sec:necessity}. We do not show directly that, under the return condition, the tests of Theorem~\ref{thm:relays} are equivalent to the identity of Theorem~\ref{thm:main}; we do so only for one live state.

\paragraph{One live state.}
For one live state the tests are equivalent to the identity of Theorem~\ref{thm:main}, at any single coarsening. Let \(S=\{t\}\); then \(D=\varnothing\), every live outcome is quiet, and a one-stage chart is a chart of Section~\ref{sec:model} of depth one (labels at outcomes of probability zero do not matter). For \(f\in C^2(\X)\) put \(\tilde f(x,x')=f(x)\) for \((x,x')\in\X_{\mathfrak c}=\X\times\R^{D_{\mathfrak c}}\). For \(\chi=(t,y,d,M,k)\in\Gamma^+_{\mathfrak c}\) let \(M^{\X}\) be the image of \(|\omega^{\X}|^2M\) under \((l,\omega)\mapsto(l|\omega^{\X}|,\omega^{\X}/|\omega^{\X}|)\) on \(\{\omega^{\X}\ne0\}\), where \(\omega^{\X}\) is the component of \(\omega\) in \(\X\); let \(w(\chi)=\lambda(\chi)+\int|\omega^{\X}|^2\,dM\) and \(\chi^{\X}=(y^{\X},d^{\X}/w,M^{\X}/w,k/w)\). Since \(\Phi_{\tilde f}(y,l,\omega)=|\omega^{\X}|^2\Phi_f(y^{\X},l|\omega^{\X}|,\omega^{\X}/|\omega^{\X}|)\) when \(\omega^{\X}\ne0\) and \(\Phi_{\tilde f}(y,l,\omega)=0\) otherwise, \(\cA_\chi\tilde f=w(\chi)\cA_{\chi^{\X}}f\) whenever \(w(\chi)>0\). On summaries of one-stage charts \(\lambda+M(\Lambda_{\mathfrak c})=1\), and every atom of \(M\) has \(|\omega^{\X}|=|v_w-u|/|\Delta_w|\ge(1+L_{\mathfrak c})^{-1}\) by Lemma~\ref{lem:embedding}(a); so \((1+L_{\mathfrak c})^{-2}\le w\le1\). For bounded continuous \(\psi\), the function \((l,\omega)\mapsto|\omega^{\X}|^2\psi(l|\omega^{\X}|,\omega^{\X}/|\omega^{\X}|)\), extended by zero where \(\omega^{\X}=0\), is continuous; so \(w\) is continuous, the bounds on \(w\) and the condition that \(M^{\X}\) is carried by \(\Lambda\) (its atoms lie at lengths \(|v_w-u|\le2\rho_0\)) hold on all of \(\Gamma^+_{\mathfrak c}\), and \(\chi\mapsto\chi^{\X}\) is continuous there. For a one-stage chart \(g\) with \(b_g>0\), \(\chi(g)^{\X}\) is the summary of \(g\) in the sense of Section~\ref{sec:model}, whose energy is \(w(\chi(g))\,b_g>0\), and the defect of \(g\) in that sense is \(\dfc(g)/w\le(1+L_{\mathfrak c})^2\dfc(g)\). A point \(\chi\) of \(\Gamma^+_{\mathfrak c}\) is a limit of summaries of one-stage charts whose defects tend to zero; their images are summaries of charts of Section~\ref{sec:model} whose defects tend to zero, so \(\chi^{\X}\in\Gamma_+\). A zero-safe set can only be \(\{t\}\), so \(N_t\) exists exactly when \(\chi_\dagger\) does, and \(\cA_{N_t}\tilde f=-f(R_\dagger)=\cA_{\chi_\dagger}f\). Now let \(\nu\) be a finite nonnegative solution of \eqref{eq:relayid} at \(\mathfrak c\), and let \(\nu'\) be the image of \(w\,\nu\) restricted to \(\Gamma^+_{\mathfrak c}\) under \(\chi\mapsto\chi^{\X}\), plus \(\nu(\{N_t\})\,\delta_{\chi_\dagger}\) when \(N_t\) exists. For every polynomial \(P\) on \(\X\), \(\int_\Gamma\cA_\chi P\,d\nu'=\int_{\Gamma_{\mathfrak c}}\cA_\chi\tilde P\,d\nu=-\tilde P(E_t(q))=-P(q)\). So \(\nu'\) satisfies \eqref{eq:identity}, and \(\pi\) is limiting by Theorem~\ref{thm:main}; conversely, Theorem~\ref{thm:relays} applies to every limiting law. Hence, for one live state, a law is limiting if and only if \eqref{eq:relayid} has a finite nonnegative solution at one coarsening, and the claim below holds, with the profiles of Theorem~\ref{thm:main}.

\begin{remark}[The one-stage graph is semialgebraic]\label{rem:semialg}
Let the game data be rational and \(\mathfrak c\) have rational centers and radii (Lemma~\ref{lem:coarsening}). For each live state \(s\) let \(W_s\) be the finite set of pairs \((a,y)\) with \(a\in A(s)\) and \(\psi(y)\in S\). Record a summary by its \emph{tagged data} \((s,y,d,(\mu_w,l_w,\omega_w)_{w\in W_s},k)\), with \(\mu_w=p_w|\Delta_w|^2/b_g\), \(l_w=|\Delta_w|\), \(\omega_w=\Delta_w/|\Delta_w|\) when \(\Delta_w\ne0\) and \(\mu_w=0\) with \((l_w,\omega_w)\in\Lambda_{\mathfrak c}\) free otherwise; the map \(\Theta\) that sends tagged data to \((s,y,d,\sum_w\mu_w\delta_{(l_w,\omega_w)},k)\) is continuous. Let \(\mathcal T_\delta\) be the set of tagged data of one-stage charts with \(b_g>0\) and \(\dfc(g)\le\delta\), and \(\mathcal T^+=\bigcap_{0<\delta\le1}\overline{\mathcal T_\delta}\). Then \(\mathcal T^+\) is a compact semialgebraic set, \(\Theta(\mathcal T^+)=\Gamma^+_{\mathfrak c}\), and for every polynomial \(P\), \(\cA_{\Theta(\cdot)}P\) is a polynomial in the tagged data.

Indeed, the functions \(\varphi_j\) are semialgebraic (quotients of sums of cubes of positive parts of polynomials with rational coefficients), the classes \(\Pi(c_j)\) are finite data, \(m\) is algebraic (Proposition~\ref{prop:asec}), and \(p_w\), \(\tau_g\), \(Z_g\), the quiet condition, \(b_g\) and \(U_{g,i}\) (a maximum of finitely many functions, each a polynomial on each of the finitely many sets of chart data on which the supports of the row are fixed) are semialgebraic functions of the chart data; so the set of pairs \((\delta,\text{tagged data})\) with tagged data in \(\mathcal T_\delta\) is semialgebraic by the Tarski--Seidenberg theorem \cite{bochnak1998,basu2006}, and the closure and the intersection over \(\delta\) are expressed by first-order formulas. For \(\delta\le1\) the tagged data are bounded (Lemma~\ref{lem:onestage}(a)), so \(\Theta(\overline{\mathcal T_\delta})=\overline{\mathcal C^{\mathfrak c}_\delta}\), and the image of a decreasing intersection of compact sets is the intersection of the images. Finally \(\cA P=\nabla P(y)\cdot d+\sum_w\mu_w\Phi_P(y,l_w,\omega_w)-\lambda P(y)\), and \(\Phi_P\) is a polynomial in \((y,l,\omega)\). So the sets of moment vectors \((\cA_\chi x^\alpha)_{|\alpha|\le D}\), \(\chi\in\Gamma_{\mathfrak c}\), are semialgebraic for every finite game, in contrast with the raw block charts of Proposition~\ref{prop:nonsemialg}. We do not claim that the constant \(M_{\mathfrak c}\) is computable, and we state no decision procedure based on these tests.
\end{remark}

\paragraph{The converse: a claim.}
\emph{Claim} (not proved in this text). Let \(\mathfrak c\) be a coarsening of mesh \(\eta\). If some finite nonnegative measure on \(\Gamma_{\mathfrak c}\) satisfies \eqref{eq:relayid}, then for every \(\epsilon'>0\) there is an ordinary profile from \(t\), without a public randomizing device and with a finite public controller, whose regret is at most \(\eta+\epsilon'\) for every player and whose mark law is within \(\epsilon'\) of \(\pi\) in total variation.

If the claim holds, then together with Theorem~\ref{thm:relays} it gives: \(\pi\) is a limiting law if and only if \eqref{eq:relayid} has a finite nonnegative solution at every coarsening, if and only if it has one along a sequence of coarsenings whose mesh tends to zero, if and only if it has one of mass at most \(M_{\mathfrak c}\) at every coarsening. The claim uses no bound on the mass; the bound \(M_{\mathfrak c}\) of Theorem~\ref{thm:relays} matters only for Corollary~\ref{cor:relayneg}.

\emph{Outline of a proof (an outline only, not a proof).} (1) Lemmas~\ref{lem:smooth}, \ref{lem:collection} and~\ref{lem:chain} carry over to \(\X_{\mathfrak c}\), with \(\mathcal G_{\mathfrak c}\) in place of \(\mathcal G_c\), one-stage charts in place of block charts, Lemma~\ref{lem:onestage}(a) in place of Lemma~\ref{lem:oper}(b), and one Gaussian atom at \(E_s(R_\dagger)\) for each point \(N_s\); their proofs use only the compactness of the summary space, the continuity of \(\chi\mapsto\cA_\chi f\), the exact one-chart identity and the finiteness of the measure. (2) The schedule of Section~\ref{sec:sufficiency} runs with credits in \(\X_{\mathfrak c}\) and records in addition the actual live state \(w\) and the last credit realized in play. When a near chart \(g_j\) with state \(s_j\ne w\) is activated, Lemma~\ref{lem:embedding}(a),(c) give, for small near radius and skip budget, a center \(c_{j^*}\) with \(|\cs u_j-c_{j^*}|<\eta\) and \(w\approx_{c_{j^*}}s_j\); a \((c_{j^*},\kappa)\)-transfer policy from \(w\) to \(s_j\) is then played at the unchanged credit, followed by one stage of \(g_j\) with the offset, which is carried on every live outcome, quiet or not. (3) Against deviations during a transfer: an unsupported action is publicly identified and punished, and by \eqref{eq:guard} the deviator gets at most \(c_{j^*,i}+\kappa+\xi_0\le\cs u_{j,i}+\eta+\kappa+\xi_0\); this is the only loss of order \(\eta\), and it is paid once, because the main prescription then ends. Supported actions that raise the probability of a terminal or of an exit from \(S_{c_{j^*},\kappa}\) are limited by removing, at each stage, each player's actions whose conditional probability of such an outcome exceeds a threshold \(a_0\) (stopping when more than \(a_1\) of a player's mass is removed), and by a public monitor that stops the transfer when a player's accumulated conditional probability of such outcomes exceeds \(b_0\); stops are attributed by Lemma~\ref{lem:attribution}; after an actual terminal or exit, play continues with a fixed continuation whose effect on payoffs and on the law is at most \(2R\) times its probability. The thresholds \(a_0,a_1,b_0\) must be chosen after the number of planned transfers is fixed, and then the failure probability of each transfer. (4) Lemmas~\ref{lem:honest}, \ref{lem:deviation} and~\ref{lem:plan} would then be applied with one-stage charts; no block deadline is needed, since charts last one stage and transfers have finite horizons.

What has not been verified: that Lemmas~\ref{lem:honest}, \ref{lem:deviation} and~\ref{lem:plan} hold in \(\X_{\mathfrak c}\) when charts have sources at several states and the jumps include nonquiet changes of state, which are bounded but not small; the control of far skips of nonquiet jumps; the composition of the transfer segments with the stopped supermartingale argument of Lemma~\ref{lem:deviation}; that rows thinned by the thresholds \(a_0,a_1\) remain guarded with a slightly larger \(\kappa\) and still reach their target with probability close to one; that the public stops and time-outs of transfers are rare under the profile and can be attributed by Lemma~\ref{lem:attribution}; the transfer to \(s\) before a zero commitment for an atom \(N_s\); and the order of all parameters including the transfers. Until these steps are written out and checked, the claim remains a claim.

\paragraph{Earlier work for this section.}
The guard \eqref{eq:guard} (a cap on every unilateral action priced at the security value of the actual successor, with exit from the eligible states treated as failure), classes of states between which play can move at an unchanged payoff level, a bound on the expected number of changes of class, and a \(C^2\) partition of unity whose derivatives agree within a class are the devices of the dual construction in \nolinkurl{archive/piecewise-full-game-certificates.md} (10 December 2026) of \cite{cowgill}; our proof of Lemma~\ref{lem:exposure} (balls of payoff levels, the debt and the martingale part of the best-reply value) differs from the count there. If-and-only-if characterizations of uniform Nash payoffs by finite occupation balances of state-tagged price points at every resolution, for all finite stochastic games, are in \nolinkurl{archive/finite-price-balances-for-uniform-nash-existence.md} (11 December 2026). The extraction of a zero-safe set from equilibrium play that never ends, by conditional Borel--Cantelli arguments, is in \nolinkurl{archive/a-finite-test-for-equilibrium-with-eternal-survival.md} (11 December 2026) and, for profiles whose probability of ending vanishes, in \cite[Lemma~8, Theorem~9(b) and the proof of Corollary~11]{companion}. What is done here is the version for the law of the marks at every coarsening, with one-stage charts normalized by their energy and a bound on the mass that depends only on the game and the coarsening.

\section{Examples}\label{sec:examples}

The examples are small. The first shows two different credits at the same live state inside one equilibrium; the second and the third show the tests excluding a law; the fourth shows a set of raw block charts that is not semialgebraic; the fifth illustrates the objects of Section~\ref{sec:relays}; a table lists further small games. The binary three-player game, the finite flow test and the comparison with terminal-only rules of an earlier version of this work are not part of this text.

\paragraph{Two credits at one state.}
There are three players with actions \(\{0,1\}\); a row \(abc\) means that player~1 plays \(a\), player~2 plays \(b\) and player~3 plays \(c\). The live states are \(t\) (initial), \(s_1\) and \(s_2\); there are two marks \(z_1,z_2\) with rewards \(r(z_1)=(3,2,-1)\) and \(r(z_2)=(1,1,3)\), and \(r(\dagger)=0\). The transitions are
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
state & row & next position \\
\midrule
\(t\) & \(100\) & \(s_1\) \\
\(t\) & \(011\) & \(s_2\) \\
\(s_1\) & \(110\) & \(z_1\) with \(1/4\), \(s_2\) with \(1/4\), \(t\) with \(1/2\) \\
\(s_1\) & \(001\) & \(s_2\) \\
\(s_2\) & \(110\) & \(z_2\) with \(1/2\), \(t\) with \(1/2\) \\
\(s_2\) & \(001\) & \(s_1\) with \(1/2\), \(t\) with \(1/2\) \\
\bottomrule
\end{tabular}
\end{center}
and every other row leads to \(t\) with probability one. Let \(R_1=R_{z_1}\), \(R_2=R_{z_2}\), and write credits as (payoff part; law part on \(z_1,z_2,\dagger\)).

The profile \(\sigma^{\rm A}\) uses a public \emph{phase} \(\mathrm A\) or \(\mathrm B\): it starts in \(\mathrm A\); a return to \(t\) from \(s_1\) sets \(\mathrm A\), a return from \(s_2\) sets \(\mathrm B\). At \(t\) the row is \(100\) in phase \(\mathrm A\) and \(011\) in phase \(\mathrm B\); at \(s_1\) and \(s_2\) it is \(110\). At the first stage at which the realized row differs from the prescribed one, all players switch to action \(0\) for ever.

\begin{proposition}[Two credits at one state]\label{prop:signed}
(a) The return condition holds, with \(d=2\) and \(\theta=1/2\), and \(m_i(s)=0\) for every player and state.
(b) \(\sigma^{\rm A}\) is an exact Nash equilibrium from \(t\) (regret zero), with payoff \((2,\frac32,1)\) and mark law \(\pi=(\frac12,\frac12,0)\).
(c) Let \(u_{\rm A}=(2,\frac32,1;\frac12,\frac12,0)=q(\pi)\) and \(u_{\rm B}=(1,1,3;0,1,0)=R_2\). The chart \(g_{\rm A}\) with source \(u_{\rm A}\) plays \(100\) at \(t\) and \(110\) at \(s_1\) and \(s_2\) (as stationary rows), and labels a return from \(s_1\) by \(u_{\rm A}\) and a return from \(s_2\) by \(u_{\rm B}\); the chart \(g_{\rm B}\) with source \(u_{\rm B}\) plays \(011\) at \(t\) and \(110\) at \(s_1\) and \(s_2\), and labels every return by \(u_{\rm B}\). Both have zero defect, with \((e,b)=(\frac38,\frac{35}{32})\) and \((\frac12,\frac12)\), and
\[
 \nu=\tfrac{35}{16}\,\delta_{\chi(g_{\rm A})}+\tfrac14\,\delta_{\chi(g_{\rm B})}
\]
satisfies \eqref{eq:identity}, with mass \(\frac{39}{16}\).
\end{proposition}

\begin{proof}
(a) \(D=\{s_1,s_2\}\). No row at \(s_1\) leads to \(s_1\), and every row at \(s_2\) leads to \(t\) with probability at least \(\frac12\); so no nonempty subset of \(D\) is invariant. Two stages in \(D\) from \(s_1\) or from \(s_2\) pass through \(s_2\), which is left for \(t\) or \(z_2\) with probability at least \(\frac12\); so \(\theta=\frac12\). Security: if the two other players always play \(0\), every realized row has at most one \(1\), no row \(110\) occurs, and play never ends; so \(m_i\le0\). Players~1 and~2 have nonnegative rewards, and player~3 avoids \(z_1\), its only negative reward, by playing \(1\) at \(s_1\); so \(m_i\ge0\).
(b) Let \(v(\cdot)\) denote honest values. The value at \(s_2\) is \(\frac12R_2+\frac12v_{\rm B}\) in both phases, and \(v_{\rm B}=v(s_2)\); so \(v_{\rm B}=v(s_2)=R_2\). In phase \(\mathrm A\), \(v_{\rm A}=v(s_1)=\frac14R_1+\frac14v(s_2)+\frac12v_{\rm A}\), so \(v_{\rm A}=\frac12(R_1+R_2)\), whose payoff part is \((2,\frac32,1)\) and law part \((\frac12,\frac12,0)\); play ends almost surely, since each excursion ends with probability at least \(\frac38\). All honest continuation payoffs, \((2,\frac32,1)\) and \((1,1,3)\), are nonnegative. A row that differs from a prescribed one (\(100\) or \(011\) at \(t\), \(110\) at \(s_1,s_2\)) in one player's action is not listed, so it leads to \(t\); from then on the other two play \(0\) and, as in (a), the deviator's payoff is \(0\). Fix any strategy of a player \(i\), let \(T\) be the first stage at which \(i\)'s action differs from the prescribed one, and \(h_T\) the history at that stage. The prescribed actions are pure and play before \(T\) is honest, so \(v_i(h_{k\wedge T})\) is a bounded martingale; on \(\{T=\infty\}\) play is honest and its limit is \(i\)'s terminal payoff, and on \(\{T<\infty\}\) it is \(v_i(h_T)\ge0\), while the deviator then gets \(0\). By optional stopping the deviator's payoff is at most \(v_i\) at the start.
(c) Under \(g_{\rm A}\) the block ends at \(z_1\) with probability \(\frac14\), at \(z_2\) with \(\frac18\), returns from \(s_1\) with \(\frac12\) and from \(s_2\) with \(\frac18\); so \(e=\frac38\), \(C_{g_{\rm A}}=\frac12\delta_{u_{\rm A}}+\frac18\delta_{u_{\rm B}}\), \(Z_{g_{\rm A}}=\frac14R_1+\frac18R_2+\frac12u_{\rm A}+\frac18u_{\rm B}=u_{\rm A}\), and \(b=\frac38+\frac18|u_{\rm B}-u_{\rm A}|^2=\frac38+\frac18\cdot\frac{23}4=\frac{35}{32}\). Under \(g_{\rm B}\), \(e=\frac12\), \(C=\frac12\delta_{u_{\rm B}}\), \(Z=u_{\rm B}\), \(b=\frac12\). The labels lie in \(K\) since \(m(t)=0\). The conditional honest scores inside the blocks are \((2,\frac32,1)\) at \(t\) and \(s_1\) in \(g_{\rm A}\), and \((1,1,3)\) at \(t\) in \(g_{\rm B}\) and at \(s_2\) in both, all nonnegative, and every unsupported action leads to \(t\) and is priced \(m_i(t)=0\); the argument of (b) gives \(U_{g,i}=\cs u_i\). So both defects are zero and both summaries lie in \(\Gamma_+\). By Lemma~\ref{lem:oper}(b), for every \(f\), \(\frac{35}{16}\cA_{\chi(g_{\rm A})}f=2(\frac12f(u_{\rm A})+\frac18f(u_{\rm B})-f(u_{\rm A}))\) and \(\frac14\cA_{\chi(g_{\rm B})}f=\frac12(\frac12f(u_{\rm B})-f(u_{\rm B}))\); the sum is \(-f(u_{\rm A})=-f(q)\). The weights are the expected numbers of block starts in each phase (\(2\) and \(\frac12\)) times the energies. As Lemma~\ref{lem:mass} requires, \(1+\sum_z\pi_z|R_z-q|^2-\int\sum_zk_z|u-R_z|^2\,d\nu=1+\frac{23}4-\frac{35}{16}\cdot\frac{12}{35}\cdot\frac{23}4=\frac{39}{16}\).
\end{proof}

What the example shows and what it does not. One equilibrium uses two different credits, \(u_{\rm A}\ne u_{\rm B}\), at the same state \(t\), and the measure of Theorem~\ref{thm:main} has an atom at each. The incentives are simple: every deviation leads to \(t\) and is punished at \(0\), below every promise; no promise is negative and no whole-block incentive condition binds. Two credits are not needed for an equilibrium of this game that puts mass on \(z_1\): the stationary profile with rows \(100\), \(110\), \(110\) at \(t,s_1,s_2\) and the same switch to \(0\) is also an exact Nash equilibrium (same proof; its honest values are \((\frac73,\frac53,\frac13)\) at \(t\) and \(s_1\) and \((\frac53,\frac43,\frac53)\) at \(s_2\)), with law \((\frac23,\frac13,0)\) and one credit per state. Among the \(512\) pure stationary profiles, the exact equilibria from \(t\) give only two laws, never-ending play and \(z_2\) for sure (this last statement is computed, not proved here).

\paragraph{A law with no measure.}
One player at one live state \(t\) chooses \(Q\), which ends play at a mark \(z\) with reward \(1\), or \(C\), which stays at \(t\). Here \(D=\varnothing\), so the return condition holds.

\begin{proposition}\label{prop:nomeasure}
In this game the law \(\mathbf e_\dagger\) (play never ends) is not a limiting law, \eqref{eq:identity} has no finite solution for it, and \(P(x)=-\lw x_\dagger\) satisfies \eqref{eq:separator}. The only limiting law is \(\mathbf e_z\).
\end{proposition}

\begin{proof}
\(m(t)=1\), since \(Q\) gives \(1\). No set is zero-safe, because at \(t\) the action \(Q\) gives \(1>0\) in (Z2); so \(\Gamma=\Gamma_+\), on which \(k_\dagger=0\). By Lemma~\ref{lem:oper}(c), \(\cA_\chi P=k_\dagger=0\) on \(\Gamma\), while \(-P(q)=\pi_\dagger=1>\bar M\max\{0,0\}\); so \eqref{eq:separator} holds, and by \eqref{eq:law} no finite measure satisfies \eqref{eq:identity}. Directly: a profile with regret \(\epsilon\) has payoff \(1-\Pp(\dagger)\ge1-\epsilon\), so \(\pi_\dagger=0\) for every limiting law, and \(Q\) at once has regret zero.
\end{proof}

\paragraph{Two traps.}
One player; live states \(s_0\) (initial), \(a\) and \(b\). At \(s_0\) the player moves to \(a\) or to \(b\). At \(a\) it chooses between ending play at a mark \(z_a\) and staying at \(a\); at \(b\) likewise with a mark \(z_b\); both rewards are \(1\). The return condition fails at \(s_0\), since \(\{a\}\) is invariant, so Theorem~\ref{thm:main} does not apply.

\begin{proposition}\label{prop:twotraps}
The limiting laws from \(s_0\) are exactly the laws \((p,1-p,0)\) on \((z_a,z_b,\dagger)\), \(p\in[0,1]\). For every coarsening \(\mathfrak c\), the affine polynomial \(P(y)=\cs y_1-1\), the payoff coordinate of \(y\) minus one, satisfies the condition of Corollary~\ref{cor:relayneg} for every law with \(\pi_\dagger>0\).
\end{proposition}

\begin{proof}
All rewards are \(1=R\), so the payoff of a profile is the probability that play ends, a best reply gets \(1\), and the regret of a profile is its probability of never ending. Moving to \(a\) with probability \(p\) and ending play at once has regret zero and law \((p,1-p,0)\); a limiting law has \(\pi_\dagger=0\). Here \(m=1\) at every state, and no set is zero-safe (ending play gives \(1>0\) at \(a\) and \(b\), and the moves at \(s_0\) are priced \(m=1>0\)), so \(Z_0=\varnothing\) and \(\Gamma_{\mathfrak c}=\Gamma^+_{\mathfrak c}\). By Lemma~\ref{lem:onestage}(d) with \(\ell(x)=\cs x_1-1\), \(\cA_\chi P=-\sum_zk_z(r(z)-1)=0\) on \(\Gamma_{\mathfrak c}\), since \(r(z_a)=r(z_b)=1\) and \(k_\dagger=0\). And \(-P(E_{s_0}(q))=1-\cs q=\pi_\dagger>0=M_{\mathfrak c}\max\{0,0\}\).
\end{proof}

The same exclusion follows from \(\cs q\ge m(s_0)\), which every limiting law satisfies (Lemma~\ref{lem:security}(b)); the example shows it as an instance of Corollary~\ref{cor:relayneg}.

\paragraph{Raw block charts need not form a semialgebraic set.}
Three players; live states \(t\) (initial) and \(s\). At \(t\) each player has one action and play moves to \(s\). At \(s\) players~1 and~2 choose \(W\) (wait) or \(Q\) (quit), and player~3 chooses \(W\) or \(O\) (override). If player~3 plays \(O\), play ends at a mark \(L\) with reward \((1,1,1)\). Otherwise two quits end play at \(H\), \((3,3,1)\); a quit by player~1 alone at \(S_1\), \((1,2,1)\); a quit by player~2 alone at \(S_2\), \((2,1,1)\); and if nobody quits, play returns to \(t\) with probability \(\frac12\) and stays at \(s\) otherwise. The return condition holds (\(s\) is left with probability at least \(\frac12\) at every stage). Let \(v^*=R_L\).

\begin{proposition}\label{prop:nonsemialg}
\(m_i=1\) for every player at \(s\) and \(t\), so \(v^*\in K\). Let \(E^*\) be the set of the numbers \(e_g\) over all charts \(g\) with \(Z_g=u_g\), \(U_{g,i}\le\cs u_{g,i}\) for all \(i\), \(C_g=(1-e_g)\delta_{v^*}\), and \(\tau_g(z)=0\) for \(z\ne H\). Then \(E^*=\{0\}\cup\{2^{-N}:N=0,1,2,\ldots\}\), which is not a semialgebraic subset of \(\R\).
\end{proposition}

\begin{proof}
Security: each of players~1 and~2 gets at least \(1\) by quitting at \(s\), and at most \(1\) if the other two always wait (waiting for ever pays \(0\)); player~3 gets \(1\) at every mark and secures \(1\) by \(O\). Let \(g\) be such a chart and \(w\) an open block history at \(s\) of positive honest probability, with quit probabilities \(p_1,p_2\) and override probability \(p_3\) at \(w\). Since \(\tau_g\) charges only \(H\), \(p_3=0\) and \(p_1(1-p_2)=(1-p_1)p_2=0\), so \(p_1=p_2\in\{0,1\}\). Hence honest play either waits for ever (\(e_g=0\)) or quits jointly at the \((N+1)\)th stage at \(s\) for some \(N\ge0\), which is reached with probability \(2^{-N}\) (\(e_g=2^{-N}\)). Conversely, for \(N\ge0\) let \(g_N\) wait at the first \(N\) stages at \(s\), quit jointly at the next, label every return by \(v^*\), and have the source \(u_N=2^{-N}R_H+(1-2^{-N})v^*\), whose payoff part \((1+2^{1-N},1+2^{1-N},1)\) is at least \(m(t)\); let \(g_\infty\) wait for ever with source \(v^*\). Then \(Z=u\), and the incentive condition holds: player~3 scores \(1\) everywhere; for player~1 (and symmetrically~2), an unsupported quit at a waiting stage ends play at \(S_1\) and scores \(1\), an unsupported wait at the quitting stage scores \(2\) (mark \(S_2\)), while the honest conditional score is \(3\cdot2^{-j}+1-2^{-j}\ge1\) at a waiting stage \(j\) stages before the quit and \(3\) at the quitting stage; as in Proposition~\ref{prop:signed}(b), \(U_{g,1}=\cs u_1\). So \(E^*\) is as stated. A semialgebraic subset of \(\R\) is a finite union of points and intervals \cite{bochnak1998}; \(E^*\) is infinite and contains no interval.
\end{proof}

The set \(E^*\) is the projection, on the coordinate \(e_g\), of the raw data \((e_g,u_g,C_g,\tau_g)\) of exact charts satisfying \(C_g=(1-e_g)\delta_{v^*}\) and \(\tau_g(z)=0\) for \(z\ne H\). Hence these raw data have no description as a semialgebraic set in finitely many real coordinates in which \(e_g\) is a coordinate and these two conditions are semialgebraic, since projections of semialgebraic sets are semialgebraic. The return condition alone therefore does not give the description by bounded deterministic blocks of Section~\ref{sec:tests}. The statement concerns raw data, not the normalized graph \(\Gamma\): a return credited at the source is invisible in a summary. For example, the chart that waits two stages, credits a return after the first stage at \(u_1\) and a return after the second at \(v^*\), and quits at the third, has \(e=\frac14\), zero defect (its honest scores are \(2\), \(2\) and \(3\)), source \(u_1\), and the same summary as \(g_1\), whose \(e\) is \(\frac12\). Nor does the proposition concern the set of limiting laws; a ten-player quitting game whose set of uniform Nash payoffs is not semialgebraic is in \nolinkurl{archive/nonsemialgebraic-equilibrium-payoff-set.md}, and a bounded continuation path whose unique compact viable set is not semialgebraic is in \nolinkurl{archive/semialgebraic-continuation-counterexample.md} (both 11 December 2026) of \cite{cowgill}. For this game, as for every finite game, the one-stage graph of Section~\ref{sec:relays} is semialgebraic (Remark~\ref{rem:semialg}).

\paragraph{Three traps.}
This example is a trivial illustration of the objects of Section~\ref{sec:relays}: all rewards are equal. Two players with actions \(\{0,1\}\) play at live states \(a\) (initial), \(b\), \(c\), arranged in a cycle \(a\to b\to c\to a\). The row \(00\) stays at the current state, \(11\) moves one step along the cycle, and \(01\) or \(10\) ends play at a mark given by the state and the row; every such mark has reward \((1,1)\). The return condition fails for every choice of the initial state, since \(00\) holds every state.

\begin{proposition}\label{prop:threetraps}
(a) \(m=(1,1)\) at every state, and the limiting laws from \(a\) are exactly the laws with \(\pi_\dagger=0\). (b) Let \(z=(b,01)\). For every coarsening \(\mathfrak c\), \(E_a(R_z)=E_b(R_z)\), and \(\nu=\delta_{\chi(g)}\), with \(g\) the one-stage chart at \(b\) with source \(R_z\) and row \(01\), satisfies \eqref{eq:relayid} for the law \(\mathbf e_z\).
\end{proposition}

\begin{proof}
(a) Against fixed strategies of the other player, a player who plays at every history the action opposite to the other's more likely action ends play with probability at least \(\frac12\) at every stage, and so gets \(1=R\). Hence every profile that ends almost surely has regret zero, and a profile that never ends with probability \(p\) has regret \(p\) for each player; so every limiting law has \(\pi_\dagger=0\). Conversely, every law with \(\pi_\dagger=0\) is the law of a profile that ends almost surely. At a state of the cycle, a stage at which player~1 plays \(1\) with probability \(x\) and player~2 plays \(0\) ends play at the mark of the row \(10\) with probability \(x\) and otherwise stays (row \(00\)); a stage with the roles exchanged does the same for the row \(01\); and the row \(11\) moves to the next state. Choosing these probabilities in turn at \(a\), \(b\) and \(c\), with probability one at the last stage at \(c\), gives every such law exactly. (b) At \(v=(1,1)\) and every \(\kappa>0\), the row \(11\) is \((v,\kappa)\)-guarded at every state (a deviation ends play with reward \(1\); the honest successor is priced \(m=1\)), and it moves along the cycle; so \(v\in H_{ab}\). If \(\varphi_j(v)>0\), then \(v\in\bar B_j\), so \(a\) and \(b\) are not separated at \(c_j\) (Definition~\ref{def:coarsening}); hence \(F_a(v)=F_b(v)\). The chart \(g\) ends play at \(z\) with probability one: \(e^{\rm T}_g=b_g=1\), \(Z_g=R_z\), and the unsupported actions lead to \(c\) (row \(11\)) or stay at \(b\) (row \(00\)), priced \(1\); so its defect is zero, \(\chi(g)=(b,E_b(R_z),0,0,\mathbf e_z)\in\Gamma^+_{\mathfrak c}\), and \(\cA_{\chi(g)}f=-f(E_b(R_z))=-f(E_a(R_z))\).
\end{proof}

\paragraph{Further small games.}
Table~\ref{tab:small} lists six small games with one live state, which are in the scope of Theorem~\ref{thm:main}, with a measure satisfying \eqref{eq:identity} and its mass. Rows 1, 2, 4, 5 and 6 are limiting laws of the profiles named; row 3 is a profile with positive regret, for which the measure built in Section~\ref{sec:necessity} from the raw charts satisfies the identity exactly at the target \(X(h_0)\), with charts of positive defect. In row 2 the three-player quitting game has a cyclic equilibrium of the kind found by Flesch, Thuijsman and Vrieze \cite{ftv1997}: payoff \((1,3,0)\), \((0,1,3)\) or \((3,0,1)\) when player 1, 2 or 3 quits alone, \(0\) when two or more quit; in phase \(k\) player \(k\) quits with probability \(\frac12\). The entries were computed in exact arithmetic (Section~\ref{sec:how}); they are not proved in the text, except rows 5 and 6, which follow from Lemma~\ref{lem:zero}, Proposition~\ref{prop:nomeasure} and Lemma~\ref{lem:oper}(b).

\begin{table}[htbp]
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rlllll@{}}
\toprule
 & game and profile & law \(\pi\) & measure \(\nu\) & mass & \(1+\tr\Cov_\pi\) \\
\midrule
1 & two players quit or continue; \(x=y=\frac12\) & \((\frac13,\frac13,\frac13,0)\) & one chart & \(1\) & \(2\) \\
2 & three-player cyclic quitting & \((\frac47,\frac27,\frac17,0,0)\) & three charts & \(\frac{23}7\) & \(\frac{39}7\) \\
3 & same, quit probabilities \((\frac12,\frac{11}{20},\frac9{20})\) & (regret \(\frac{58}{701}\)) & three raw charts & \(3.246\) & \(5.509\) \\
4 & one player, quit (reward \(0\)) w.p. \(\frac12\), then stay & \((\frac12,\frac12)\) & \(\frac34\delta_g+\frac12\delta_{\chi_\dagger}\) & \(\frac54\) & \(\frac32\) \\
5 & one player, quit pays \(-1\); stay for ever & \((0,1)\) & \(\delta_{\chi_\dagger}\) & \(1\) & \(1\) \\
6 & one player, quit pays \(1\); quit at once & \((1,0)\) & \(\delta_{\chi(g)}\), \(g\) ends at once & \(1\) & \(1\) \\
\bottomrule
\end{tabular}
\caption{Small games with one live state. In row 1 the rewards are \((1,\frac12)\) if only player 1 quits, \((\frac12,1)\) if only player 2 quits and \((0,0)\) if both quit; the chart has source \(q\), ends play with probability \(\frac34\) and returns to \(q\) otherwise. In row 2 the chart of phase \(k\) has \(e=\frac12\), \(b=\frac{23}{14}\), and the weights are \(\frac{92}{49},\frac{46}{49},\frac{23}{49}\). The last column is the bound of Lemma~\ref{lem:mass} (computed at \(X(h_0)\) in row 3).}
\label{tab:small}
\end{table}

\section{Scope}\label{sec:scope}

Theorem~\ref{thm:main} characterizes limiting laws; it does not assert that the set of limiting laws is nonempty, and nothing in the text decides exact feasibility at zero error. Proposition~\ref{prop:negative} is a finite form of exclusion, and Proposition~\ref{prop:effective} is a procedure with a positive error that needs an effective description of the graph. Without the return condition, only one direction is proved: every limiting law passes the tests of Theorem~\ref{thm:relays}; that passing them suffices is a claim with an outline. The criterion is Nash regret at the initial state against unilateral deviations; the profiles we build are not subgame perfect, and their punishments need not be credible. The examples are small, and the incentives in them are simple.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, Astra~6.2 (OpenAI) and Claude Fable~5.2 (Anthropic), inside his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the characterization, its proof strategy, the examples and the first version of the text and programs were obtained mainly with Astra~6.2; Claude Fable~5.2 carried out separate checks of the proofs, the programs and the credits to earlier work, and made the corrections that came out of the checks (precise definitions, written-out proofs, the bound on the mass, credits to earlier work, corrected citations). The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, Claude Fable~5.2, which checked the arguments separately and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} Proved in the text: Lemmas~\ref{lem:behavioral}, \ref{lem:return}, \ref{lem:graph}, \ref{lem:oper}, \ref{lem:zero}, \ref{lem:density}, \ref{lem:mass}, \ref{lem:target}, \ref{lem:accounts} to~\ref{lem:chain}, \ref{lem:honest} to~\ref{lem:plan} and~\ref{lem:moments}; Lemma~\ref{lem:security}(a), (b) and, in Appendix~\ref{sec:security}, (d); Theorem~\ref{thm:main}, both directions; Propositions~\ref{prop:negative} and~\ref{prop:effective}; in Section~\ref{sec:relays}, Lemmas~\ref{lem:transfer} to~\ref{lem:onestage}, Theorem~\ref{thm:relays}, Corollary~\ref{cor:relayneg}, the equivalence for one live state after the proof of Theorem~\ref{thm:relays}, and Remark~\ref{rem:semialg}; Propositions~\ref{prop:signed} to~\ref{prop:threetraps}; Lemmas~\ref{lem:afix} to~\ref{lem:aupper} and Proposition~\ref{prop:asec}. Stated with an outline only, and not proved: the claim of Section~\ref{sec:relays} (sufficiency at a coarsening), and with it the converse of Theorem~\ref{thm:relays}, except for one live state. Quoted from the companion text \cite{companion} (version v1.0): its Lemmas~6 and~7 for Lemma~\ref{lem:security}(c); its Theorem~1(a) and~(c), Proposition~3 and the rule of its Section~2 for Lemma~\ref{lem:attribution}; its Corollary~11 and the proof of it for Remark~\ref{rem:uniform}. Also quoted: Kuhn's theorem on behavioral strategies \cite{aumann1964}; the Tarski--Seidenberg theorem and quantifier elimination \cite{bochnak1998,basu2006}; Carath\'eodory's theorem, Prokhorov's theorem, and standard results of probability (optional stopping, convergence of bounded martingales and supermartingales, the maximal inequalities of Doob, L\'evy's zero--one law and his extension of the Borel--Cantelli lemma). Only computed, and not proved in the text: that the pure stationary equilibria of the game of Proposition~\ref{prop:signed} give only two laws; the entries of rows 1 to 4 of Table~\ref{tab:small}; and a numerical comparison, on random games with one live state, of the best stationary punishment with the point between the one-sided sets of Appendix~\ref{sec:security}, which no proof uses. No numbered statement of the draft from which this text was prepared was found to be false. The draft had definitions given only in words and proofs given as sketches, which are now written out; two sentences of running text that were false as written (one stated for every chart a formula that holds only on the graph, one claimed that the rate of a chart can be recovered from its normalized summary), which are corrected; a bound on the mass that was not derived, which is replaced by the bound of Lemma~\ref{lem:mass}; one step of the appendix that did not hold as written, which is replaced; a general theorem that was not a precise statement and whose sufficiency rested on an unchecked step, which is now stated at the strength proved; a program whose description claimed checks it did not perform, which is left out; and missing credits and inaccurate descriptions of published work, which are added and corrected. References to \cite{akrs2024paths} are to its arXiv and open-access published versions, to \cite{akrs2026aps} to its open-access version, to \cite{solanvieille2025nonrect} to its arXiv version, to \cite{chatterjee2006upward} to the 2005 report of the same title and to \cite{solan2000two} to its 2000 discussion-paper version; other versions may differ. For \cite{afps2025,brice2026,lisorin2016} we rely on their stated results and have not checked their proofs. The following are cited only for results that are standard knowledge, and we have not checked these against the original texts: \cite{vieille2000reduction,vieille2000recursive,vieille2000solvable,solanvieille2001,simon2012,ftv1997,hstv2011,fudenbergyamamoto2011,mertensneyman1981,neyman2003,everett1957,aumann1964,alon2024,asmussen2003,puterman1994,bertsekastsitsiklis1991,courcoubetis1995,dealfaro1997,stockbridge1990b,bhattborkar1996,ks1998,ks2001,helmes2001,cho2002,lasserre2001,lasserre2008,basu2006,bochnak1998,fudenbergmaskin1991,sorin1986}; the rule of \cite{alon2024} is used only through \cite{companion}.

\textbf{Earlier work:} Characterizations of the same kind for payoffs are earlier work: the public repository \cite{cowgill} proves, for all finite stochastic games with public states and actions, that a specified vector is a uniform Nash payoff if and only if finite occupation balances of state--price points exist at every resolution (\nolinkurl{archive/finite-price-balances-for-uniform-nash-existence.md}, \nolinkurl{archive/full-game-ceiling-certificates.md}, \nolinkurl{archive/uniform-equilibrium-via-weighted-matching-of-continuation-prices.md}), with a dual form by piecewise polynomial certificates (\nolinkurl{archive/piecewise-full-game-certificates.md}); by \cite[Corollary~11]{companion}, which gives another proof of \nolinkurl{archive/recursive-uniformization.md}, these are the limiting payoffs of our criterion in recursive games. The devices of the proofs are credited where they are used: terminal-law labels and the quadratic variation of the law martingale, the growth of unnormalized visit mass, the common return state with its geometric tail and deviations priced at the security value of the actual successor, the extraction of a safe set from play that never ends, Gaussian smoothing of a polynomial balance, the selection of one plan with feasibility for each instruction, guarded classes of states with a bounded number of changes of class and a \(C^2\) partition of unity whose derivatives agree within a class, and finite certificates of nonexistence, all in notes of \cite{cowgill}; and the accounts with security bounds off the support, the zero-payoff profile from play that never ends, the security values and punishments, the attribution rule and the cutoff with blame and punishment, all in \cite{companion}, with rare-event blame for one deviator due to \cite{alon2024}. In the published literature, \cite{akrs2024paths} gives an existence equivalence for quitting games and \cite{akrs2026aps} characterizes a set of subgame-perfect payoffs of quitting games; the standard tools (regeneration, occupation measures of controlled processes, moment methods, quantifier elimination, Everett's one-sided regions) are cited where they are used. What is done here is the version for the law of terminal marks, never-ending play included, with one normalized occupation identity whose solutions have bounded mass, under a common return state and with complete proofs of both directions; without the return condition, the necessity of a family of tests indexed by coarsenings, with a bound on the mass that depends only on the game and the coarsening; the examples; and the proof of Proposition~\ref{prop:asec} for a team of independent opponents.

\textbf{Limits:} We prove no existence result, and nothing in the text decides exact feasibility at zero error. Without the return condition only necessity is proved; sufficiency is a claim with an outline. The examples are small and their incentives are simple; they do not show that two credits at one state are needed for an equilibrium of any game. The results concern unilateral deviations from Nash play at the initial state; the punishments are not subgame perfect. The attribution at the cut (Lemma~\ref{lem:attribution}), Lemma~\ref{lem:security}(c) and Remark~\ref{rem:uniform} are quoted from the companion text \cite{companion}, which is not peer reviewed either. Proposition~\ref{prop:effective} needs an effective description of the graph, which Section~\ref{sec:tests} establishes only for blocks of bounded deterministic length. The proofs are long; they were checked with AI assistance, and the results have not yet been peer reviewed. The programs check finite instances only.

{\sloppy\textbf{Programs and saved outputs:} The programs are written in Python~3 and are at \url{https://github.com/tatashbar/continuation-resets-recursive-stochastic-games}, in the folder \texttt{code}; each is run from that folder with \texttt{python3 -I -B}. \texttt{verify\_regeneration.py} checks the game of Proposition~\ref{prop:signed}: its table, the return condition, the security values, the values and the law of the profile, and the change of row after a deviation. \texttt{verify\_occupation.py} checks the identity for the measure of Proposition~\ref{prop:signed}(c), with the two charts entered as data. \texttt{verify\_purity.py} checks finite instances of Proposition~\ref{prop:nonsemialg}. These three came with the first version; their checks are assertions, which are skipped under \texttt{python -O}. \texttt{examples\_exact.py} and \texttt{examples\_more.py} are separately written exact checks of Propositions~\ref{prop:signed}, \ref{prop:nonsemialg} and~\ref{prop:threetraps}, including each deviator's exact best reply, the charts, the identity and the pure stationary equilibria. \texttt{small\_games.py} computes the entries of Table~\ref{tab:small}; \texttt{return\_condition\_test.py} tests Lemma~\ref{lem:return} on random games; \texttt{mass\_identity.py} checks the formula behind Lemma~\ref{lem:mass} on random charts. These use the standard library and run in a few seconds. \texttt{security\_grid.py} and \texttt{security\_grid\_positive.py} (about 20 seconds each; they need \texttt{numpy}) make the numerical comparison of Appendix~\ref{sec:security} on a grid. The file \texttt{code/README.md} gives the command of each program, what it checks and what it does not check; the saved outputs are in \texttt{code/outputs}. The proofs establish the results; the programs check finite instances.\par}

\appendix

\section{Security values against independent opponents}\label{sec:security}

This appendix proves Lemma~\ref{lem:security}(d). The value \(m_i(s)\) is defined in Section~\ref{sec:model} as an infimum over ordinary profiles of the other players of a supremum over the strategies of \(i\). The other players draw independently, so they form a team that cannot correlate; we claim no minimax equality, and the lower bounds below are responses to known strategies of the others, not guarantees against unknown ones.

Fix a player \(i\). For \(w\in\R^S\) let \(w^\sharp\) be the function on \(S\cup\Theta\) equal to \(w\) on \(S\) and to \(r_i(\mu(\vartheta))\) at \(\vartheta\in\Theta\). For a live state \(s\), an action \(b\in A_i(s)\) and a product \(x_{-i}\in\prod_{j\ne i}\Delta(A_j(s))\) put \(\mathrm{ev}^w(s,b,x_{-i})=\Ee_{b,x_{-i}}[w^\sharp(\psi(y))]\), the expectation over the others' actions drawn from \(x_{-i}\) and over the signature \(y\), and
\[
 F(w)(s)=\min_{x_{-i}}\ \max_{b\in A_i(s)}\mathrm{ev}^w(s,b,x_{-i}).
\]
The minimum exists because \(\mathrm{ev}^w\) is continuous on a compact set. \(F\) is monotone (\(w\le w'\) implies \(F(w)\le F(w')\)), and for a constant \(c\ge0\), \(F(w+c\mathbf1)\le F(w)+c\) and \(F(w-c\mathbf1)\ge F(w)-c\), because terminal positions do not move. Write \(m=m_i\in\R^S\).

\begin{lemma}[Fixed point]\label{lem:afix}
\(m=F(m)\).
\end{lemma}

\begin{proof}
Fix \(s\) and \(\xi>0\). Upper bound: let the others draw at \(s\) from a minimizer \(x_{-i}\) of \(F(m)(s)\), and from the next history, if it is live, punish \(i\) with tolerance \(\xi\) (Lemma~\ref{lem:security}(a)). This is an ordinary profile. Whatever \(i\) does at the first stage, given its action \(b\) and the next position, its conditional expected payoff is at most \(m^\sharp(\psi(y))+\xi\); so its payoff is at most \(\max_b\mathrm{ev}^m(s,b,x_{-i})+\xi=F(m)(s)+\xi\). Hence \(m(s)\le F(m)(s)\). Lower bound: let \(\sigma_{-i}\) be any ordinary profile of the others from \(s\), with product \(x_{-i}\) at the first stage. Let \(i\) play an action \(b\) that maximizes \(\mathrm{ev}^m(s,b,x_{-i})\), and at each of the finitely many next live histories \(h'\) a strategy whose payoff against \(\sigma_{-i}[h']\) is at least \(m(s(h'))-\xi\); it exists because \(\sigma_{-i}[h']\) is an ordinary profile from \(s(h')\). Its payoff is at least \(\max_b\mathrm{ev}^m(s,b,x_{-i})-\xi\ge F(m)(s)-\xi\). Hence \(m(s)\ge F(m)(s)\).
\end{proof}

Let \(C^-\) be the set of \(w\in\R^S\) with \(F(w)\le w\) and \(F(w)(s)<w(s)\) at every \(s\) with \(w(s)<0\), and \(C^+\) the set of \(w\) with \(F(w)\ge w\) and \(F(w)(s)>w(s)\) at every \(s\) with \(w(s)>0\).

\begin{lemma}[One-sided vectors]\label{lem:aone}
(a) Let \(w\in C^-\) and, for each \(s\), let \(x_s\) be a minimizer in \(F(w)(s)\). If the others draw from \(x_{s(h)}\) at every live history \(h\), then from every initial state \(s\) every strategy of \(i\) has expected terminal payoff at most \(w(s)\). In particular \(m\le w\).
(b) Let \(w\in C^+\). Against every ordinary profile of the others from \(s\), player \(i\) has a strategy with expected terminal payoff at least \(w(s)\). In particular \(m\ge w\).
\end{lemma}

\begin{proof}
(a) The profile is ordinary and stationary. By Lemma~\ref{lem:behavioral} we may take \(i\)'s strategy behavioral. Let \(W_k=w^\sharp\) of the position after \(k\) stages, frozen at the end of play. At a live history at state \(s_k\), \(\Ee[W_{k+1}\mid h_k]\le\max_b\mathrm{ev}^w(s_k,b,x_{s_k})=F(w)(s_k)\le W_k\), and \(\le W_k-g\) when \(w(s_k)<0\), where \(g\) is the least of \(w(s)-F(w)(s)\) over the states with \(w(s)<0\). So \(W\) is a bounded supermartingale, and \(g\) times the expected number of stages at states with \(w<0\) is at most \(W_0-\inf_k\Ee W_k\), which is finite. Hence on almost every play that never ends, \(w(s_k)\ge0\) from some stage on. \(W_k\) converges almost surely; its limit is the terminal payoff on plays that end and is at least \(0\), the payoff, on plays that never end. By bounded convergence the expected payoff is at most \(\lim\Ee W_k\le W_0=w(s)\). Since this profile is one of those in the infimum, \(m(s)\le w(s)\).
(b) Let \(\sigma_{-i}\) be ordinary. At every live history \(h\) let \(i\) play a pure action maximizing \(\mathrm{ev}^w(s(h),b,\sigma_{-i}(h))\). Since \(\sigma_{-i}(h)\) is a product, this maximum is at least \(F(w)(s(h))\ge w(s(h))\), and at least \(w(s(h))+g\) when \(w(s(h))>0\), where \(g>0\) is the least of \(F(w)(s)-w(s)\) over the states with \(w(s)>0\). The process \(W\) is now a bounded submartingale; the expected number of stages at states with \(w>0\) is finite; on plays that never end the limit of \(W\) is at most \(0\), the payoff; so the expected payoff is at least \(W_0=w(s)\). Hence \(m(s)\ge w(s)\).
\end{proof}

\begin{lemma}[Lower vectors]\label{lem:alower}
For every \(\delta>0\) there is \(w\in C^+\) with \(m-\delta\mathbf1\le w\le m\).
\end{lemma}

\begin{proof}
Let \(\mathcal W\) be the set of \(w\) with \(m-\delta\mathbf1\le w\le m\), \(F(w)\ge w\), and \(F(w)(s)>w(s)\) at every \(s\) with \(w(s)>m(s)-\delta\). It contains \(m-\delta\mathbf1\), since \(F(m-\delta\mathbf1)\ge F(m)-\delta\mathbf1=m-\delta\mathbf1\) by Lemma~\ref{lem:afix}. Call \(s\) \emph{saturated} for \(w\) if \(w(s)=m(s)-\delta\), and choose \(w\in\mathcal W\) with the fewest saturated states.

\emph{Every saturated state binds:} \(F(w)(s)=w(s)\). Otherwise let \(F(w)(s_0)>w(s_0)\) at a saturated \(s_0\), and raise \(w(s_0)\) by a small \(t>0\). By monotonicity all inequalities \(F(w')\ge w'\) persist, the strict ones at unsaturated states persist, and at \(s_0\), \(F(w')(s_0)\ge F(w)(s_0)>w(s_0)+t\) for \(t\) small. So \(w'\in\mathcal W\) has fewer saturated states, a contradiction.

\emph{Every saturated state has \(m(s)\le0\).} Suppose not; let \(c>0\) be the largest value of \(m\) on the saturated states, and \(K\) the set of saturated states with \(m(s)=c\). For \(s\in K\) let \(x_s\) be a minimizer in \(F(w)(s)\); then \(\mathrm{ev}^w(s,b,x_s)\le F(w)(s)=w(s)=c-\delta\) for every \(b\). Fix \(s\in K\) and \(b\) such that, when \(i\) plays \(b\) against \(x_s\), the next position lies outside \(K\) with positive probability, and consider the conditional law of the next position given that it lies outside \(K\). Since \(w^\sharp=c-\delta\) on \(K\), its mean of \(w^\sharp\) is at most \(c-\delta\). Moreover \(m^\sharp\le w^\sharp+\delta\), with equality only at saturated states (at terminals \(m^\sharp=w^\sharp\)). So its mean of \(m^\sharp\) is at most \(c\), and equality would require all its mass on saturated states outside \(K\), where \(w^\sharp=m-\delta<c-\delta\), which contradicts the mean of \(w^\sharp\) being \(c-\delta\) or more. There are finitely many such pairs \((s,b)\), so there is \(\gamma>0\) such that every one of these conditional laws has mean of \(m^\sharp\) at most \(c-\gamma\). Let \(0<\xi<\gamma\), \(s_1\in K\), and let the others draw from \(x_s\) at states \(s\in K\) until play first leaves \(K\), and then punish \(i\) with tolerance \(\xi\) from the first history outside \(K\), if it is live. This is an ordinary profile. Against it, every strategy of \(i\) gets \(0\) on plays that stay in \(K\) for ever, and, summing over the stage of exit, at most \((c-\gamma+\xi)\) times the probability of exit, by Lemma~\ref{lem:security}(a). So its payoff is at most \(\max\{0,c-\gamma+\xi\}<c=m(s_1)\), which contradicts the definition of \(m(s_1)\).

Hence every saturated state has \(w(s)=m(s)-\delta\le-\delta\), so every \(s\) with \(w(s)>0\) is unsaturated and has \(F(w)(s)>w(s)\). With \(F(w)\ge w\) this gives \(w\in C^+\).
\end{proof}

\begin{lemma}[Upper vectors]\label{lem:aupper}
For every \(\delta>0\) there is \(w\in C^-\) with \(m\le w\le m+\delta\mathbf1\).
\end{lemma}

\begin{proof}
Let \(\mathcal W'\) be the set of \(w\) with \(m\le w\le m+\delta\mathbf1\), \(F(w)\le w\), and \(F(w)(s)<w(s)\) at every \(s\) with \(w(s)<m(s)+\delta\). It contains \(m+\delta\mathbf1\). Call \(s\) saturated if \(w(s)=m(s)+\delta\), and choose \(w\in\mathcal W'\) with the fewest saturated states. As in Lemma~\ref{lem:alower} (lowering a saturated coordinate), every saturated state binds: \(F(w)(s)=w(s)\).

Suppose that some saturated state has \(m(s)<0\); let \(c<0\) be the least value of \(m\) on the saturated states, \(K\) the saturated states with \(m(s)=c\), and \(c'>c\) the least value of \(m\) on the other saturated states (\(c'=\infty\) if there are none). Let \(g_0>0\) be the least of \(\delta\) and of \(m(s)-w(s)+\delta\) over the unsaturated states, \(D\) the largest value of \(|w^\sharp-c-\delta|\) over all positions, \(\vartheta=(c'-c)/(2(c'-c+D))\), and \(\gamma=\min\{g_0\vartheta,(c'-c)/2\}\) (\(\gamma=g_0\) if \(c'=\infty\)). This replaces a compactness argument: the others' products below are arbitrary, so no minimum over finitely many cases is available.

\emph{Claim.} Let \(s\in K\) and let \(x\) be any product of the others at \(s\). There is \(b\) with \(\mathrm{ev}^w(s,b,x)\ge c+\delta\), and for such \(b\), with \(Y\) the next position, \(P=\Pp(Y\notin K)\),
\[
 \Ee\bigl[(m^\sharp(Y)-c)\ind_{\{Y\notin K\}}\bigr]\ge\gamma P .
\]
Indeed \(\max_b\mathrm{ev}^w(s,b,x)\ge F(w)(s)=w(s)=c+\delta\). Let \(P_S\) be the probability that \(Y\) is a saturated state outside \(K\), and \(P_U=P-P_S\) the probability that \(Y\) is a terminal or an unsaturated state. Write the left side as \(A_1+A_2\) with \(A_1=\Ee[(w^\sharp(Y)-c-\delta)\ind_{\{Y\notin K\}}]\) and \(A_2=\Ee[(m^\sharp(Y)-w^\sharp(Y)+\delta)\ind_{\{Y\notin K\}}]\). Since \(w^\sharp=c+\delta\) on \(K\), \(A_1=\mathrm{ev}^w(s,b,x)-c-\delta\ge0\); also \(A_1\ge(c'-c)P_S-DP_U\), because \(w^\sharp=m+\delta\ge c'+\delta\) at saturated states outside \(K\). At those states \(m^\sharp-w^\sharp+\delta=0\), and at terminals and unsaturated states it is at least \(g_0\), so \(A_2\ge g_0P_U\). If \(P_U\ge\vartheta P\), then \(A_1+A_2\ge g_0\vartheta P\). Otherwise \(P_S>(1-\vartheta)P\) and \(A_1+A_2\ge(c'-c)(1-\vartheta)P-D\vartheta P=\tfrac12(c'-c)P\). This proves the claim.

Now let \(0<\xi<\gamma\), \(s_1\in K\), and let \(\sigma_{-i}\) be any ordinary profile of the others from \(s_1\). Let \(i\) play, at every history in \(K\) before the first exit, an action \(b\) as in the claim for \(x=\sigma_{-i}(h)\), and from the first history \(h'\) outside \(K\), if it is live, a strategy with payoff at least \(m(s(h'))-\xi\) against \(\sigma_{-i}[h']\). Summing the claim over the stage of exit, the payoff is at least \((c+\gamma-\xi)\) times the probability of exit, and \(0\) on plays that stay in \(K\); so it is at least \(\min\{0,c+\gamma-\xi\}>c\). Since \(\sigma_{-i}\) was arbitrary, \(m(s_1)>c\), a contradiction.

Hence every saturated state has \(w(s)=m(s)+\delta\ge\delta>0\), so every \(s\) with \(w(s)<0\) is unsaturated and has \(F(w)(s)<w(s)\); so \(w\in C^-\).
\end{proof}

\begin{proposition}[Security values]\label{prop:asec}
(i) \(m\) is the only vector \(v\) with \(w\le v\le w'\) for all \(w\in C^+\) and \(w'\in C^-\); in particular \(m=\sup C^+=\inf C^-\) coordinatewise.
(ii) For every \(\delta>0\) there are product rows \(x_s\), \(s\in S\), such that if the others draw from \(x_{s(h)}\) at every live history, every strategy of \(i\) has expected terminal payoff at most \(m(s)+\delta\) from every initial state \(s\), conditionally also on any information of \(i\) at the start.
(iii) If the game data are rational, every \(m_i(s)\) is a real algebraic number, and a nonzero polynomial with rational coefficients of which it is a root, together with a rational interval that isolates it among the roots of that polynomial, can be computed from the data.
\end{proposition}

\begin{proof}
(i) \(m\) has the property by Lemma~\ref{lem:aone}. If \(v\) has it, Lemmas~\ref{lem:alower} and~\ref{lem:aupper} give \(m-\delta\mathbf1\le v\le m+\delta\mathbf1\) for every \(\delta>0\). (ii) Take \(w\) from Lemma~\ref{lem:aupper} and its minimizing rows in Lemma~\ref{lem:aone}(a); the conditional statement follows as in Lemma~\ref{lem:security}(a), since \(i\)'s continuation given its information is again a strategy against fresh independent draws. (iii) For rational data the relation \(v=F(w)\) is defined by a first-order formula over the ordered field of real numbers with rational constants: the minimum ranges over the finitely many real coordinates of a product of simplices and the maximum over a finite set, and \(\mathrm{ev}^w\) is a polynomial. So \(C^+\) and \(C^-\) are definable in the same way, and by (i) so is the one-point set \(\{m\}\). By the Tarski--Seidenberg theorem \cite{bochnak1998,basu2006} its projection \(\{m(s)\}\) on each coordinate is a semialgebraic subset of \(\R\) defined by sign conditions of polynomials with rational coefficients; we may drop the polynomials that vanish identically; if \(m(s)\) were a root of none of the others, all sign conditions would be constant near \(m(s)\) and the set would contain an interval, so \(m(s)\) is a root of a nonzero polynomial with rational coefficients and is real algebraic. The first-order formula is written down from the data, and quantifier elimination over the reals is effective \cite{bochnak1998,basu2006}, so these polynomials can be computed from the data; isolating their real roots by rational intervals and evaluating the sign conditions at each root \cite{basu2006} singles out \(m(s)\).
\end{proof}

Lemma~\ref{lem:afix} and Proposition~\ref{prop:asec}(ii) and (iii) are Lemma~\ref{lem:security}(d): the rows of (ii) are stationary, are the same for every initial state, and give the tolerance \(\xi=\delta\). The comparison of one-sided regions is Everett's method for two-player zero-sum recursive games \cite{everett1957}, which gives stationary \(\epsilon\)-optimal strategies there; for two-player zero-sum recursive games with compact action sets, a uniform value and stationary \(\epsilon\)-optimal strategies are proved by Li and Sorin \cite{lisorin2016}. Treating the other players as one player whose actions are product rows does not reduce our statement to theirs, because a mixed strategy of that player correlates the rows. The uniform minmax against independent opponents and its punishments are due to Mertens and Neyman \cite{mertensneyman1981} and Neyman \cite{neyman2003}, and their terminal-payoff form for recursive games is \cite[Lemmas~6 and~7]{companion}; these give Lemma~\ref{lem:security}(c), not the stationary rows of (ii). We did not find the statement of Proposition~\ref{prop:asec} for a team of independent opponents in a published source, and we give a proof.

\end{document}